\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Separating triples and even-cycle decompositions of quartic graphs},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F_2}
\newcommand{\limitorder}{15}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\title[Separating triples and even cycles]{Separating triples and even-cycle decompositions of quartic graphs}
\author{Nazeeh Abdul-Hadi}
\date{December 17, 2026}
\begin{document}

\begin{abstract}
Every simple triangle-free $4$-edge-connected $4$-regular graph on
at most $30$ vertices has an edge partition into simple even cycles.
Thus a counterexample to Markstr\"om's question must have at least
$31$ vertices. We also obtain a criterion without an order bound. Assume
every cut separating at least two vertices on each side has size
at least six. Split at separating triples by retaining the three
vertices on both sides and adding a triangle on each copy. If there
is at least one split and the resulting $4$-connected pieces have
at most $\limitorder$ vertices each, an even-cycle decomposition
exists. We give a local replacement rule and verify its hypotheses
by positive certificates for signed graphs. At order $18$ under
the same cut condition we prove decomposability into balanced
cycles for every even binary weighting, allowing triangles.
For the graphs in the question we obtain the same signed
conclusion through order $28$, and a sufficient condition for
assemblies along four-edge cuts. We give a sufficient condition
using an integer derived from partitions into even-degree sets.
We show that the number of proper four-colourings of any counterexample is divisible by $72$ and that deletion of
an induced cycle cannot leave a connected bipartite graph. We
also determine the even-cycle decomposition index for a family
of graphs constructed from cubic graphs of chromatic index four.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{The question and a local criterion}

Markstr\"om \cite{Markstrom} asked whether there exists a simple
triangle-free $3$-vertex-connected $4$-regular graph without an
even-cycle decomposition. This is Question~4 of Diko and
Maz\'ak \cite[Section~7]{DM}. A cycle is a connected $2$-regular
subgraph. Its vertices are distinct. Different cycles in a decomposition
are allowed to share vertices. Diko and Maz\'ak exclude counterexamples
of order at most $20$ and explain how a copy of $K_4$ can obstruct a
decomposition. A separate finite calculation \cite{AH} excludes
counterexamples through order $26$. Here we consider graphs of
unrestricted order and extend the finite bound to $30$.
The first four sections treat separating triples. We then
prove the bound through $28$ in Theorem~\ref{thm:bound}.
A criterion using two forests (Theorem~\ref{thm:contact}) leads
to a signed result at order $18$ (Theorem~\ref{thm:eighteen}).
We use it to handle orders $29$ and $30$ in
Theorem~\ref{thm:thirty}. The subsequent sections on colourings
and on deleting cycles can be read separately from the finite proofs.

All graphs are finite and, unless specified otherwise, simple.
Write $\delta(A)$ for the edges with exactly one end in $A$.
A \emph{quartic atom} is a connected $4$-regular graph in which
$|\delta(A)|\ge6$ whenever both $A$ and its complement have at
least two vertices. A \emph{separating triple} is a set of three
vertices whose deletion disconnects the graph. At such a triple
split the graph into two pieces, each consisting of one component
of the deletion together with the triple and its edges to that
component. Add the three edges of a triangle on the triple in
each piece. We call these two copies \emph{link triangles}.
Lemma~\ref{lem:split} verifies this operation. Repeat until there
are no separating triples. The pieces at the end will be called
the \emph{terminal pieces}. We need no uniqueness of the splitting.

\begin{theorem}\label{thm:split}
Suppose a triangle-free quartic atom admits a nontrivial splitting in which every
terminal piece has order at most $\limitorder$. Its edges can be
partitioned into simple even cycles.
\end{theorem}

The size bound on the pieces serves only to verify a
local statement. For example, a graph can have an unbounded number
of terminal pieces isomorphic to $K_5$, although $K_5$ itself has
no even-cycle decomposition. We give the general criterion in
Theorem~\ref{thm:local} and the finite proof in
Section~\ref{sec:verification}. Neither depends on the computations
in \cite{AH}.

Theorem~\ref{thm:thirty} covers all simple
triangle-free $4$-edge-connected quartic graphs of order at most
$30$. It builds on \cite{AH}. We use a binary rank estimate to
locate pieces to which the first result applies. We also give
path substitutions at six-edge cuts and handle the remaining
cases by deleting a square, a configuration of twins or a
hexagon. The finite theorem applies under the vertex-connectivity
hypothesis in the question. Indeed every cut is even, and each
shore of a two-edge cut would have at least three vertices by
simplicity and degree four. Deleting the ends on one shore would
then contradict $3$-vertex-connectivity. The unrestricted question
remains open. Section~\ref{sec:colours} gives a further necessary
condition. In particular the number of proper colourings with four
labelled colours of a counterexample must be divisible by $72$.
Section~\ref{sec:cumulant} gives a stronger necessary vanishing
condition by counting partitions into even-degree subgraphs.
This leads to the signed gluing criterion of
Theorem~\ref{thm:signedassembly}. As a further application of
the rank estimates and the gluing argument we obtain the
signed result through order $28$ in Theorem~\ref{thm:all28}.
A counterexample also admits no induced cycle whose deletion leaves
a connected bipartite graph, by Theorem~\ref{thm:outside}.
Section~\ref{sec:unicycle} gives a related test when the deleted
vertices induce a cycle with trees attached.
We show in Section~\ref{sec:cubic} that three cycle colours
suffice for an infinite family of triangle-free atoms built
from cubic graphs, including a family for which even two
bipartite even-degree layers do not suffice.

\begin{lemma}\label{lem:split}
A quartic atom is $3$-vertex-connected. Each separating triple is
independent, and its deletion leaves exactly two components.
Each of its vertices has two neighbours in each component. The
two graphs obtained by splitting are smaller simple quartic atoms.
\end{lemma}
\begin{proof}
After deleting at most three vertices no singleton component is
possible, by simplicity and degree four. In a disconnection each
component needs at least six edges to the deleted vertices.
This accounts for at least twelve incidences, which forces exactly
three deleted vertices, exactly two components and no edge between
the deleted vertices. If a deleted vertex sent three or more edges
to one component, adjoining it to that component would yield a
nontrivial cut of size at most four.
For a cut in a new graph use the side with at most one of the
three vertices. Its boundary in the original graph has the
same size, since at that vertex two edges replace two edges.
Simplicity, degree four and the order decrease follow directly.
\end{proof}

The pieces form a tree. Start with a single node. A split replaces
one node by two adjacent nodes, each retaining a copy of the new
link triangle. An old triangle lies intact on one side of any
subsequent split, since the separating triple is independent and
cannot separate adjacent vertices. Attach each old neighbour to
the side retaining its link triangle. In any piece the link
triangles are edge-disjoint and can share at most one vertex.
To undo an edge of the tree, erase its two triangles and identify
the three corresponding vertices. As this identification takes
place along a tree, it never identifies two different vertices of
one piece. Two branches can intersect in the parent only at a
common vertex of their two triples. Copies of a given vertex form a connected subtree. Indeed, splitting a piece containing it replaces that occurrence by one endpoint of the new link or by both adjacent endpoints, and old links containing it are reattached to such endpoints. Consequently each expanded branch meets the remaining graph only at its three attachment vertices. These observations are also
used in the separating-triple argument of \cite{AH}.

\section{What a side must supply}

Give each edge a weight in $\F$. The weight of an edge set is
the sum of its edge weights. A balanced cycle has weight zero.
Unit weights give the original question. A \emph{side} has three
labelled terminals $0,1,2$ of degree two and all other vertices
of degree four. It contains no edges joining two terminals unless
explicitly specified. It has $2s+3$ edges for $s$ nonterminals.
We use sides of odd total weight. In particular this includes each
side of an original separating triple with unit weights.

Whenever $i,j,k$ occur as three indices they are distinct. Define
the following sets by partitions of the edges of the side. In every
partition all paths are simple, and any edges outside the specified
paths form a disjoint union \emph{in edges} of balanced simple cycles.
\begin{itemize}
\item $T$ consists of triples $b=(b_0,b_1,b_2)$ such that there
are three paths, one from $j$ to $k$ of weight $b_i$ avoiding $i$
for each $i$. Different paths may meet at nonterminals.
\item $B_i$ consists of those bits $p$ for which there are two paths
from $j$ to $k$. One has weight $p$ and avoids $i$. The other
has weight $1+p$. It can pass through $i$ or avoid it.
In the latter case $i$ is on a separate balanced cycle and both
bits belong to $B_i$.
\end{itemize}
Every member of $T$ has odd sum. Call
\[
                      V=T\cap(B_0\times B_1\times B_2)
\]
the set of \emph{available triangles}. Interpret $b\in V$ as
weights on the edges of a triangle, with $b_i$ on the edge $jk$.

\begin{lemma}\label{lem:join}
Identify the corresponding terminals of two otherwise disjoint
sides of odd total weight. The result has a balanced cycle
decomposition if and only if the two $T$ sets intersect or for
some $i$ the two $B_i$ sets admit different bits.
\end{lemma}
\begin{proof}
Call a terminal mixed if its two passages in the decomposition
switch sides. A cycle using both sides must switch at a positive
even number of distinct terminals, hence at exactly two.
There is at least one such cycle since the sides have odd weight.
With three mixed terminals the crossing cycles use each terminal
pair once, by counting their ends at each terminal. This gives
a common triple. With two mixed terminals $j,k$ there are two
crossing cycles. On either side at most one of the two paths
can pass through $i$, by degree two. On each crossing cycle at
most one of its two paths can pass through $i$, by simplicity.
Thus we can choose one path avoiding $i$ on each side, on
different crossing cycles. Indeed if both sides use $i$ on
paths, those paths are on different cycles. The chosen avoiding paths have different bits, because the
paired paths have equal weight and each side has odd total.

Conversely, a common triple gives three balanced cycles by joining
corresponding paths. If the two chosen bits differ, join each chosen
path to the other side's complementary path. The weights agree, and
neither cycle uses $i$ on both sides. In each case the cycles are
simple because the only possible common vertices are the terminals.
\end{proof}

\begin{lemma}\label{lem:sub}
A side can replace any triangle with weights $b\in V$ in a balanced
cycle decomposition of a larger graph, preserving the decomposition
outside the replacement. The same replacement preserves membership in
$T$ and in each $B_i$ at an outer triple if the replaced triangle
meets that triple in at most one vertex.
\end{lemma}
\begin{proof}
Follow the three edges of the triangle in the given paths and
cycles. They cannot all be on the same simple path. A simple cycle
using all three would be the triangle, whose weight is one.
If they are on three different members use the three paths of $T$.
Each avoids the third vertex of the triangle, so even an exterior
member visiting that vertex separately remains simple.

In the remaining case two edges are consecutive on one member,
passing through the middle vertex, say $i$. The edge $jk$ is on
a different member. Replace $jk$ by the first path witnessing
$b_i\in B_i$ and the two consecutive edges by the second path,
of weight $1+b_i$. The first avoids $i$, and the second can only
use $i$ where the old member already visited it. All other internal
vertices are new. Add the unused balanced cycles.

If a terminal of the outer triple is on the replaced triangle,
both of its side edges are on that triangle. When they occur on
distinct paths their terminal roles persist. When they occur
together on a cycle or on one path, that member can lose the
terminal to a separate balanced cycle. This is permitted in $B_i$
at an outer terminal that was used internally. An avoided terminal
cannot become internal to a new path. This proves both assertions.
\end{proof}

This last distinction is necessary. Three paths of the right
parities, without the checks for $B_i$, need not concatenate
simply in pairs.

\section{Propagation on the tree}

Say that a quartic atom has the \emph{triangle property} if, on
deleting the three edges of any triangle, the resulting side has
at least two available triangles for every odd weighting.

\begin{lemma}\label{lem:k5}
Consider $K_5$ with two edge-disjoint link triangles. Retain one
as the parent and expand the other by an odd side offering at least
two available triangles. Suppose the four edges on neither triangle
have unit weight. After deleting the parent edges, the resulting
side offers at least two available triangles.
\end{lemma}
\begin{proof}
Name the parent vertices $X,Y,Z$ and the child vertices $X,P,Q$.
Write $a,b,c$ for the chosen child weights on $PQ,XP,XQ$.
The remaining four edges join $Y,Z$ to $P,Q$. In this paragraph
write the three coordinates in order opposite $X,Y,Z$.
We have the following inclusions, writing a bit string for a triple.
\[
\begin{array}{c|c|ccc}
 &T\text{ contains}&B_X\supseteq&B_Y\supseteq&B_Z\supseteq\\ \hline
 a=0&001,010&\{0\}&\{0,1\}&\{0,1\}\\
 a=1,\ b=c=d&001,010,(1,1+d,1+d)&\{1\}&\{d\}&\{d\}
\end{array}
\]
For the first two triples use $YPZ$, $XQY$, $XPQZ$ and interchange
$Y,Z$. The additional triple comes from $YPQZ$, $XQY$, $XPZ$.
For $B_X$ use $YPQZ$ and $YQXPZ$. If $a=0$ the balanced cycle
$YPQY$ leaves the two opposite-weight paths $XPZ$ and $XQZ$,
giving both choices at $Y$. If $a=1$ use $XPQZ$ and $XQYPZ$ at
$Y$. Interchange $Y,Z$ for $B_Z$.

If some child choice has $a=0$ this already gives two available
triangles. Otherwise the two choices have $a=1$ and opposite $d$.
By Lemma~\ref{lem:sub} we may use the union of the two rows of
offers obtained with those choices, separately for each witness.
This supplies $100$ and $111$.
\end{proof}

\begin{theorem}\label{thm:local}
Suppose a triangle-free quartic atom admits a nontrivial splitting
at separating triples in which each terminal piece other than $K_5$
has the triangle property. Then the atom has an even-cycle decomposition.
One terminal piece may instead have a balanced decomposition for
every even weighting.
\end{theorem}
\begin{proof}
First use any tree edge as the centre. Work inwards on either side,
retaining at each node the link to its parent. Replace each child
by an available triangle. In the resulting graph with parent edges
removed the total weight is odd, since each child replaces three
unit edges by a triple of odd sum. The triangle property and
Lemma~\ref{lem:sub} now supply at least two available triangles
to the parent.

A noncentral $K_5$ with no child would leave a triangle of original
edges, impossible. It has at most one child. Indeed, each further triangle must contain both vertices outside the
parent triangle, and hence their common edge. Thus
Lemma~\ref{lem:k5} covers this case. At the central tree edge
take any available triangle from each side. Either they agree or
they differ in some coordinate. Apply Lemma~\ref{lem:join}.
If a piece satisfying the alternative hypothesis is present, use
it as the central node. Replacing all its children gives an even
weighting, and Lemma~\ref{lem:sub} lifts its balanced decomposition.
\end{proof}

\begin{corollary}\label{cor:one}
Let $P$ be a side of a separating triple of a quartic atom. Suppose the nonterminals of $P$ induce a triangle-free graph. If the side has unit weights and at least three nonterminals and at most $\limitorder$ vertices including its terminals, then it offers at least two available triangles.
\end{corollary}
\begin{proof}
Split the closure, keeping the added triangle as a parent link.
A leaf $K_5$ without a child would place two adjacent nonterminals
off its parent triangle. They are adjacent to all three vertices
of that triangle. If at least one of these three is internal to
$P$, there is an internal triangle. If none is, the leaf contains all three outer terminals.
The added triangle persists in one piece. If that piece is different
from the leaf, the triple on each link between them must contain
all three outer terminals. This is impossible at the first link
out of the piece retaining the added triangle by edge-disjointness.
Thus the leaf is itself the piece with the added triangle and
$P$ would have only two nonterminals. Thus the preceding induction applies once the finite verification below is established.
\end{proof}

\begin{example}\label{ex:chain}
The hypothesis of Theorem~\ref{thm:split} allows arbitrarily
many copies of $K_5$ among the terminal pieces.
\end{example}
\begin{proof}
For each end use $K_{3,4}$ on classes $a_1,a_2,a_3$ and
$b_1,b_2,b_3,b_4$ with the edge $a_1b_1$ deleted. As in the
example of \cite[Section~10]{AH}, attach three vertices
to the pairs
\[
        \{a_1,b_1\},\qquad \{b_1,b_2\},\qquad \{b_3,b_4\}.
\]
Close these three vertices by a triangle. This is an atom.
Indeed a subset of $s\ge2$ interior vertices spans at most
$2s-3$ edges by the bipartite bound up to six and by the
deletion at seven. For a cut use the shore containing at most
one triangle vertex. Adding this one vertex cannot decrease
the boundary of an interior set and gives boundary at least
six if added to a singleton.

Between the ends use any positive number of copies of $K_5$,
each with two edge-disjoint link triangles sharing a vertex $x$.
Identify $x$ throughout the chain. At each join identify the
two triangles vertex by vertex and erase their edges.
Gluing two atoms in this way preserves the atom bound.
On a shore containing none of the joining vertices the two
boundary counts add. On one containing just one joining vertex
they add less four, and for a nonsingleton at least one
contribution before subtraction is at least six and the other
at least four. These cases suffice by complementation. Each
join is undone by splitting at its triple. In the resulting
graph the edges from the cliques are complete bipartite
graphs between successive pairs, with no edge to $x$.
The end attachments are to nonadjacent pairs. Hence there
is no triangle, and any further splitting of the ends has
terminal orders at most ten.
\end{proof}

\section{Verifying the triangle property}\label{sec:verification}

\begin{proposition}\label{prop:finite}
Every $4$-vertex-connected quartic atom of order from six through
$\limitorder$ has the triangle property.
\end{proposition}

\begin{proof}
This is a computer-assisted proof by positive certificates.
For a fixed graph and a fixed triangle, we verify a list
of partitions at the nonterminals. In combination they must
witness at least two available triangles for every odd weighting.
The programs use no upper bound on the number of resulting cycles.
Table~\ref{tab:coverage} gives the verification counts.

\begin{table}[ht]
\centering\small
\caption{The input and the verified certificates. The second column
includes disconnected graphs. The third counts qualifying graphs
with at least one triangle. Roots count all choices of triangle,
without identifying choices under automorphisms.}\label{tab:coverage}
\begin{tabular}{rrrrrr}
\hline
Order&Quartics&Pieces&Roots&Odd classes&Words\\
\hline
6&1&1&8&64&99\\
7&2&1&7&112&122\\
8&6&3&18&576&399\\
9&16&11&57&3\,648&1\,576\\
10&60&39&200&25\,600&6\,835\\
11&266&188&951&243\,456&40\,269\\
12&1\,547&1\,170&5\,943&3\,042\,816&306\,792\\
13&10\,786&8\,656&43\,909&44\,962\,816&2\,741\,856\\
14&88\,193&73\,985&374\,784&767\,557\,632&27\,945\,027\\
15&805\,579&698\,638&3\,528\,795&14\,453\,944\,320&311\,155\,412\\
\hline
\end{tabular}
\end{table}

\subsection*{Coverage of the input}
We use the quartic catalogue accompanying \cite{AH}, originally
generated with the nauty software of McKay and Piperno \cite{MP}.
Here is the coverage test, which does not require the correctness
of a graph generator. For each simple quartic graph in the list,
partition the vertices by counts of closed walks of lengths three
through nine. Refine the ordered cells by neighbour counts into
cells until stable, then individualize each possible member of a
smallest nonsingleton cell in separate branches. Use the first
eligible cell to break ties and sort the parts of a refined cell
by count. Repeat to discreteness. The least adjacency string on
these ordered leaves gives a canonical code. The count of leaves
giving this minimum is the order of the automorphism group. Indeed,
isomorphisms preserve the entire branching procedure. Two equal
leaf codes give an isomorphism, distinct branches give distinct
orders, and the automorphism group acts freely and transitively
on the minimizing orders.

Check distinct codes and sum $n!/|\operatorname{Aut}(G)|$ across
the list of order $n$. To check this sum independently, count
labelled simple graphs of the desired degree sequence. Remove a
fixed label of maximum degree $d>0$. Given counts $m_j$ of the
remaining labels of positive degree $j$, try all choices of $a_j$
neighbours from each class, with $\sum a_j=d$. Weight the
recursion by $\prod_j\binom{m_j}{a_j}$ and decrease each chosen
degree by one. The empty list has count one. This is exhaustive
and disjoint according to the neighbours of the first vertex.
The two totals agree at every order. The data, the orbit check
and the labelled totals are specified in the ancillary files.

The verifier considers all vertex sets of sizes $2$ through
$\lfloor n/2\rfloor$. It rejects a graph for this test if a set
has at most four leaving edges or has at most three outside
neighbours which do not exhaust its complement. The latter test
detects precisely the required vertex separations, since a smallest
remaining component has at least two vertices by degree four.
The search instead explicitly deletes triples and uses an edge
count on sets avoiding one fixed label. On every qualifying graph,
the verifier lists the triples spanning triangles directly from
the edge set and checks that one proof is supplied per triple in
order, with no other records.

\subsection*{Odd weightings}
Write $s=n-3$. Removing the triangle edges gives a connected
graph. Indeed deleting the three triangle vertices leaves a
connected graph and each terminal has two remaining neighbours.
Switching at a vertex adds one to the weights on its incident edges.
This preserves the total and each cycle weight. At a nonterminal it
does not change any path weight. At terminal $j$ it complements
precisely the two coordinates of a triangle opposite the other
two terminals. The same change applies to the sets $B_i$, including
when the terminal is internal to the second path. Thus the number
of available triangles is invariant.

Switching along a spanning tree sets all its weights to zero.
Such a normalization is unique, since switches preserving all
tree weights are constant on the tree. There are $s+1$ remaining
edges. The first $s$ weights are free and the last makes the total
odd. Thus each root requires $2^s$ tests. The verifier uses its
own tree and cotree ordering. It evaluates path and cycle weights
as binary linear forms with a constant term in blocks of at most
$64$ assignments.

\subsection*{Reading a word}
Order edges by their larger endpoint and then their smaller endpoint.
At each nonterminal, in increasing vertex order, the next ternary
digit $d$ of the certificate word, starting with the least significant
digit, pairs incidence zero with incidence $d+1$ and pairs the other
two incidences. The edge order induces the incidence order. These
are all three possibilities. Split the terminals into separate
ends. Every internal visit in a routing determines one of the
two pairs at its vertex. Thus all routings under consideration
admit this encoding, including those with additional internal cycles.

The search follows the paired edges. The verifier independently
takes equivalence classes of edges generated by the pairs and
computes degrees within each class. Each class is connected.
It must be a path with two terminal ends or a simple cycle, as
verified by the degree checks. In particular a repeated vertex in
a path or cycle would have degree four and is rejected.
A cycle meeting one terminal is allowed for the separate cycle at
a cap. We need only the following two types of words.
\begin{enumerate}
\item The three paths have different pairs of terminal ends.
Only when all residual cycles are balanced do we make the
following entries. Record their weight triple in $T$. For each $i$, if the two paths incident with $i$ have
no common nonterminal, their concatenation is simple. Record
the opposite path's weight in $B_i$.
\item There is one cycle through a terminal $i$ and two paths
between the other terminals. If all cycles are balanced, record
both bits in $B_i$. Indeed the path weights sum to one.
\end{enumerate}
These rules only add valid offers. For each weighting the verifier
intersects the recorded sets as in the definition of $V$ and
requires two different triples. In particular the proof does not
require the list of words to be exhaustive. Every required test
passed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
Every terminal piece has at least five vertices by simplicity.
At order five it is $K_5$. At larger orders apply
Proposition~\ref{prop:finite}, then Theorem~\ref{thm:local}.
\end{proof}

\section{An application to the minimum order}\label{sec:bound}

\begin{theorem}\label{thm:bound}
Every triangle-free $4$-edge-connected simple quartic graph of order
at most $28$ has an even-cycle decomposition.
\end{theorem}

It suffices to consider orders $27$ and $28$ by \cite[Theorem~1.1]{AH}.
We use the notation of that paper for the binary rank argument.
The calculations for these two orders are given below. We also
use the following results of \cite{AH}.
\begin{enumerate}
\item A $4$-edge cut with at least two vertices on each side
is called a split in the remainder of the paper. Contract either
shore, suppressing the edges internal to it, to obtain the closure
on the other shore. The closures may be multigraphs. A terminal
node in a complete splitting is a simple quartic atom or the
doubled triangle. At a simple atom through order $15$, the three
tests of \cite[Definition~3.1]{AH} hold. In particular one can
prescribe the pairing at a vertex in a cycle partition balancing
all cycles off that vertex, for any even weighting. Simple atoms
of orders six through $17$ are strong, meaning that all even
weightings admit balanced decompositions. At $K_5$ only the
unit weighting up to switching can fail. These facts and the
four-port substitution rules in the sections on four terminals,
the finite assertions and hexagon removal will be used below.
\item A six-edge cut in an atom with at least three vertices on each
side has $2s-3$ edges on a shore of order $s$ and at most $2u-3$
on each subset of $u\ge2$ vertices therein. We call a graph with
these edge counts \emph{tight}. On a triangle-free shore we can
repeatedly delete a vertex of internal degree two, retaining
tightness, until the six terminals are distinct. The remainder is
a \emph{core}. Two shores whose cores have orders through $15$
give a decomposition by the six-terminal theorem of \cite{AH}.
Here a shore exposes a port for each edge leaving it.
\item At a separating triple, a side whose interior is balanced
can be replaced by a signed triangle of the same total, lifting
any balanced decomposition, provided the interior has order at
least three. This is the signed triangle replacement lemma in
\cite{AH}. A seven-vertex triangle-free tight graph is
$K_{3,4}$ minus an edge and is bipartite.
\end{enumerate}
A specific role of the new substitution is to remove pieces that
need not be balanced in their given weights.

\subsection{A signed calculation on small sides}

For a side of total weight $\tau$ define $T,B_i$ as before, with
$p+\tau$ in place of $1+p$ for the second path. Thus the two paths
have the same weight if $\tau=0$. If they both avoid $i$, call the
offer a \emph{cap}. In that case both bits are offered when $\tau=1$,
whereas a single cap need only give one bit when $\tau=0$.
For $\tau=0$, require for an available triangle the additional
condition that the side itself admit a balanced cycle decomposition.
This handles a balanced triangle occurring as a cycle. With this
change the proof of Lemma~\ref{lem:sub} gives the replacement
conclusion also for $\tau=0$.

\begin{lemma}\label{lem:small}
In a simple quartic atom consider one side at a separating
triple. Give it arbitrary weights. If it has $3\le s\le7$
nonterminals it supplies an available triangle, with the following
possible exception. For $s=5$ and $\tau=0$ it may instead supply
all four even triples in $T$ and both cap bits for each $i$.
At $s=5$ the exception cannot occur when all internal edges are unit and
at most one terminal has unequal incident weights. An available
triangle also exists at $s=9$ if the side is triangle-free and
suppressing the three terminals gives a simple graph.
\end{lemma}
\begin{proof}
The closure of the side by a triangle is a simple quartic atom.
We check every such atom, including those with separating triples,
in the catalogue of Section~\ref{sec:verification}, and every
choice of triangle. For $s=9$ retain a choice precisely when
the nonterminals induce a triangle-free graph and the three
pairs of neighbours of the terminals are distinct nonedges
of this graph. This is exactly the additional condition at
that size. The signed sides after triangle deletion are
connected. In fact, the graph off the triangle is connected, since
a separating triple is independent. As before the test is invariant
under switching. Now all $s+1$ non-tree bits are free.
The counts are
\[
\begin{array}{r|rrr}
s&\text{roots}&\text{weight classes}&\text{exceptions}\\ \hline
3&8&128&0\\
4&13&416&0\\
5&25&1\,600&7\\
6&78&9\,984&0\\
7&255&65\,280&0\\
9&43&44\,032&0
\end{array}
\]
One calculation enumerates simple paths by extension to unvisited
neighbours and partitions residual edges into cycles by trying every
simple return path for the first unused edge. For $T$ it specifies
all three paths, for $B_i$ it specifies two paths, and for a
decomposition of the whole side it starts with none. It checks
the weights of the residual cycles and records the path weights.

A second calculation tries all $3^s$ transition words as
in Section~\ref{sec:verification}, including a second reading in
which the two edges at each terminal are paired. In this second
reading all classes must be simple cycles of weight zero to
certify the extra condition. In the open reading, a cap contributes
exactly the bits on its two paths. This enumerates every required
partition. In particular, cutting the path through $i$ at that
vertex gives two internally disjoint paths and recovers a word of
the three-path type. The two calculations agree. For the last
assertion a terminal switch can set one weight at each terminal
to zero. With no unequal pair the total is odd. With one unequal
pair, checking each location in the two calculations gives an
available triangle.
\end{proof}

\begin{corollary}\label{cor:small}
Suppose the atom is evenly weighted, $3\le s\le7$ and the opposite
closure has order between six and $17$. A balanced decomposition
exists provided that in the possible exception of
Lemma~\ref{lem:small} the opposite closure has order at most $15$.
\end{corollary}
\begin{proof}
An available triangle reduces the assertion to strength of the
opposite closure. In the exception give its three added edges
weight zero. Prescribe at terminal $0$ a pairing joining each
triangle edge to an outside edge. Use test (a) of
\cite[Definition~3.1]{AH}. All cycles avoiding $0$ are balanced.
The triangle edges occur either on three different cycles or
on two, and all cycles disjoint from the triangle edges avoid $0$.
In the former case the three exterior paths have total weight zero
and give a triple in the full $T$ of the exceptional side. In the
latter the two exterior paths have the same weight. Use the cap
of this weight at the middle vertex of the two consecutive
triangle edges. The new paths both avoid the middle vertex and
hence give simple cycles on joining. This supplies the decomposition.
\end{proof}

\section{Small deficits in the binary rank estimate}\label{sec:account}

Here $J$ is a simple quartic atom of order $m$, with an even weighting
$h$. We also write $h$ for the resulting linear functional on
\[
 W=\mathcal Z(J)/\langle E(J)\rangle,
\]
where $\mathcal Z(J)$ is the binary space of edge sets of even degree.
It has dimension $m+1$, so $\dim W=m$. Denote the unit functional
(the functional of the all-one weighting) by $h_0$, and put
$\xi=h+h_0$. At a vertex $v$ order the four incident edges arbitrarily.
Write $z_0,z_1,z_2,z_3$ for their bits in an edge set, and set
$\rho_v(z)=(z_0+z_1,z_0+z_2)$. A set $I$ of vertices is independent
for the test if the $2|I|$ forms of $\rho_I$ are independent.
Put $\nu=\max |I|$ and $\Delta=m-2\nu$.

\subsection{Choosing the space}
We recall the relevant rank arguments in \cite{AH}.
If $h$ is in the span of the forms of an independent $I$, there
is a balanced cycle decomposition. Indeed write $h$ as a sum of
alternating products $[a_v,\rho_v(\cdot)]$ over $I$, with
$[x,y]=x_1y_2+x_2y_1$. Choose an even edge set $X$ having
$\rho_v(X)=a_v$ for all $v\in I$. Every cycle of $X$ or its
edge complement then has zero weight. At an index with $a_v\ne0$
it can use only the indicated pair, its complementary pair, or
neither. Decompose the two even-degree graphs separately.
In particular $\Delta=0$ certifies strength.

The linear matroid matching formula of Lov\'asz \cite[Theorem~4]{Lovasz}
is
\begin{equation}\label{eq:lov}
 \nu=\min_{S,\mathcal P}
 \left( m-\dim S+\sum_{C\in\mathcal P}\left\lfloor
               \dim\rho_C(S)/2\right\rfloor\right).
\end{equation}
Here $S\le W$ and $\mathcal P$ partitions the vertices.
The subspace of forms contracted in the matching formula is the
annihilator of $S$. Take an optimum of least dimension and,
at that dimension, with as many groups as possible. If a global optimum exists with $S$ in a prescribed hyperplane,
we can impose that inclusion before minimizing dimension and
maximizing the number of groups. In particular we will use
$\ker\xi$ when $\xi\ne0$, and sometimes $\ker d$ for another
functional $d$ specified below.

If $\Delta=1$, each maximum independent $I$ gives a kernel
$\ker\rho_I$ generated by a single nonzero $w_I$. In the absence
of a balanced decomposition,
\begin{equation}\label{eq:char}
             h(w_I)=h_0(w_I)=1\qquad\text{for every such }I .
\end{equation}
For the first equality to one use the two-subgraph argument above.
For the second, the image of $W$ under the local maps is its own
orthogonal complement under the sum of the alternating forms.
Indeed the local products are the dot products of the four incident
bits, every edge counts twice, and the map is injective by
connectivity. Write $T=V(J)\setminus I$. The projection onto $T$
is injective by independence on $I$ and orthogonality. For any
$v$ in the support of $\rho_T(w_I)$, projection onto $I\cup\{v\}$
is injective, so $T\setminus\{v\}$ is independent. Its kernel
vector $z_v$ agrees with $w_I$ at $v$ by orthogonality and is zero
elsewhere in the local coordinates on $T$. Thus $w_I=\sum_v z_v$,
the sum being over this support. Applying $h$ shows that the support
has odd size. This size has the parity of the edge count, since
it counts the vertices of degree two. This proves \eqref{eq:char}.

If a nonzero functional $d$ vanishes on all $w_I$, quotient the
arrangement of forms by $\langle d\rangle$. Its matching number
drops by at least one. Lifting an optimum of the quotient adds one
to the codimension term in \eqref{eq:lov}. Pairs dropping below
rank two can be omitted and restored as zero-cost singletons.
We obtain an optimum with $S\subseteq\ker d$. In particular this
works for $d=\xi$ if $\xi\ne0$ and the given weighting is obstructed.

At a vertex $r$ let $d_{r,i}$ be the sum of the two bits on one
pair of a pairing $i$. The other pair gives the same function.
This is nonzero since $J-r$ is connected. We use the following
version of the repair argument of \cite{AH}. If $\Delta=1$ and
some $w_I$ has $d_{r,i}(w_I)=1$, then either $h$ has a balanced
decomposition or there is a partition with exactly two unbalanced
cycles, meeting just at $r$ and inducing a pairing different from
$i$ there. Indeed apply the two-subgraph argument to $h+d_{r,i}$
on $I$. At $r$ the local value of the chosen $X$ is orthogonal
to $\rho_r(w_I)$, by evaluating on $z_r$ using \eqref{eq:char}.
Add $w_I$ if necessary to make this local value zero. In the
subgraph containing all four edges at $r$, delete $r$. If the two
ends of each pair $i$ are connected there, route one pair by a
simple path. The other two vertices are the only remaining odd
ones, so they too can be joined. Close both paths at $r$ and
decompose the remainder. Otherwise the four odd vertices occur
two each in different components, in a different pairing, giving
the stated repair. In particular the argument applies if an
expanded vertex has disjoint passages at $i$ and can thus merge
the two unbalanced cycles.

\subsection{Data from an optimum}
For clarity we give the accounting conventions used here.
The derivations are in the sections on the rank bound, small
separators, the remaining four-edge splits and squares in
\cite{AH}. Put the vertices of local rank at most one in singleton
groups and denote their set by $F$. Pair the incidences at each
of them in such a way that every member of $S$ is constant on
each pair. This is possible by the meaning of the local map.
Follow the pairs, replacing each trail between surviving vertices
by an edge and recording the number of internal visits to $F$.
Trails entirely on $F$ close up. Each vertex of $F$ has two visits
in all. At a surviving vertex a loop after pairing is impossible,
since it would force a local equality.

Use the remaining groups $i$ and their components $A$ in the
paired graph. An edge between groups is a cross edge.
For a component $A$, let $s=|A|$, let $b$ count the ends
of cross edges in $A$, and let $L$ be the number of visits
to $F$ on trails making edges internal to $A$.
Write $L_\times$ for visits on cross edges. There are $2s-b/2$
edges internal to $A$ after pairing. The old induced subgraph
$J[A]$ thus spans at least $2s-b/2-L$ edges. If at least two
vertices lie outside $A$ and $s\ge2$, then $b+2L\ge6$.

Let $Y$ be the preimage of $S$ in $\mathcal Z(J)$, and
$P_i$ its projection on the edges incident with group $i$ after
pairing. Let $B_i$ be the further projection on its cross edges.
Write $c_i$ for the number of components in the group and
$r_i=\dim\rho_i(S)$ for its local rank. Set
\[
 \gamma_i=r_i+c_i-\dim P_i,\qquad
 \lambda_i=\sum_{A\text{ in }i}(s-b/2+1)
             -\dim\ker(P_i\longrightarrow B_i).
\]
These are nonnegative. The kernel of the local coordinates
is constant at each component. At fixed cross bits the differences
belong to the internal cycle spaces. In particular
\begin{equation}\label{eq:rank}
 r_i=\sum_{A\text{ in }i}(s-b/2)+\dim B_i+\gamma_i-\lambda_i .
\end{equation}

We record the specific consequences used from \cite{AH}.
Every remaining group has at least four vertices, has odd rank,
and the sum of its local alternating forms is zero on $S$.
Each $\lambda_i$ is at most one, and a component with $b=0$ or
$2$ is its whole group. A one-component group has $\gamma_i=0$
because the constant vector is present. For $b=0,2$ it has
$r_i=s-\lambda_i$ by \eqref{eq:rank}. All cycles internal to a
group after pairing with $\lambda_i=0$ lift to members of $Y$,
as do the closed trails on $F$. In the restricted optimum these
lifts therefore have zero $\xi$-weight. To recall why, adjoining
the internal cycle spaces to $Y$ increases only the relevant
group rank and by at most the dimension increase $u$. By
optimality and odd rank, $u\le\lceil u/2\rceil$, so $u\le1$.
When $\lambda_i=0$ the projection is already present and the
increase in rank is zero, forcing $u=0$. No group cost is needed
for a closed trail.

If $S=W$ a single group suffices and an optimum of this form gives
$\Delta=m\bmod2$. Indeed no vertex has local rank below two and
a proper group would have an edge across its boundary. Close
two edge-disjoint paths between its ends, avoiding this edge,
with the edge itself. Their local alternating products sum to one
on that group, a contradiction. For $S\ne W$, $\Delta\ge1$, no
component can have fewer than two outside vertices, by the
unrooted estimate of \cite{AH}.

\subsection{The numerical inequalities}
Throughout the cost estimates and their applications below we
assume $S\ne W$ and $\Delta\ge1$. Thus $b+2L\ge6$ for every
nonsingleton component.
For a singleton component put $q=12/5$ if $\gamma_i=0$, and
$q=1$ otherwise. For all other components put
\[
 q=s+4L+63b/20-14.
\]
The cost of a group is $k_i=7(\gamma_i+\lambda_i-1)+\sum_{A\text{ in }i}q$.
If there are $t$ closed triangles on $F$, count every other
closed trail by its length $j\ge4$, including multiplicities.
The unrooted estimate with parameter $1/7$ in \cite{AH} gives
\begin{align}
 2m&=\sum_A(2s+L)+L_\times+3t+\sum_{j\ge4}j,\label{eq:order}\\
 \sum_i k_i+L_\times/2+\sum_{j\ge4}(4j-14)
       &\le m+2t-7(\Delta+2).\label{eq:budget}
\end{align}
Here $k_i$ is the negative of $Z_i$ in the earlier notation.
When there are no singleton components we may use $7b/2$
instead of $63b/20$ and $7L_\times/2$ instead of
$L_\times/2$. In fact the cross-visit coefficient is then four,
which we weaken to $7/2$. Before allowing for the rank on singleton
components, the estimate uses
$\sum_i\dim B_i\ge2\dim B$ for the space $B$ on all cross edges.
For the inequality, in a fixed order of these edges every
independent bit is independent also in each of its two incident
projections.

Negative costs occur only for one component with
$\lambda_i=\gamma_i=0$, $b+2L=6$, hence with exactly $2s-3$
old edges. The full list from \cite{AH} is
\[
\begin{array}{c|rrrr}
(s,b,L)&(4,4,1)&(5,0,3)&(5,2,2)&(7,0,3)\\ \hline
-k_i&2/5&4&17/10&2 .
\end{array}
\]
We count the closed triangles and the negative-cost groups as
separate objects. Each edge belongs to at most one of their old
interiors or closed triangles. A vertex belongs to at most one
group or occurs on at most two closed triangles.
\subsection{Using a whole component}

The next observation saves having to reconstruct many graphs from
the numerical data. Throughout this subsection use the restricted
optimum $S\subseteq\ker\xi$. The conclusions also hold when
$\xi=0$.

\begin{lemma}\label{lem:whole}
Consider a one-component group $A$ with $\lambda=0$ and at least
three vertices outside it.
\begin{enumerate}
\item If $(b,L)=(0,4)$, its lifted internal edges have a balanced
decomposition.
\item If $(b,L)=(2,2)$, its lifted internal edges partition into
balanced cycles and one simple path between the two cross ends.
\end{enumerate}
Consequently a pair of groups of the second kind with two unchanged
cross edges between them and no shared visit to $F$ can be decomposed
together, provided the combined weight is even.
\end{lemma}
\begin{proof}
Write $J_A$ for the ordinary connected quartic graph obtained on the
$s$ surviving vertices, closing the two cross ends by an extra edge
in the second case. There are no loops, also at this last edge,
since the cross bits would agree and force a local equality.
We allow parallel edges in this argument. The projection of $S$
on the local coordinates of $A$ is the full image of the cycle
space of $J_A$ modulo the full edge set. Indeed its rank is $s$
by \eqref{eq:rank}, and every projected vector gives even degrees,
using the common cross bit on the extra edge. In particular $s$
is odd. Each local rank is two.

For the arrangement on this image the matching number is
$(s-1)/2$ and every optimum in \eqref{eq:lov} uses the entire space.
Otherwise pull a cheaper optimum, or one of the same cost on a
proper subspace, back under this surjection. Use its grouping on
$A$ and restrict the remaining groups as before. The codimension
increases by exactly the local codimension, and no remaining rank
increases. This contradicts optimality or our choice of dimension.
By the quotient argument the maximum kernel vectors therefore
span the whole local space. By \eqref{eq:char} every even weighting
other than the unit weighting up to switching admits a balanced
decomposition there.

We check that this applies. In the first case the boundary of $A$
in $J$ has size six or eight. At size eight each visit is on a
different internal trail, so that each contributes a pair of
edges from $A$ to one outside vertex. A repeated vertex would
give a nontrivial cut of size at most four by adjoining it.
At size six, three internal trails use the four visits, one
of them using two consecutive ones. Again a repetition is
impossible, since it would give an outside vertex with at least
three neighbours in $A$. In the second case the boundary has
size six, and the two visits on internal trails are separate
and distinct for the same reason. These arguments are used
with at least three vertices outside $A$.
In both cases $J[A]$ is connected. Indeed its order is at least
five and a disconnection would require at least ten leaving edges.

Give each internal edge of $J_A$ the weight of its lifted trail.
On these edges the lifted discrepancy $\xi$ is a cut, since it
vanishes on all internal cycles. Switch it away. Now the weights
are one plus the number of visits modulo two. In the first case
the total is even. In the second, choose the weight of the new
edge to make it even. There is an internal edge with an odd
number of visits. Together with a path in $J[A]$ it makes a
cycle on which the weighting differs from the unit one.
Thus the local balanced decomposition exists. The distinctness
of the visits ensures simplicity on lifting. In the second case
delete the extra edge. The last assertion follows by joining
the two paths, whose interiors are disjoint by hypothesis.
\end{proof}

\begin{lemma}\label{lem:threegroup}
For a one-component group with $b=0,L=3$ and at least five
vertices outside it, its three outside
neighbours receive two edges each. If $\lambda=0$, the side
including those attachments is switching equivalent to the
unit weighting. In particular it has odd total. If in this case it contains
at most two unbalanced triangles and $4\le s\le11$, it admits
a triangle replacement.
\end{lemma}
\begin{proof}
The cut has size at least six, so the visits are on three different
trails. A repeated vertex is impossible by the cut bound. These
three outside neighbours form a separating triple in all the
applications, which have at least two other vertices.
Every cycle of the side respects the paired visits, so the
discrepancy is a cut when $\lambda=0$. Switch to unit weights.
If the closure has at most $14$ vertices, split it as in the proof
of Corollary~\ref{cor:one}. An end $K_5$ with no child would give
three actual triangles of the side on the edge between its two
private vertices. All three would be unbalanced. Thus the
induction applies. Switching back changes the corresponding
triangle bits by switches at the three terminals.
\end{proof}

\subsection{A short list for the remaining costs}

Here are details of the arithmetic used below. Suppose that every
component with $\lambda=0$ has triangle-free old interior. In
particular such a component of size four or five cannot have
$b+2L=6$. Assume no negative costs remain and all groups with
$b=0,L=3$ have been dealt with, including those with $\lambda=1$.
Write $B=m+2t-7(\Delta+2)$. For $B\le4$ the following list
suffices.
\begin{enumerate}
\item With no cross edges all groups are single components with
$\lambda=0$. The possible $(s,L)$, costs and contributions to $m$
are
\[
\begin{array}{c|rrrr}
 (s,L)&(5,4)&(7,4)&(9,4)&(5,5)\\ \hline
 k&0&2&4&4\\
 s+L/2&7&9&11&15/2
\end{array}
\]
\item If $b+2L\ge8$ for every component of size at least three
with $\lambda=0$, no cross edges are possible.
\item Without this extra condition, when $m=21$, $t=2$ and
$B=4$, the only additional possibilities consist of two
components with $(b,L)=(2,2)$ each, of sizes seven and nine,
or both of size seven with a further closed square.
\end{enumerate}

To verify the list, a one-component group with $\lambda=1$
costs at least $s-2+23b/20$. The only types of cost at most
four are $b=0,L=3$ at sizes four and six, already set aside.
With $\lambda=0$ and $b=0,2$, $s$ is odd. For $b=0$ this gives
the displayed table. For $b=2$ the cost is at least $3/10$
at $s=7,L=2$, and otherwise at least $23/10$, with the first
possibility excluded by the extra condition. At $b=4$ the cost
is at least $8/5$, attained only at $s=6,L=1$. The extra condition
raises it to at least $18/5$. At $b\ge6$ it is at least $39/10$
and at $b\ge8$ exceeds four.

With several components all $b\ge4$. If $\lambda+\gamma>0$
the cost is at least four, since each $q\ge s$. Otherwise lower
bounds on $q$ for sizes one, two, three and at least four are
$12/5,23/5,48/5,43/5$, respectively. For the triple, if $b=4$
at least two visits are needed to leave a forest, and the cases
$b=6,8$ give the same bound or more. These bounds give total cost
at least $11/5$ on at least four vertices. Thus under the extra
condition each group incident to a cross edge costs at least $11/5$,
and at least two groups would be needed.

In part (3) there are $18$ units of order available.
A group with several components needs at least eight cross
incidences elsewhere. Meeting them with another such group
or with a component having $b\ge6$ costs too much. With $b=2,4$
one would need two fours, a four and at least two twos, or at
least four twos. The costs or the order exclude these, since
each two of cost at most $9/5$ uses eight units of order.
Thus all groups are single and we can use the sharper costs
before the singleton allowance. These are at least three for
$b=4$, at least six for $b\ge6$, and at least one for $b=2$.
A four needs at least two more units of cost elsewhere. The
only cross groups left are two, three or four with $b=2$.
At most two fit, since the least order is $13/2$ for
$s=5,L=3$. The cross visits cost $7/2$ each and none fit.
At $b=2$ the possibilities of cost at most three have
$(s,L)=(7,2),(9,2),(5,3)$, of order $8,10,13/2$ respectively,
with costs $1,3,3$. Substitution in \eqref{eq:order} gives
exactly part (3).

We will also use the following variation with $B\le0$.
Allow at most two unbalanced triangles, sharing an edge if
there are two. Assume the restricted optimum and again exclude
the three-visit groups with $b=0$. Any triangle in a component
with $\lambda=0$ is unbalanced. Thus at most one group can have
a negative cost, other than a seven-set already excluded.
Indeed four or five vertices spanning $2s-3$ edges contain at
least two triangles. On five vertices this follows, for example,
by summing the endpoint degree bounds, or by deleting a triangle:
the remaining two vertices must give at least four further edges
and therefore one of them has two neighbours on the triangle.
A negative group then has $b=2$ or $4$.
With no negative group, zero cost for a single component
forces $20\mid b$ by the denominator of $63b/20$ and hence $b=0$
by size. Then $s+4L+7\lambda=21$ leaves only $s=5,L=4$
since $L=3$ was excluded. For several components the triple bound can fall
to $28/5$ and the bound for size at least four to $33/5$.
This still gives strictly positive cost. No new zero cost occurs.

If there is a negative group, every other group of zero
$\lambda$ has triangle-free interior. The $b=4$ negative group
of gain $2/5$ cannot pay for four cross incidences elsewhere.
The $b=2$ negative group of gain $17/10$ can pay only for
other groups of type $(7,2,2)$ besides closed groups of cost zero.
There are now no singletons. With the sharper coefficients the
gain is one and the opposite cost one, so there is exactly one
of each and no cross visit. This requires $B=0$.

\section{Atoms with specified vertices}\label{sec:specified}

In this section write \emph{unit} for weight one. A cycle is
unbalanced if its total weight is one. We use the cost convention
of Section~\ref{sec:account} for proper optima with $\Delta\ge1$. Recall that a negative-cost group
is a single component and spans exactly $2s-3$ edges of the
unpaired graph.

\subsection{A few general observations}

If a group has $b=0,L=3$, it makes a side as in
Lemma~\ref{lem:threegroup}. We use this only with at least five
other vertices. At $s=4,\dots,7$, if $6\le m-s\le15$,
Corollary~\ref{cor:small} disposes of it for any weights.
Up to $m-s=17$ this still works unless $s=5$ with even total
on the side, and in that case we have the additional test in
Lemma~\ref{lem:small}. At $s=7$ a unit triangle-free interior
also suffices by \cite[Lemmas~13.2 and 13.3]{AH}.
For $s=9,11$ with $\lambda=0$ in the restricted optimum use
Lemma~\ref{lem:threegroup} when the side has at most two
unbalanced triangles. Each replacement with $6\le m-s\le17$
gives a decomposition by strength.

A second observation concerns two components with $b=2,L=2$
joined by their two unchanged cross edges. They cannot share a
vertex on their internal visits to $F$, provided there are at
least three vertices outside the two components. Their two
boundaries of size six give a combined boundary of eight after
deducting the cross edges. Adjoining a shared vertex would
reduce it to four. Thus in the situation of
Lemma~\ref{lem:whole} they give a balanced decomposition whenever
the total weight on them, including these visits and the cross
edges, is even.

Here and below, charging an object to a vertex means that the
vertex is in its component, or on its closed triangle. Charging
to an edge requires the edge to be internal to the component
or on the triangle. Each vertex accounts for at most four units
of gain in \eqref{eq:budget} (the negative of a negative cost,
or two per closed triangle), and each edge belongs to at most
one object. An object need only be charged once.

\begin{lemma}\label{lem:oddstar}
Let $J$ be a simple quartic atom of order $19$, $21$ or $23$
with an even weighting differing from the unit weighting modulo
switching. Suppose two vertices $r,s$ meet all triangles and
all nonunit edges. At orders $19$ and $21$ suppose that at
most two triangles are unbalanced, sharing an edge if there are
two. At order $23$ suppose every triangle is balanced.
Then $J$ has a balanced decomposition.
\end{lemma}
\begin{proof}
If $\Delta\ge3$, at least $35-m\ge12$ units of gain are needed.
Only eight can be charged to $r,s$. Any uncharged negative-cost
group has triangle-free unit interior and hence is a seven-set
with $b=0,L=3$. Replace it as above. We may assume $\Delta=1$
and no decomposition. Since $\xi\ne0$, take the proper optimum
inside $\ker\xi$.

Every closed triangle is unbalanced, as is every triangle
internal to a component with $\lambda=0$. Hence $t\le1$, and
$t=0$ at order $23$. Among groups with $b=0,L=3,\lambda=0$,
those with $s=7,9,11$ admit replacement as above. At $s=5$
and $m\le21$ apply Lemma~\ref{lem:threegroup} as well. For
$m=23$ such a five-set is impossible by the triangle bound.
Larger such groups have cost at least four. At $\lambda=1$
the smallest possible cost is two. The residual possible
negative costs are exactly the ones allowed in the $B\le0$
variation in Section~\ref{sec:account}. Indeed $B=m+2t-21$,
and for $B>0$ every component with $\lambda=0$ has triangle-free
interior, since either there are no unbalanced triangles or
one is already on $F$ and a second would have to share an edge
with it. Thus $B\le2$ and the costs exclude the larger
three-visit groups, also when one cost is negative.

For $B\le0$ the variation gives $B=0$ and only groups of type
$(5,0,4)$, possibly with one pair of types $(5,2,2)$ and
$(7,2,2)$. No positive-cost closed trail fits. These groups
use seven units each, or fourteen for the pair. The remaining
order $m-3t/2$ is therefore $21$, since $35/2$ is impossible.
For $B=2$ a group with $b=0,L=3,\lambda=1$ could only be a
four-set. At $m=21$ replace it. At $m=23$ it leaves $35/2$
units of order to be filled by groups using seven each, impossible.
The cost check now leaves only groups with $b=0,L=4$ of size
five or seven, closed squares, or a pair of seven-sets with
$b=2,L=2$ and no cross visit, besides groups of cost zero.
Indeed several components cost at least $11/5$, and with the
sharper coefficients two cross groups already cost at least two
and use at least sixteen units of order at that cost.
For $m=21,t=1$ the remaining order $39/2$ is not integral.
For $m=23$ we have $t=0$.

In all surviving cases $t=0$. Every square on $F$ is balanced
because the discrepancy vanishes on it. Apply Lemma~\ref{lem:whole}
to the groups with $b=0,L=4$. Any single pair of cross groups
left has even combined weight by subtraction and the observation
above applies. This contradicts obstruction.
\end{proof}

\begin{lemma}\label{lem:evenstar}
Suppose a simple quartic atom has even total weight.
\begin{enumerate}
\item At order $22$, suppose two adjacent vertices meet all
triangles and all nonunit edges are incident to the first.
Then the atom admits a balanced decomposition.
\item At order $18$ suppose each triangle contains a specified vertex
or one of two specified edges. Suppose each nonunit edge is
incident to that vertex or is one of the two edges. Then a
balanced decomposition exists.
\item Under the hypotheses of part (2) at order $20$, either
there is a balanced decomposition or there is an induced
$K_{2,3}$ with four pairs of edges to four distinct outside
vertices. None of its internal or boundary edges is
incident to the specified vertex or equals a specified edge.
\end{enumerate}
\end{lemma}
\begin{proof}
If $\Delta=0$ we are done. Otherwise the required gain is at
least $28-m$. We can eliminate negative groups with $b=0,L=3$.
At seven vertices this follows by Corollary~\ref{cor:small},
as it does at five vertices for $m\le20$. At $m=22,s=5$
the first specified vertex is either internal, in which case
all changed weights are included and the total on the side
is odd, or outside, in which case only a single terminal could
have unequal weights. Lemma~\ref{lem:small} applies in either case.

Every remaining object is a closed triangle or contains a
triangle. A negative group now gives strictly less than two
units. In part (1) the two adjacent vertices account for at most
three closed triangles. If either vertex belongs to a negative
group, the gain is strictly below six. Thus at least three
closed triangles are needed. There are exactly three, exhausting
both vertices, since a vertex used twice contributes the joining
edge to one triangle. All remaining costs are zero, with no cross
edges or additional closed trails. For clarity, zero cost excludes
multiple components by the bounds in Section~\ref{sec:account},
and for a single component forces $b=0$ and $(s,L)=(5,4),(9,3)$.
The remaining order $35/2$ requires a nine-set. The nine-set and
its attachments miss the two vertices already exhausted. Its
unit triangle-free side has an available triangle by
Corollary~\ref{cor:one}. Replacement gives a strong atom of order
$13$.

In parts (2) and (3) the vertex and the two edges pay at most
eight in total. This proves (2). Equality in (3) requires exactly
four closed triangles, two at the specified vertex and one per
edge, exhausting all three resources. The remaining order is
fourteen, with only zero costs. It gives two five-sets of type
$(5,0,4)$. Each spans six edges by triangle-freeness and the four
visits, hence induces $K_{2,3}$. Its visits are separate and
at distinct vertices as in Lemma~\ref{lem:whole}, and none of
these edges can use an exhausted resource.
\end{proof}

\subsection{One or two expanded vertices}

A four-port fragment with unit internal weights offers a bit
at a pairing if its edges partition into two simple paths for
that pairing and even cycles, and each path has the specified
parity. Allow a path of length zero at equal ends. A
\emph{coherent} choice is a choice of offered bits of sum zero
over the three pairings. It is either the zero triple or the
triple that is zero at just one pairing $i$. On expanding a
vertex $r$ by the fragment, these choices allow the signing
$h_0$ or $h_0+d_{r,i}$, respectively, at the centre. Every
balanced decomposition lifts by routing its two visits to $r$.
We will also use disjoint passages, meaning that the two paths
are vertex-disjoint, with even total weight and balanced cycles
on the residue. They can join two unbalanced cycles meeting
only at the expanded vertex if the pairing of the passages
differs from that of the cycles. The port bits sum to zero, so
this joining has even total weight.

\begin{lemma}\label{lem:expand}
Let $J$ be a simple quartic atom, with unit edge weights.
\begin{enumerate}
\item Suppose $m=19$ or $21$ and every triangle contains $r$.
Expand $r$ by a fragment with a coherent choice. When the choice
is identically zero require disjoint passages at some pairing $i$
for $m=19$ and at every pairing for $m=21$.
For a nonzero choice let $i$ be the pairing where the choice
is zero. In that case, at $m=21$ suppose either
disjoint passages are available at some pairing different from
$i$, or two triangles through $r$ cannot induce the pairing $i$.
The expanded graph has an even-cycle decomposition.
\item Suppose $m=19$ and every triangle contains $r$ or $s$.
At each of $r,s$ expand by two vertices joined by two edges of
weight zero. Each of the two new vertices receives two of the
old incidences. A pairing joining incidences at the same new
vertex will be called the cap. Suppose every triangle using
$r$ and inducing its cap also contains $s$, and conversely.
The result has a balanced cycle decomposition.
\end{enumerate}
\end{lemma}
\begin{proof}
In part (1) at order $19$ with a nonzero coherent choice
we use \cite[Lemmas~14.4 and 14.5 and the intervening argument]{AH}
for $h_0+d_{r,i}$. Here is a common proof for the remaining
cases, including the nonzero choice at order $21$.
In part (2) put $i$ equal to the cap at $r$. Both expansions
offer the zero triple, using the balanced digon for a cap and
one edge on each passage for the other pairings. The cap
passages are disjoint.

Write $h$ for the corresponding weighting at the centre.
As in Lemma~\ref{lem:oddstar} the charge to one or two vertices
and replacement of any other negative seven-set exclude
$\Delta\ge3$. Suppose the asserted decomposition fails.
For $h=h_0+d_{r,i}$ take an optimum in $\ker d_{r,i}$ by
\eqref{eq:char}. For $h=h_0$ use the repair argument in
Section~\ref{sec:account} with this same $i$. A nonzero value
$d_{r,i}(w_I)$ would give a decomposition after expansion, using
the disjoint passages at $i$. Hence again there is a proper
optimum in $\ker d_{r,i}$. In either case take $r\in F$ with
the pairing $i$. For part (1) at order $19$ this is exactly the
reduction required in \cite[Section~14, after Lemma~14.4]{AH}.
The ensuing case analysis and Lemma~14.5 there give an ordinary
decomposition of $J$, which lifts by the zero choice. This use of
the previous case analysis is important when the fragment supplies
disjoint passages only at $i$. Reconnecting two triangles already
paired by $i$ would require a different pairing.

A closed triangle through $r$ uses that pairing. Hence every
closed triangle in part (2) contains $s$. In both cases $t\le2$.
At $t=0$ in part (2), the required gain of two is impossible.
Indeed after replacing any negative group with $b=0,L=3$ by
Corollary~\ref{cor:small}, at most one remaining negative group
can use $s$ and its gain is less than two. If $t>0$ in part (2)
we have $s\in F$. Thus in every remaining case the interiors
off $F$ are triangle-free.

Remove all possibilities with $b=0,L=3$ and cost at most
$B=m+2t-21\le4$. The seven-sets and the possible six-set
admit replacement by Corollary~\ref{cor:small}. Smaller sets
would contain triangles off $F$. For sizes nine and eleven
the only possibility within budget has $\lambda=0$. The
side is switching equivalent to the unit weighting. A terminal
which is one of the specified vertices and has used a visit
on a closed triangle has at most two edges left on the side.
All triangles on the side must use a specified terminal,
each of which has degree two there, so at most two occur.
Lemma~\ref{lem:threegroup} applies. For completeness the
cost-four possibility $s=13$ uses $29/2$ units of order and
can arise only at $m=21,t=2$. The remaining $7/2$ cannot be
filled at zero cost.

Now the short list of Section~\ref{sec:account} applies.
For $t=1$ the remaining order is a half-integer. At $B\le2$
all remaining contributions are integers, including a possible
pair of cross groups as in Lemma~\ref{lem:oddstar}. This excludes
$t=1$. For $t=0$ at order $21$ only three groups of type
$(5,0,4)$ fit. For $t=2$ at order $19$ use the $B=2$ list.
At order $21$ use the $B=4$ list. The entry $(5,5)$ in the
$(s,L)$ table would leave $21/2$ units at zero cost after
the triangles, impossible. Thus only groups with $b=0,L=4$,
closed squares, and possibly a single pair with $b=2,L=2$
occur besides the triangles.

In each case use Lemma~\ref{lem:whole} and decompose the
squares. The even total needed on a pair of cross groups
follows by subtraction, since the closed triangles, when
present, have weight one each. With no triangles lift the
decomposition. With two, they meet in just the common specified
vertex since the graph is simple. In part (1) use disjoint
passages at a different pairing to merge them, and in part (2)
merge at $s$ using its cap. Indeed at most one of the two
triangles through $s$ can also use $r$, so the pairing at $s$
differs from the cap. The other expansion at $r$ preserves
simplicity and balance by its zero offers. This completes the proof.
\end{proof}

\section{The even order and four-edge cuts}\label{sec:ordinary}

\begin{proposition}\label{prop:even28}
Every simple triangle-free quartic atom of order $28$ admits
an even-cycle decomposition.
\end{proposition}
\begin{proof}
Take unit weights. We may assume $\Delta\ge2$ and thus $S\ne W$.
There are no closed triangles. The only negative costs in
\eqref{eq:budget} come from $(s,b,L)=(7,0,3)$. Write $p$ for
their number. Each gives a side of a separating triple, with
its three neighbours in $F$. The same is true for a group with
$b=0,L=3$ and size nine or eleven. All these sides give
available triangles by Corollary~\ref{cor:one}.

We can replace any two such groups whenever their combined
order is at least eleven and at most twenty-two. In fact the
outside neighbours of the second still form a separating triple
after the first replacement. The second group and its six
attachments are unchanged, and there are still vertices outside
this group and its three neighbours. In particular the neighbours
are independent in the new atom, even if one was on the first
triple. After both replacements the final atom has order between
six and $17$ and the total weight remains even. Use strength
and lift twice.

This suffices if $p\ge2$. For $p=0$ the budget is zero and all
costs vanish. There are only five-sets with $L=4$ and nine-sets
with $L=3$, all with $b=\lambda=0$. Indeed the single-group
zero-cost equation is as at the end of Section~\ref{sec:account}
with $L=3$ now allowed. Their order contributions are seven
and $21/2$, so there are four five-sets or there are two
nine-sets and one five-set. Use Lemma~\ref{lem:whole} in the
first case and replace the two nine-sets in the second.

For $p=1$ a nine- or eleven-set as above would suffice.
Otherwise, after the seven-set the order left is $39/2$ with
cost at most two. A $\lambda=1$ group with $b=0,L=3$ of cost
at most two would have size four, contrary to triangle-freeness.
No group with several components fits. The sharper cost bound
allows cross edges only in a pair of seven-sets with $b=2,L=2$
and no cross visit. These use sixteen units. All other remaining
contributions to order are integral by the short list, including
the contribution of any square. This excludes $p=1$ and proves
the proposition.
\end{proof}

\begin{lemma}\label{lem:poles}
A triangle-free shore with nine or ten vertices at a split of a
simple $4$-edge-connected quartic graph, all edges of unit weight,
admits a nonzero coherent choice or admits disjoint passages at
some pairing and a zero coherent choice.
\end{lemma}
\begin{proof}
Coherence follows from the four-port argument in \cite[Sections~2
and 3]{AH}. The closure has order at most eleven, and the bare
vertices off the contracted root cannot contain a clique of order
four. If the four ports have different terminals there are
disjoint passages for at least one pairing. Here is the finite
verification of this last statement. In the complete lists of
simple quartic graphs of orders ten and eleven take each deletion
of a vertex that leaves a triangle-free graph. This covers the
required shores since their closures are simple in this case.
There are $22$ and $41$ deletions, respectively. The file
\texttt{poles.jsonl} gives two vertex-disjoint paths and the
even cycles on their complement for each deletion. A search
extends paths to unused vertices and closes cycles at the
first remaining edge. A separate check intersects the vertex
sets of all triangles to select the deletions. It checks
disjointness, the four path ends against the neighbours of
the deleted vertex, vertex simplicity, cycle lengths, and
exhaustion of the edge set and of the ordered deletion list.

If two ports have a common terminal $v$, there are exactly
two there by the cut bound. Delete $v$ from the shore. The
smaller shore still has boundary four, and therefore has a
coherent choice as well. Its cap pairs the two edges towards
$v$ together. If it offers zero at the cap, take that offer
and use the zero-length outer passage at $v$. Close the other
inner passage through $v$ as an even cycle. This gives disjoint
outer passages. The passage closed through $v$ has distinct ends, since
parallel edges to $v$ are impossible. If the cap offers only one,
the two through bits in a coherent choice differ. At either
through pairing of the original shore we may use either of
these inside pairings by choosing the order of the two edges
at $v$. This complements the chosen bit by the single joining
edge and supplies both bits at each through pairing. With any
available cap bit this permits a nonzero coherent choice.
\end{proof}

\begin{proposition}\label{prop:split}
Every simple triangle-free $4$-edge-connected quartic graph
on $27$ or $28$ vertices with a split admits an even-cycle
decomposition.
\end{proposition}
\begin{proof}
Use the tree from a complete splitting along cuts of size four.
Each tree edge corresponds to a cut in the original graph.
The orders of the nodes minus two sum to the original order
minus two. Each nontrivial branch at a node replaces one vertex
by at least seven, by the triangle-free edge bound on a shore
spanning $2s-2$ edges. If all nodes have order at most $17$,
use the central node argument of \cite[Sections~11 and 14]{AH}.
At most one node exceeds order $15$ by the sum formula.
Otherwise the largest node has order $m$ between $18$ and $22$
and has just one expanded vertex $r$, meeting every triangle.
The attached shore has a coherent choice by the four-port
argument, since its closure has order at most twelve. The
effective signing differs from the unit signing only at $r$.
For $m=18,20$ apply \cite[Proposition~7.2 and Lemma~18.2]{AH},
using any neighbour for the second vertex at order $20$.
For $m=22$ use Lemma~\ref{lem:evenstar}(1).
For $m=19$ combine Lemmas~\ref{lem:poles} and~\ref{lem:expand}.

At $m=21$ the shore has seven or eight vertices.
By the elementary classification in the proof of
\cite[Theorem~14.1]{AH} it is $K_{3,4}$ or $K_{4,4}$ minus
two edges, respectively. In the former the four port ends lie
in the larger class. Every pairing has disjoint even passages
through different vertices in the smaller class, with bipartite
Eulerian residue. In the latter there are two ports per class
and the coherent choice vanishes just at the within-class
pairing $i$. If the two missing edges are disjoint, the two
other edges between their ends give disjoint passages at a
different pairing with bipartite Eulerian residue. If the
missing edges meet, two ports of one class have a common
end. A triangle through $r$ using that pair would give an
actual triangle at this end. In particular two triangles
through $r$ cannot induce $i$. Lemma~\ref{lem:expand} finishes
the proof.
\end{proof}

\section{Six-edge cuts at order 27}\label{sec:arms}

\begin{proposition}\label{prop:arms}
A simple triangle-free quartic atom $G$ of order $27$ with
a six-edge cut having at least three vertices on each side
has an even-cycle decomposition.
\end{proposition}

Start on the smaller shore. Transfer any vertex with two ports
to the other side until the smaller shore is a core $P$.
Both shores stay tight. Write $s=|P|$ and $W=G-P$, of order
$w=27-s$. If $W$ admits reduction to a core of order at most
$15$, use \cite[Theorem~12.1]{AH}. We may therefore suppose no
such reduction exists. In particular $w\ge16$ and
\[
                        s\in\{6,8,9,10,11\}.
\]
The smallest core is $K_{3,3}$, and at seven vertices the tight
graph $K_{3,4}$ minus an edge is not a core.

Call the six ports of $P$ labels, and their neighbours in $W$
contacts, counted with multiplicity. A repeated contact carries
two labels on nonadjacent vertices of $P$. There can be no higher
multiplicity by tightness. For a set $U$ of distinct contacts let
$f(U)$ count those with only one label. Then
\begin{equation}\label{eq:terminal}
                       |E(W[U])|\le f(U).
\end{equation}
Indeed the sum of their degrees in $W$ is $2|U|+f(U)$, and
deleting them must remove at least $2|U|$ edges. In particular
the repeated contacts are independent. Deleting them all
preserves tightness, so their number $k$ is at most $w-16$.
When $k=w-16$ the resulting graph must be a core. Thus no
repeated contact can be adjacent to a single contact, and no
two repeated contacts can have a common neighbour in $W$.
We use also that $W$ and its tight reductions are connected.
A disconnection contradicts the count $2w-3$ on summing the
bounds for the components, with every vertex of degree at
least two.

\subsection{Two adjacent vertices}

Partition the labels into triples $X,Y$. Replace $P$ by
adjacent vertices $r,s'$ receiving the respective triples.
Use even-sum vectors $(a_i:i\in X)$ and $(b_j:j\in Y)$
of bits. Give their arms weights $1+a_i$ and $1+b_j$, and
give every other edge weight one. The total is even.
For each $i\in X,j\in Y$ require a partition of $P$ into
even cycles and three simple paths
\[
\begin{array}{c|ccc}
\text{ends} &X\setminus\{i\}&Y\setminus\{j\}&\{i,j\}\\ \hline
\text{parity}& a_i & b_j &1+a_i+b_j .
\end{array}
\]
Require the first two paths to be vertex-disjoint. These data
lift any balanced decomposition. The cycle using $rs'$ specifies
$i,j$. Its segment across the replacement has the prescribed
weight, as do the other passages by the even sums. The first two
paths can be used on a common cycle, since they are disjoint.
The third cannot be used together with either of the first two
on the same simple cycle at the centres. Each passage gains two
joining edges on lifting. This proves simplicity and parity,
also when a digon at a repeated contact is lifted to a cycle.

Suppose first that no contact repeats within a triple. The new
graph is simple. A nontrivial cut of size at most four must
separate $r,s'$, since otherwise the shore in $W$ has unchanged
boundary. For $U\subset W$ write $\delta^*(U)=4|U|-2|E(W[U])|$.
The cut on $U\cup\{r\}$ has size
\[
             \delta^*(U)+4-2|E(r,U)|.
\]
A singleton $U$ costs at least six, and the same argument applies
at the other end. Thus equality at four is the only possibility,
with both sides in $W$ tight, each containing its three assigned
contacts. There are then exactly three edges of $W$ between them.
Such a split is impossible if any contact is shared by the
triples or if at least four old edges join contacts in different
triples.

When all contacts are distinct, at most one unordered partition
of them can give a split. Otherwise choose tight sets $U,V$
for two different partitions, orienting them to have exactly
two contacts in common. The intersection and the complement of
the union each contain two contacts. By submodularity of
$\delta^*$ both the intersection and union are tight, since
$\delta^*(U)=\delta^*(V)=6$ and both new values are at least six.
But the union contains four contacts, leaving just two edges
towards its complement in $W$. This gives boundary four on
that complement, impossible.

We also use a contraction when exactly one contact $z$ repeats
within a triple, say $X$, with equal arm weights. Contract the
two parallel edges together with their ends $z,r$ to one new
centre. Any balanced decomposition after
contraction lifts. For
the cap use the balanced digon and the two zero-length passages.
For the other pairings use one edge on each passage. If their
common weight is one, assign bit one to the two ports at one
end when contracting, and zero to the other two. This adds the
needed bit to each through passage, with no effect on a cap.
In particular the two port bits may be put on the $r$ side.
For the labelling above, instead one may switch at $r$ first
if necessary.

After contraction the outside graph is $W-z$, still tight.
The triple for the new centre consists of the two neighbours
of $z$ in $W$ and the remaining contact of $X$. We require
this contact to be different from both neighbours. The preceding
cut analysis now applies verbatim. If another contact was
already shared, or if a neighbour of $z$ is a contact of $Y$,
some contact in the new triples is shared. When neither happens,
two different choices of the third contact for this fixed $z$
suffice, by uniqueness of the possible split.

\subsection{The six-vertex case}

For $K_{3,3}$ write the classes as $x_1,x_2,x_3$ and
$y_1,y_2,y_3$ with contacts $u_i,v_i$, respectively. No $u_i$
equals a $v_j$. Delete the square on $x_1,x_2,y_1,y_2$ and
suppress its four vertices. This leaves adjacent centres
$y_3,x_3$, the first joined to $u_1,u_2,v_3$, the second to
$v_1,v_2,u_3$. The first two arms in each triple have weight
zero and all other edges have weight one. Lifting subdivides
these four arms once and restores the square.

If there is no repetition take $u_1,u_2$ nonadjacent and
$v_1,v_2$ nonadjacent, possible by triangle-freeness. If the
choice of unordered triples is unique, each original class of
three contacts spans two edges, giving four edges crossing the
partition. Otherwise choose a partition avoiding a split. In the
resulting atom of order $23$ every triangle contains exactly one
zero-weight arm, so all triangles are balanced. The weighting
differs from the unit weighting modulo switching. Indeed $W$ is
connected and the arm weights at each centre are nonconstant.
Lemma~\ref{lem:oddstar} applies.

If $u_1=u_2=z$ after possible relabelling, contract as just
described. The parallel edges have weight zero, so now only the
other centre has nonunit edges. With a repeated $v$ take it as
$v_3$. It is nonadjacent to $z$ and is shared after contraction.
With the $v_i$ distinct take $v_3$ nonadjacent to $z$, which
has just two neighbours in $W$. If either neighbour is any
other contact there is a shared contact after contraction.
Otherwise all three choices of $v_3$ work for simplicity and
at most one can give a split. Apply Lemma~\ref{lem:evenstar}(1)
at order $22$.

\subsection{An alternative using a path}

Here we use $s=10,11$, or $s=9,k=2$. Fix an odd simple path
between two labels whose contacts $x,y$ are distinct. Replace
this path and its two joining edges by the unit edge $e=xy$.
Attach a vertex $r$ to the four other contacts, using four
weights of even sum. For each of the three pairings require
two simple paths on the corresponding labels in $P$, avoiding
every vertex of the fixed path. Their respective parities must
be the sums of the corresponding arm weights. The paths and the
fixed path must leave even cycles. This suffices for lifting,
including when a cycle uses $e$ and $r$ together.

Require equal arm weights for a double contact at $r$. In the
case $s=9,k=2$ require the fixed path to use one label of a
repeated contact and one single label. Thus in every case there
is at most one double contact at $r$. Contract it with $r$ as
above if present. In these contractions put any needed port
bits on the $r$ side, so only the new edges incident with
the centre can have nonunit weights.

Write $W'$ for the remaining outside graph before adding $e$
and the four arms. It is tight of order sixteen or seventeen.
There are four distinct contacts at the final centre. Indeed,
whenever a contraction occurs we have $k=w-16$ before it, and
the degree observation following \eqref{eq:terminal} applies.
The only possible repeated contact among all six ends on $W'$
is one of $x,y$. Every other vertex has degree at least three
in $W'$. The edge $e$ may be parallel to an old edge.

Let $J$ be the resulting graph on $17$ or $18$ vertices.
For a nontrivial cut take the shore $U\subset W'$ away from
the final centre. Its boundary is $\delta^*(U)$, now computed
in $W'$, less two if both $x,y\in U$. Thus $J$ is
$4$-edge-connected, and any split has $U$ tight, containing both
ends of $e$. Its complement in $W'$ cannot have one or two
vertices. Those vertices all have degree at least three and their
deletion would remove at least three or five edges, respectively,
exceeding twice their number. Hence $|U|\le14$.

If $J$ is an atom, it is simple. Use strength at $17$ or
\cite[Lemma~18.2(1)]{AH} at $18$, since every triangle contains
the centre or $e$. Otherwise root the splitting tree at the node
containing the final centre. Every branch off it must contain both $x,y$, so there is
just one branch. The node has order at most $17$,
and every branch off it is a pole of at most fourteen vertices
with unit weights inside. It has no $K_4$ since every triangle
off the centre contains $e$. Its closure has order at most $15$.
The four-port rules of \cite[Sections~2 and 3]{AH} give coherence
and flexibility, allowing an effective even weighting at the
root node. Use strength there, with repair at a non-bare
vertex if the node is $K_5$ as in \cite[Lemma~3.2]{AH}.
This proves the path reduction.

\subsection{Coverage of the reductions}

\begin{lemma}\label{lem:links}
The following choices are always available for a core $P$
and contacts as above.
\begin{enumerate}
\item At order eight with $k\le2$, there is a two-centre
choice, possibly with the stated contraction, avoiding a split.
Without contraction the vectors are not both zero and the
resulting graph has at most two unbalanced triangles, sharing
an edge if there are two.
\item At order nine there is a two-centre choice with no
contraction avoiding a split, or $k=2$ and the path reduction
applies.
\item At orders ten and eleven the path reduction applies.
\end{enumerate}
\end{lemma}
\begin{proof}
This is a finite routing check. We use the tight core list of
\cite[Section~12]{AH}, rechecking coverage for orders eight
through eleven. To recall the check, a core is $2$-connected
by tightness, and its six degree-three vertices admit a perfect
matching of nonedges by the completion argument there. Count
labelled simple quartics with a matching of three edges whose
deletion leaves a $2$-connected triangle-free graph. Count the
same objects by completing the fragment representatives with
each possible matching of nonedges. On both sides check the
orbit sizes and distinctness as in Section~\ref{sec:verification}.
The independent labelled quartic count there and the equality
of the two marked counts certify the fragment list. Keep the
tight graphs by testing every vertex subset. The common counts
are $23\,520$, $2\,404\,080$, $272\,462\,400$ and
$32\,088\,117\,600$, giving $2,5,32,184$ cores, respectively.

The certificate \texttt{links.jsonl} supplies the paths and
residual cycles for each proposed choice. The search grows
simple paths and tests the residue by closing cycles on its first
remaining edge. The independent reader checks endpoint labels,
simplicity, the required disjointness and parities and exact
edge use in all nine or all three rows. It then takes all sets of
$k\le\min(2,11-s)$ disjoint pairs of nonadjacent labels as
the possible repetitions. At order eight it additionally tries
all subsets of edges on the $6-k$ contacts consistent with
triangle-freeness, degrees in $W$ and \eqref{eq:terminal}.
These data suffice to list every triangle at the two centres,
since $W$ itself has none. No condition on unlisted edges of
$W$ is used beyond the cut analysis.

For a simple two-centre choice the reader requires a repeated
contact separated between the centres, four old edges crossing
the assignment, or two distinct unordered partitions. For a
contraction it requires a shared contact afterwards or two choices
of the third contact at the contracted pair. The path check
tests distinct ends, equal bits on repeated arms and the extra
condition at order nine. The counts of accepted inputs, including
the contact data, are
\[
\begin{array}{r|rrr}
s&\text{two centres}&\text{after contraction}&\text{path}\\ \hline
8&12\,648&2\,293&0\\
9&178&0&3\\
10&0&0&391\\
11&0&0&184 .
\end{array}
\]
The certificate need only supply enough choices to pass these
tests. Completeness of the path search is unnecessary.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:arms}]
At order eight a simple two-centre choice gives an atom of
order $21$ for Lemma~\ref{lem:oddstar}. Its discrepancy is
nonzero since a nonzero even triple makes its arm weights
nonconstant while $W$ is connected. After contraction, or for
a simple two-centre choice at order nine, use
\cite[Lemma~18.2(2)]{AH} at order $20$ with adjacent centres.
The alternative reductions in Lemma~\ref{lem:links} were
proved above.

The remaining possibility is $s=8,k=3$. The three contacts
form a separating triple. The side with interior $P$ has two
available triangles by Corollary~\ref{cor:one}, so choose one
of weight one on exactly one edge. This gives a simple atom of
order $19$. The contacts are independent in $W$ and have
disjoint neighbourhoods there by $k=w-16$. Thus the new
triangle is the only triangle. Two of its vertices meet it
and both changed edges. The discrepancy is nonzero since two
edges cannot be a cut. Apply Lemma~\ref{lem:oddstar} and lift.
Together with the six-vertex case this proves the proposition.
\end{proof}

\section{Order 27 with no small cut}\label{sec:cutbound}

It remains to consider a triangle-free quartic atom $G$ of order
$27$ in which
\begin{equation}\label{eq:cutbound}
    |\delta_G(U)|\ge8\qquad (3\le |U|\le24).
\end{equation}
We use the square and hexagon reductions of \cite[Sections~15--17]{AH}.
We give the additional choices and the rank calculation in detail.

\subsection{Squares and twins}

Assume first that there is a square. Two vertices with the same
neighbours are called twins. If there are twins, take them and
their four neighbours as $D$, inducing $K_{2,4}$. Otherwise use
a square for $D$. The eight boundary edges leave in four pairs,
one at each vertex of degree two in $G[D]$. Delete $D$ and
suppress each such pair to a new edge, called a mark, on its two
outside ends. In the resulting graph $H$ let $M$ be the four
marks. Give them weight zero, leaving all old edges of weight
one. A balanced decomposition lifts since the four subdividing
vertices are distinct and $G[D]$ has an even-cycle decomposition.

Use the following choices of \cite[Section~16]{AH}. Prefer twins
whose marks form a triangle and a disjoint edge, if possible.
We call them preferred twins. A marked triangle necessarily has
this form together with the remaining mark, by the degree bound
below. With no twins, choose a square for which at most one
triangle of $H$ contains exactly two marks. To recall why this
is possible, a common end of two marks is an extra common
neighbour of opposite vertices of the square, at most one per
opposite pair since there are no twins. If every square has two
such extra neighbours, take two vertices $u,v$ with three
common neighbours $x,y,z$. Each pair among $x,y,z$ has an extra
common neighbour by the hypothesis on squares. These are distinct
by \eqref{eq:cutbound}, which forbids $K_{3,3}$. On the square
with vertices $u,v,x,y$, the marks from $x,y$ share an end but
their other ends are both adjacent to $z$ and are nonadjacent.
Thus at most one triangle has two marks.

A mark is never parallel to an old edge. A vertex outside $D$
has at most two neighbours in $D$, and two vertices with two
such neighbours each are nonadjacent. This follows on adjoining
one or both to $D$ in \eqref{eq:cutbound}. The mark degrees
are therefore at most two and the vertices of mark degree two
are independent on the old edges. In the square case parallel
marks would imply twins. In the twin case, if there are two
parallel marks with ends $u,v$, enlarge $D$ by $u,v$ and
perform the reduction with this enlarged $D$ instead. Indeed
$u,v$ are nonadjacent and the four edges added to $G[D]$ form
a square, preserving its decomposition. Two old degree-two
vertices have become degree four and $u,v$ have degree two
inside, so the same four-pair rule and all the degree conclusions
still hold. Do this just once. In particular
\[
              m=|H|\in\{19,21,23\}.
\]
An enlargement implies there are no preferred twins, by our
choice. This enlargement handles, in particular, cases where
a parallel pair and an additional vertex together lie on a
small shore of a split.

Every $s\ge3$ vertices of $H$ span at most $2s-4$ old edges
by \eqref{eq:cutbound}. For $U\subset V(H)$ we have
\begin{equation}\label{eq:old}
     |\delta_G(U)|=|\delta_H(U)|+2|E(H[U])\cap M|.
\end{equation}
Hence a nonsingleton shore of a four-edge cut needs at least
two internal marks, and one of a cut of size at most two needs
at least three. For shores of size two use simplicity of old
edges and the absence of parallelism with an old edge.
Consequently $H$ is $4$-edge-connected. Every split has exactly
two marks on each side and no mark across it. A marked triangle
is impossible if $H$ splits.

We will recognize preferred twins in two ways. If a five-set
induces $K_{2,3}$ in $G$ and its eight boundary edges go in
pairs to four distinct outside vertices, then its two vertices
of degree three inside are preferred twins. Every pair joins
vertices of a single class by triangle-freeness. Thus these
two vertices have a common fourth neighbour, and the other
three pairs must give all three pairs on the class of size
three. This proves preference. The same applies if in $H$ the
five-set spans six old edges and one mark, with six unmarked
attachments in pairs to three distinct vertices. The old edges
give $K_{2,3}$ and the marked pair goes to a fourth vertex in
$D$ on lifting.

\subsection{Choosing a square in the presence of a split}

\begin{lemma}\label{lem:changesquare}
When $G$ has no twins, the square can be chosen with the
stated triangle preference and with every shore of a split
of $H$ of size at least six.
\end{lemma}
\begin{proof}
Start with the preceding choice. Since $H$ is simple, any
smaller shore $U$ has order four or five. Its two marks
come from opposite vertices of $D$, since adjoining their
two source vertices to $U$ would otherwise yield a boundary
of size six in $G$. Write $D=p x q y p$ with these sources
$p,q$. For $|U|=4$ the old edges form a square with marks its
diagonals. For $|U|=5$ they give $K_{2,3}$ and the two marks
share an end on its larger class. Indeed a mark on the smaller
class would give twins.

In the first case write $U=a b c d a$ with $p$ adjacent to
$a,c$ and $q$ to $b,d$. Write $z_i$ for the remaining neighbour
of $i\in U$ outside $U\cup D$. The four $z_i$ are distinct, by
triangle-freeness on adjacent pairs and absence of twins on
opposite pairs. Interchange $b,d$ if necessary so that $z_b$
is not adjacent to both $x,y$. Otherwise $x,y$ would be twins.
Use the new square $p a b c p$. Its marks are
\[
                      xy,\quad qz_b,\quad dz_a,\quad dz_c.
\]
Thus it meets the triangle preference. A small shore containing
$d$ would need the last two marks. It would have to be a five-set
and need both old neighbours of $d$, including $q$. But $q$ is
incident to another mark, impossible. A small shore avoiding $d$
would need the first two marks and hence would have to be a
four-set. Then $z_b$ would be adjacent to both $x,y$.

In the second case take classes $a,b$ and $c,d,e$ with $p$
adjacent to $c,d$ and $q$ to $c,e$. For $i=a,b,d,e$ let $z_i$
again denote the remaining neighbour outside $U\cup D$. We have
$z_a\ne z_b$ since there are no twins, and neither can equal
$z_d$ or $z_e$ by triangle-freeness. Use the square $a d b e a$.
The marks are
\[
                    cz_a,\quad cz_b,\quad pz_d,\quad qz_e.
\]
Even if $z_d=z_e$, the last two cannot give a triangle with an
old edge since $p,q$ are nonadjacent. A small shore containing
$c$ is impossible because its two old neighbours $p,q$ are
incident to the other two marks. A four-set using the last two
marks would need $p,q$ adjacent. A five-set would need
$z_d=z_e=z$ with $p,q,z$ on the larger side, joined to $x,y$
since $c$ is unavailable. But then $U\cup D\cup\{z\}$ in the
original graph has boundary at most four. This violates
\eqref{eq:cutbound} and completes the proof.
\end{proof}

\begin{lemma}\label{lem:splitmarked}
If $H$ has a split, it admits a balanced decomposition.
\end{lemma}
\begin{proof}
Each branch cut has exactly two internal marks on either side.
Thus the tree of a complete splitting is a path. At $m=23$ every
shore has order at least six by Lemma~\ref{lem:changesquare},
and at $m=21$ every shore has order at least four since parallel
marks would already have caused enlargement. At $m=19$ every
shore has order at least two. Hence a largest atom has order at
most $18$. If it has order at most $17$, root there. All other
nodes have order at most $15$ by the order sum. Each outer
branch supplies coherent, flexible passages by
\cite[Lemma~15.2(2)]{AH}, since any two-vertex leaf consists
of two parallel marks. At the root use strength or the $K_5$
repair as before.

A node of order $18$ has just one branch by these same shore
bounds, and that branch again supplies coherent passages. Its
contracted vertex and the two remaining marks account for every
nonunit edge and every triangle, in the sense that each triangle
contains this vertex or one of the marks. Apply
Lemma~\ref{lem:evenstar}(2) and lift.
\end{proof}

\subsection{Joining two unbalanced triangles}\label{sec:twoodd}

Here we give the remaining short routing calculation for the
square reduction. Suppose a graph on seven vertices has ten
edges, is simple and triangle-free, and has degrees between two
and four. Complete the degrees to four by adding four vertices
of degree two, each joined to two distinct nonadjacent original
vertices. Call these new vertices contacts.

\begin{lemma}\label{lem:fourcontacts}
For any two selected contacts $u,v$ the edges of this graph
on eleven vertices can be partitioned into two simple $u,v$-paths
and even cycles with one of the following guarantees.
\begin{enumerate}
\item Both paths avoid the other two contacts.
\item There exists a further contact $w$ such that, for either
choice of common parity, exactly one path uses $w$ and both
avoid the fourth contact.
\end{enumerate}
\end{lemma}
\begin{proof}
In the bipartite case the two classes have sizes four and three
by the edge count. Exactly two edges are missing and they
cannot have a common end in the larger class. Otherwise take
a shortest odd cycle, necessarily a pentagon since the graph
has ten edges. The two remaining vertices have at most two
neighbours each on the pentagon. Thus they are adjacent and
their neighbour sets on the pentagon are disjoint independent
pairs. This gives just one case up to symmetry. With vertex
labels starting at zero the edge lists are
\[
\begin{array}{c|l}
 A&04,\ 05,\ 06,\ 14,\ 15,\ 16,\ 25,\ 26,\ 35,\ 36\\
 B&04,\ 05,\ 06,\ 14,\ 15,\ 16,\ 24,\ 26,\ 35,\ 36\\
 C&03,\ 04,\ 06,\ 14,\ 15,\ 16,\ 24,\ 25,\ 26,\ 35 .
\end{array}
\]

\makeatletter
\newcommand{\sevenrows}{A & 01232434 & 524 & 560/1367 & 317/1916 & 0/1794 & 1745/1407 & 1020 \\
A & 02123434 & 1964 & 1739/338 & 1766/419 & 1266/1158 & 1293/1077 & 675 \\
A & 02132434 & 281 & 1289/446 & 515/1649 & 996/1635 & 1293/690 & 1020 \\
A & 03122434 & 524 & 1964/821 & 1775/608 & 1779/366 & 276/843 & 1020 \\
A & 03132424 & 515 & 1253/599 & 1262/680 & 1770/2166 & 1779/2085 & 414 \\
B & 01232345 & 1991 & 2009 & 1703 & 387 & 603 & 639 \\
B & 01232534 & 1991 & 161/317 & 560/2159 & 1383/2037 & 387/1167 & 396 \\
B & 02132345 & 1991 & 1271 & 281 & 258 & 1977 & 1368 \\
B & 02132534 & 1991 & 1526/443 & 599/2138 & 1401/1239 & 1050/444 & 1125 \\
B & 03122345 & 1994 & 497 & 1001 & 1761 & 528 & 2097 \\
B & 03122534 & 1994 & 1802/1721 & 2018/604 & 799/609 & 681/2060 & 1854 \\
C & 01233456 & 1756 & 143 & 1279 & 396 & 647 & 549 \\
C & 01233645 & 1756 & 2015 & 2008 & 1077 & 1451 & 549 \\
C & 02133456 & 1756 & 320 & 1039 & 1770 & 1052 & 549 \\
C & 02133645 & 1756 & 2099 & 2017 & 510 & 467 & 549 \\
C & 05123436 & 1883 & 1756 & 46 & 1509 & 798 & 1622 \\
C & 05132346 & 527 & 1271 & 1784 & 737 & 1772 & 1829 \\
 }
\makeatother
\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Words for Lemma~\ref{lem:fourcontacts}. The four successive
pairs in the second column attach contacts $a,b,c,d$ in order.}
\label{tab:contacts}
\begin{tabular}{ccrrrrrr}
\hline
& Pairs & $ab$ & $ac$ & $ad$ & $bc$ & $bd$ & $cd$\\ \hline
A & 01232434 & 524 & 560/1367 & 317/1916 & 0/1794 & 1745/1407 & 1020 \\
A & 02123434 & 1964 & 1739/338 & 1766/419 & 1266/1158 & 1293/1077 & 675 \\
A & 02132434 & 281 & 1289/446 & 515/1649 & 996/1635 & 1293/690 & 1020 \\
A & 03122434 & 524 & 1964/821 & 1775/608 & 1779/366 & 276/843 & 1020 \\
A & 03132424 & 515 & 1253/599 & 1262/680 & 1770/2166 & 1779/2085 & 414 \\
B & 01232345 & 1991 & 2009 & 1703 & 387 & 603 & 639 \\
B & 01232534 & 1991 & 161/317 & 560/2159 & 1383/2037 & 387/1167 & 396 \\
B & 02132345 & 1991 & 1271 & 281 & 258 & 1977 & 1368 \\
B & 02132534 & 1991 & 1526/443 & 599/2138 & 1401/1239 & 1050/444 & 1125 \\
B & 03122345 & 1994 & 497 & 1001 & 1761 & 528 & 2097 \\
B & 03122534 & 1994 & 1802/1721 & 2018/604 & 799/609 & 681/2060 & 1854 \\
C & 01233456 & 1756 & 143 & 1279 & 396 & 647 & 549 \\
C & 01233645 & 1756 & 2015 & 2008 & 1077 & 1451 & 549 \\
C & 02133456 & 1756 & 320 & 1039 & 1770 & 1052 & 549 \\
C & 02133645 & 1756 & 2099 & 2017 & 510 & 467 & 549 \\
C & 05123436 & 1883 & 1756 & 46 & 1509 & 798 & 1622 \\
C & 05132346 & 527 & 1271 & 1784 & 737 & 1772 & 1829 \\
 
\hline
\end{tabular}
\end{table}

The entire check is in Table~\ref{tab:contacts}. Take multisets
of four nonedges with the required degree deficits and put
the pairs in increasing order. This gives the five, six and six
rows shown. Read a number in base three, least significant digit
first, on vertices $0$ through $6$. Order the neighbours at each
vertex by $0<\cdots<6<a<b<c<d$. Use the digit $j$ to pair
the first neighbour with neighbour number $j+2$, now numbering
positions from one, and pair the other two. At the two unselected
contacts use the unique pair. Follow or unite edges according to
these pairs, leaving ends at $u,v$. A single word gives (1).
An entry $x/y$ gives (2) with even paths for $x$ and odd paths
for $y$. In particular the contact met internally is the same
in the two words.

To check independently, the reader also tries all ten-edge
subsets of the $21$ possible edges and compares the $2\,520$
labelled interiors with the permutations of the three lists.
The search extends paths directly and closes cycles on the
remaining edges. The reader checks the printed words by
equivalence of edges under the specified pairs. Each class is
connected. Two classes must have degree one at $u,v$ and degree
two everywhere else on their supports, and all others must be
$2$-regular of even size. The reader checks the extra contacts
and parities as stated, covering $102$ pairs and $134$ words.
\end{proof}

\begin{lemma}\label{lem:twoodd}
Suppose a simple quartic atom is the edge-disjoint union of two
unbalanced triangles and two graphs of Lemma~\ref{lem:fourcontacts}
with unit weights. Only contacts of the latter graphs can occur in
other parts, and each vertex of the triangles belongs to two parts.
Then there is a balanced decomposition.
\end{lemma}
\begin{proof}
Denote the triangles by $X,Y$ and the other parts by $A,B$.
Every shared vertex belongs to exactly two parts by degree.
We can arrange the four parts in cyclic order, selecting a distinct
shared vertex at each of the four steps. Indeed if the triangles are
disjoint, there is one shared vertex of $A,B$. Each triangle meets
both $A$ and $B$, since otherwise deleting that shared vertex would
disconnect the graph. Use the order $X,A,Y,B$. If the triangles meet,
they share just one vertex. Now $A,B$ share two vertices, and each
meets two of the four private vertices of the triangles. Possibly
interchanging $A,B$, select a vertex between $Y,A$ and one between
$X,B$, and use the order $X,Y,A,B$.

Split each triangle at its selected vertices. Its two arcs have
opposite weights. Route each other part between its selected
contacts by Lemma~\ref{lem:fourcontacts}. Form two cycles around
the cyclic order by assigning one path from each part to each
cycle. We check the assignments carefully. Each part uses at most
one further shared vertex internally on the paths, on just one
of the two paths. If two parts use the same further vertex, put
these two paths on opposite cycles. These conditions form a matching
on the four parts, so all can be met. They ensure simplicity since
there are no other intersections to avoid.

If both routings are of type (1), the triangle arcs can be assigned
freely, so take the first cycle balanced. Otherwise use one routing
of type (2) to prescribe the common parity last, choosing its path
through the specified contact for the assigned cycle as before.
Again the first cycle can be balanced. The second is then balanced
by the total weight, and the remaining cycles already have even
length.
\end{proof}

\subsection{An unsplit square reduction}

\begin{proposition}\label{prop:square}
Under \eqref{eq:cutbound}, if $G$ has a square then it has
an even-cycle decomposition.
\end{proposition}
\begin{proof}
It remains to handle $H$ a simple atom. The discrepancy $\xi$
is nonzero, since a cut of size four must be a star, whereas
mark degrees are at most two. Suppose the signing is obstructed.

First $\Delta=1$. Indeed for $\Delta\ge3$ a gain of at least
$35-m$ is needed. Each object, meaning a closed triangle or a
negative-cost group, uses at least one internal mark by the
bound on old edges. There are at most four objects, each giving
at most two units except for type $(5,0,3)$, which gives four
and uses $13/2$ units of order. At $m=19$ four such groups
would be needed. At $m=21$ at least three are needed and there
must be four objects. At $m=23$ at least two are needed, and
with just three objects all three must be of this type.

In the last two cases some group of this type must contain
exactly one mark and have no boundary mark. With four objects
this is immediate. With three such groups their internal edges
and six attachments are disjoint in edges, since their boundary
edges go to $F$. Thus at least one uses just one mark altogether.
The three outside neighbours receive two edges each by the
cut bound in $H$. Hence there are preferred twins, which
excludes $m=23$. At $m=21$ we must then have chosen preferred
twins. But three disjoint five-sets cannot use one mark each
from a triangle and a disjoint edge. This proves the assertion
about $\Delta$.

Use the proper optimum inside $\ker\xi$. Every closed triangle
contains two marks, so $t\le2$, and $t\le1$ at $m=23$.
For any component of a group with $\lambda=0$ the internal
marks form a cut on the induced graph. We claim that
\[
          b+2L\ge8\qquad\text{for }s\ge4,\quad \lambda=0,
\]
with one temporary exception. Equality at six would require
$2s-3$ edges. This needs a nonempty mark cut. If both classes
have size at least three, the bound on old edges requires at
least five marks. A singleton against at least three needs
three marks at the singleton. A pair against at least three
needs four marks and one old edge in the pair, impossible
since both vertices of the pair would have mark degree two.
Two pairs require at least three marks. With four there are
no old edges, and with three the marks form a path of length
three. This last case is impossible from a square since consecutive
marks on the path would have to come from opposite vertices of
the square. At $m=19,21$ it is possible only for $t=0$.
The potential four-set is then in a group with cross edges,
since a single component of size four with $b=0,2$ would
have even rank. Its group could gain at most $2/5$, and
a second group with cross edges costs more than this by
the bounds below. This excludes the exception since $B\le0$
in these cases.

Here are the detailed cost bounds. In this calculation
\[
                      B=m-21+2t\le4.
\]
For one component with $\lambda=1$ the only types of cost
at most four have $b=0,L=3$ and $s=4,6$.
For $\lambda=0$ use $b+2L\ge8$ for $s\ge4$, except for
the four-set above. With cross edges a single component
costs at least $23/10$ for $b=2$ and $18/5$ or more for
$b\ge4$. For several components with $\gamma+\lambda>0$
the cost is at least four. For $\gamma=\lambda=0$,
the lower bounds on $q$ from Section~\ref{sec:account}
still give cost at least $11/5$, except that an internal
triangle on a three-vertex component can reduce its $q$
to $28/5$. The exceptional four-set itself has $q\ge33/5$
and in a multiple-component group still costs more than
$2/5$ after including another component. In particular any
multiple-component group costs at least one. Cost at most
two requires a triple spanning a triangle and a singleton.
This triangle would use two marks.

Thus there are no cross edges. For $B\le2$ two groups with
cross edges would need two such triples. At $t\ge1$ there
are too few remaining marks and at $m=23,t=0$ this violates
the triangle preference. For $B=4$ we have either $t=2$ with
no remaining marks, or $m=23,t=1$ with no further triangle
containing two marks. Thus two cross groups would cost
at least $22/5$.

With no cross edges use the following list, where the last
two rows are the possible $\lambda=1$ groups. A closed square
$Q$ has cost two and contributes two to order.
\[
\begin{array}{c|cc|rr}
 &s&L&\text{cost}&\text{order}\\ \hline
 A&5&4&0&7\\
 B'&7&4&2&9\\
 C&9&4&4&11\\
 D'&5&5&4&15/2\\
 E&4&3&2&11/2\\
 F'&6&3&4&15/2
\end{array}
\]
The last two rows require an internal mark by the old edge bound.
When $m\le21$ they can also be removed at once by
Corollary~\ref{cor:small}. For $t=0$ the budgets are $-2,0,2$
at successive orders. Only $A,B'$ and squares fit, since a
single $E$ leaves a half-integral order at zero cost. Use
Lemma~\ref{lem:whole} and the fact that the squares are balanced.

For $t=1$ at $m\le21$ no half-integral order fits after the
indicated removals. At $m=23$ we need $43/2$ units of order.
The possibilities are
\[
       2A+D',\qquad 2A+F',\qquad A+B'+E,\qquad 2A+Q+E .
\]
Each $A$, including all the edges on its four visits, uses
an even number of marks because the entire lift is in $Y$.
Only two marks remain after the closed triangle. If there is
only one $A$, the $E$ takes at least one of them. Thus some
$A$ uses no marks. By the eight-edge bound it has six old edges
and distinct paired attachments as in Lemma~\ref{lem:whole}.
This gives preferred twins, impossible for $m=23$.

For $t=2$ all marks are on the triangles, so preferred twins
are impossible by our choice. Thus no $A$ is allowed, for
the same reason. Neither $E$ nor $F'$ is possible. At $m=19$
the remaining sixteen units with budget two cannot be filled.
At $m=21$ the only possibility at order eighteen and cost at
most four is two $B'$ groups. Each has ten old internal edges
by \eqref{eq:cutbound}, and its four visits are separate
and distinct. Its seven vertices have minimum internal degree
two: deleting one of lower degree would leave more than eight
old edges on six vertices. The attachments join nonadjacent
vertices since the original graph is triangle-free. Hence
Lemma~\ref{lem:twoodd} applies. This is the last case and
the resulting decomposition lifts to $G$.
\end{proof}
\subsection{Girth at least five}

\begin{proposition}\label{prop:girthfive}
Under \eqref{eq:cutbound}, if $G$ has girth at least five
then it has an even-cycle decomposition.
\end{proposition}
\begin{proof}
As in \cite[Section~17]{AH}, a subgraph on $s$ vertices with
$e$ edges satisfies
\[
          e+\sum_v\binom{d_v}{2}\le\binom{s}{2},\qquad
          e\le s\sqrt{s-1}/2 .
\]
Count the distinct nonadjacent ends of the two-edge paths
and use Cauchy--Schwarz. In particular $e\le2s-5$ for
$4\le s\le12$, strictly for $6\le s\le9$. There is a
hexagon. Indeed $18\cdot27>\binom{27}2$ unoriented paths
of length three force two with the same ends. An internal
intersection would give a triangle or a square. The hexagon
is induced by girth.

Delete its edges, suppress its vertices and call the six new
edges marks, of weight zero, keeping unit weight on the old
edges. The resulting graph $H$ has order $21$, and a balanced
decomposition lifts together with the hexagon. It is simple.
An outside vertex adjacent to two vertices of the hexagon must
meet an opposite pair, and no two outside vertices can meet
that same pair. Thus the mark graph consists of paths of lengths
one and two together with isolated vertices. The ends of any
mark have distance at least three on the old edges. Consequently
each triangle in $H$ uses two marks, and the triangles are
pairwise vertex-disjoint.

\smallskip\noindent\emph{Cuts.}
There is no cut of size at most four with both shores
nonsingletons. Indeed each shore has size $s\ge4$ by simplicity
and contains $k\ge2$ marks by \eqref{eq:old}. In particular
$k\le4$ and $3k\le2s$ by the structure of the mark graph.
Let $e$ count the old edges inside the shore and $d_v$ the
degrees on just those edges. A mark occupies a pair that is
neither an old edge nor the ends of an old two-edge path.
Consequently
\[
 k+\frac{2(2s-2-k)^2}{s}\le k+\frac{2e^2}{s}
 \le k+e+\sum_v\binom{d_v}{2}\le\binom{s}{2}.
\]
Substituting $k=2,3,4$ gives $s\ge13,12,9$, respectively,
by checking the integers below these thresholds.
With at most six marks in total, two such shores would use
at least $22$ vertices. Hence $H$ is an atom.

\smallskip\noindent\emph{An atom.}
The six marks give a nonzero discrepancy $\xi$. If they formed
a cut, the two shores would have at least three vertices each
by the mark degrees, and $2s-3$ old edges on each would violate
\eqref{eq:cutbound}. We have $\Delta=1$. Otherwise a gain of
at least fourteen is needed. Each negative-cost group uses
at least two internal marks by the girth bound at sizes four,
five and seven. Each closed triangle also uses two. Thus only
three objects of gain at most four each are possible.

Suppose the signing fails and use the optimum inside $\ker\xi$.
Here $t\le3$ and $B=2t$. There are no negative-cost groups.
At sizes four and five an induced graph on $2s-3$ edges has
two triangles which cannot be vertex-disjoint. For a seven-set
with $\lambda=0$ the marks would form a cut. At most four
marks occur on seven vertices. For class sizes $1,6$ the
singleton allows at most two and there are at most six old
edges. For $2,5$ or $3,4$ there are at most six old edges
in all. Without any mark the girth bound suffices.

A zero-cost group must be a single component with $b=\lambda=0$
and $(s,L)=(5,4)$ or $(9,3)$ by the cost equation. At size nine
fifteen edges are needed. A nonempty mark cut with smaller
class of size one, two, three or four allows at most ten, nine,
eight or eight old edges, respectively, by the girth bound.
In the first two cases there are at most two or four marks, and
elsewhere at most six. Thus no nine-set is possible. At size
five at least six edges are needed. A nonempty mark cut leaves
two forests and thus at most three old edges, requiring at
least three marks. With no marks neither size is possible.
At $t=0$ the three required five-sets therefore need too
many marks.

For $t\ge1$, a component with $\lambda=0$ of size $s\ge4$
within budget must have $b+2L\ge8$. For $t=3$ this follows
from \eqref{eq:cutbound}, all marks having been used on the
triangles. For $t=1,2$ we have $s\le13$ by
$q\ge s-2+23b/20$ and $B\le4$. A cut of at most four marks
inside the component cannot bring the edge count to $2s-3$.
Indeed for two classes of size at least three use the bound
$2u-4$ on old edges within a class of size $u$. For a singleton
use the bound of two on its mark degree. For a pair against
$u\ge4$ use $2u-5$ on the other class, and at $s=4,5$ use
at most two and three internal marks, respectively.

Here are the remaining low costs. For a single component of
cost at most two we have only $(s,b,L)=(5,0,4),(7,0,4)$
with $\lambda=0$. The possible $\lambda=1$ four-set with
$L=3$ would need two triangles. At $t\ge2$ even the two
listed types are impossible. At most two marks remain, and
on seven vertices a nonempty mark cut leaves at most six old
edges, whereas ten edges in total are required. The five-set
was already excluded for two marks. A group with several
components and cost at most two must be a triple spanning a
triangle together with a singleton, as in the square calculation.
It has cost one, eight cross incidences, and contributes $9/2$
to order since the triple has $(b,L)=(4,1)$.

Suppose there are cross edges. There must be exactly two
cross groups, leaving cost strictly less than two. Indeed at
$t=1$ both cost one. At $t=2$ at most one can cost one since
that requires both remaining marks, and all other groups cost
more than two. At $t=3$ every group costs more than two.
There is no other group: at $t=1$ both cost-one groups together
exhaust the remaining marks so that even a zero-cost five-set
is impossible. There is no room for a further closed trail.

Each cross group costs less than four and uses less than seven
units of order. To see the order bound, for a single component
the only candidates below four are $(s,b,L)=(5,2,3),(4,4,2)$
by $b+2L\ge8$, the cost formula and odd rank at $b=2$.
With several components, $\lambda=\gamma=0$ and $\sum q<11$.
A component of size at least four already has $q\ge53/5$,
incompatible with another component. For sizes one through three
and $b\ge4$ we have $q\ge(8/5)(s+L/2)$ directly, using
$b+2L\ge6$ for nonsingletons. This proves the bound.
Even including cross visits the available order is therefore
less than $14+2=16$, whereas $21-3t/2\ge33/2$ is needed.

There are thus no cross edges. For $t=1$, all contributions
outside the triangle are integral by the list through cost two,
contrary to the remaining order $39/2$. For $t=2,3$ each group
has one component and costs at least four. Indeed the cost
$s+4L+7\lambda-21$ is even by oddness of $s-\lambda$.
Some group is needed since closed trails of length at least
four cost at least half their length and their total cost
cannot exceed six. Thus there is just one group and no further
closed trail: at $t=2$ the budget is exhausted and at $t=3$
all remaining trails are old and hence of length at least five.
It follows that
\[
         2s+L=42-3t,\qquad s+4L+7\lambda\le21+2t .
\]
Consequently $L+2\lambda\le t$, impossible since $L\ge3$
and $L\ge4$ at $\lambda=0$.
This final contradiction proves the
proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Use \cite[Theorem~1.1]{AH} through order $26$. Proposition~\ref{prop:split}
handles the two new orders with a split. Otherwise use
Proposition~\ref{prop:even28} at order $28$. At order $27$
apply Proposition~\ref{prop:arms} if a six-edge cut separates
two sets of at least three vertices each. In the remaining case
\eqref{eq:cutbound} holds. Apply Proposition~\ref{prop:square}
or Proposition~\ref{prop:girthfive} according as a square is
present or absent.
\end{proof}

\section{A spanning tree and the complementary forest}\label{sec:incidence}

The next criterion turns the rank test into a calculation on a smaller
graph. It uses the parity of each part and, in some cases, the positions
of its contacts. We say that a weighting of a connected quartic graph
\emph{passes the rank test} if it belongs to the row space of $\rho_I$
for some independent $I$. This condition implies a balanced decomposition
by Section~\ref{sec:account}.

Partition the edges of a connected quartic graph into connected
nonempty even-degree parts. Each vertex is either private, of degree
four in a part, or a contact, of degree two in each of two parts.
Make a multigraph $N$ on the parts with one edge per contact.
Each part with private vertices suppresses to a quartic graph $J_i$
on its private vertices. Assume these graphs are loopless.
The other parts are cycles. Write $p=|E(N)|$, $c=|V(N)|$ and
$s_i$ for the number of private vertices in part $i$.

\begin{theorem}\label{thm:contact}
Give the original graph an even weighting, and let $\tau_i$ be the
total on part $i$. Suppose $N$ has a spanning tree whose edge
complement $D$ is a forest. Suppose $B\subseteq D$ has odd-degree
vertices exactly the parts of total one. In each part with $s_i>0$,
sum weights along the paths of suppression, adding one for each
contact on the path belonging to $B$. If each resulting weighting on
$J_i$ passes the rank test, then so does the original weighting.
\end{theorem}
\begin{proof}
Use an independent set $I_i$ giving the test on each $J_i$ and use
the empty set on a cycle. Take $I$ to consist of these sets and all
contacts of $D$. We calculate the kernel before quotienting by the
full edge set. In an even edge set the contacts at which the two
edges belonging to one part have different bits form an even-degree
subgraph of $N$. Indeed these are the odd-degree vertices within
each part. For a vector in the kernel of $\rho_I$ all these contacts
would lie on the spanning tree, so there are none.

Thus the choices within the parts are even sets constant along each
suppressed path and in the kernel at $I_i$. Their dimensions before
taking the quotient are $s_i+1-2|I_i|$, also for a cycle. At a contact
of $D$ the two constant bits must agree. These $|D|$ equations are
independent because each part can be complemented separately and
$D$ is a forest. Subtract one more for the global quotient. Since
$p=c-1+|D|$, the dimension is
\[
 \sum_i(s_i+1-2|I_i|)-|D|-1=p+\sum_i s_i-2|I|.
\]
This proves independence. On the kernel, adding the two contact bits
for an edge of $B$ changes no global weight. Now the contribution
from each part vanishes by its local test, or by the even adjusted
total on a cycle. Thus the global functional vanishes on the kernel,
as desired.
\end{proof}

In particular, if all parts are cycles, it suffices that every component
of $D$ contain an even number of parts of odd weight. On a forest this
is exactly the condition for the required $B$, by successively
removing leaves. The cyclic order of the contacts on each cycle is
irrelevant to this test.

\subsection{The small quartic graphs in the parts}

Take an optimum as in Section~\ref{sec:account}, with $S\ne W$,
and consider a one-component group with $b=0$ or $2$ and $\lambda=0$.
Let $K$ be the projected quartic graph, closing the two cross ends
by an edge when $b=2$.

\begin{lemma}\label{lem:projected}
The graph $K$ is simple. Every even weighting of $K$ passes the rank
test except possibly the unit weighting up to switching. At order
seven the unit weighting also passes.
\end{lemma}
\begin{proof}
The projection and minimality arguments of Lemma~\ref{lem:whole}
do not require particular values of $L$. They show that $K$ has
odd order $s$, matching number $(s-1)/2$, all local ranks two,
and maximum kernel vectors $w_I$ spanning its space $W_K$.
For the weighting assertion, if no maximum $I$ works, its kernel
vector must evaluate to one under the given weighting for every $I$.
The proof of \eqref{eq:char}, using just these evaluations,
shows that the unit weighting also evaluates to one on all of
them. Now use spanning.

If two edges $e,f$ were parallel, the nonzero functional $z_e+z_f$
would vanish on every $w_I$. In fact if $I$ contains either end
this is immediate. Otherwise the digon itself represents $w_I$.
This contradicts spanning. At order seven the complement of $K$
is a heptagon or the disjoint union of a square and a triangle.
In the first case take the vertices in positions $0,1,3,4$ of the
heptagon. In the second take two consecutive vertices of the square
and any two vertices of the triangle. In $K$ these four induce a
square, and the other three induce a tree. The three give an
independent set with kernel generated by the square. Indeed after
complementing to clear the tree and its incidences, just the cycle
space of the square remains.
\end{proof}

\begin{lemma}\label{lem:fourprojected}
For a one-component group with $(s,b,\lambda)=(4,0,1)$,
every even weighting of the projected graph passes the rank test.
\end{lemma}
\begin{proof}
The projected local image of $S$ has dimension three and all four
local maps have rank two. Their four kernel lines in this image
must span the image. Otherwise a plane containing them pulls back
to a codimension-one restriction on $S$ with four local ranks at
most one. Splitting the group into singletons then saves its one
unit of cost in \eqref{eq:lov}, contradicting minimal dimension.

On four vertices the multiplicities on opposite edges agree, by
regularity. Up to permutation the three multiplicities sum to four
and are $(3,1,0)$, $(2,2,0)$ or $(2,1,1)$ by connectivity. In the first
case constancy at one end of a triple forces constancy at the other.
There are at most two kernel lines. In the second case the parity
on any doubled edge is the same as on all others for an even set.
This functional is nonzero by local rank two, yet vanishes on all
four lines. In the last case take one end from each double edge.
These two vertices and the two others each induce a tree. Thus the
joint kernel on the selected two is zero in the quotient, giving
the full rank test.
\end{proof}

\subsection{Two paths at selected contacts}

\begin{lemma}\label{lem:weld}
Subdivide the edges of a projected graph $K$ as in
Lemma~\ref{lem:projected}, using distinct new vertices as contacts.
Suppose that the unsubdivided edges still connect the old vertices.
For any weighting and two contacts on different edges of $K$, the
part admits a partition into two simple paths between the contacts
and balanced cycles.
\end{lemma}
\begin{proof}
Let the two edges be $e,f$. Retain just the two selected subdivisions,
summing the weights along the suppressed segments, and identify the
two new vertices to $r$. At $r$ the pairing along $e$ and $f$ gives
a functional $d$ summing the two bits of one such pair. Its zero space
in the cycle space modulo the full set is precisely $W_K$, since
the condition restores both edges. On $W_K$ the functional $z_e+z_f$
is nonzero, by closing $e$ through the connected unsubdivided graph.
Thus some maximum $I$ in $K$ has $z_e+z_f$ nonzero on $w_I$.
The kernel on $I\cup\{r\}$ in the identified graph is zero.
It must lie in $W_K$, where only $w_I$ could be nonzero, and that
vector is not constant at $r$. The identified graph has order $s+1$
and $2(|I|+1)=s+1$, so this is a full independent set.

At $r$ prescribe a pairing joining edges of different subdivisions.
If necessary change the weight of one edge at $r$ to make the total
even. Apply the prescribed pairing assertion of
\cite[Lemma~4.1]{AH}. Equivalently, in the two-subgraph argument
change just the coefficient at $r$ to the nonzero value for the
desired pairing. This leaves every cycle avoiding $r$ balanced.
Separate the two copies of $r$, restore the weights and subdivisions,
and use the two opened cycles as paths.
\end{proof}

For $K_5$ we need additional control. Give a path a label by its
first direction from the first contact, towards one of the two
ends of its underlying edge.

\begin{lemma}\label{lem:fivepaths}
Suppose the weights summed along a subdivision of $K_5$ are unit
up to switching. Between contacts on two different underlying edges
there are two simple paths with balanced residue, and the common
weight of the paths can be chosen arbitrarily. If one changes one
weight on the first underlying edge, the two weights become opposite
and either weight can still be specified for a path with given label.
\end{lemma}
\begin{proof}
By switching put weight zero on the arm to the first named end
of each selected edge and weight one on the other arm. Each
unselected edge has weight one after suppression. In the following
array the two columns give alternatives, each entry listing the
two paths between the inner ends of the arms. Read a single vertex
as a path of length zero.
\[
\begin{array}{c|cc}
 \text{edges}&\multicolumn{2}{c}{\text{path pairs}}\\ \hline
 01,02 & 0,\ 13042 & 032,\ 140\\
 01,23 & 02,\ 1403 & 03,\ 1402
\end{array}
\]
In each entry the residue is a square. In each row the path
starting towards $0$ changes weight, and the two weights in
each entry agree. Restoring the subdivisions preserves simplicity.
Changing one weight on the first edge changes just the path with
the corresponding label in both alternatives.
\end{proof}

\section{All even weightings at order eighteen}\label{sec:eighteen}

\begin{theorem}\label{thm:eighteen}
Every simple quartic atom on $18$ vertices is strong.
\end{theorem}

We give the reductions, then the finite forest test and finally the
remaining path arguments. There is no restriction on the triangles
of the input graph.

\subsection{Reduction to nine families}

Suppose the assertion fails for some even weighting.
A separating triple cannot have at least three private vertices
on each side. The smaller side would have three to seven, and
Corollary~\ref{cor:small} would apply. Take an optimum as in
Section~\ref{sec:account}. We have $\Delta\ge2$ and $S\ne W$,
with no restriction by $\xi$. Exclude groups with $b=0,L=3$
and $4\le s\le11$ by the preceding observation and the separating
triple in Lemma~\ref{lem:threegroup}.

Multiply \eqref{eq:budget} by three and add twice
\eqref{eq:order}, cancelling the closed triangles. The bound is
$7(m-3\Delta-6)\le42$. Each closed trail of length $j>3$ uses
$14(j-3)$ and each cross visit uses at least $7/2$.
A one-component group uses
\begin{equation}\label{eq:price}
                 7(s+2L+3\lambda-9)+189b/20.
\end{equation}
Thus at $b=0$ the only possibilities within the bound are
\[
 \begin{array}{c|rrrr}
   (s,L,\lambda)&(5,4,0)&(7,4,0)&(5,5,0)&(4,4,1)\\ \hline
   \text{contribution}&28&42&42&42 .
 \end{array}
\]
Here $s-\lambda$ is odd. With positive $b$ a single component
uses at least $84/5$, by using $b+2L\ge6$ at $b=2,4,6$
and $s\ge4$. At $b\ge8$ it uses at least $203/5$.

For several components the contribution is
\[
 21(\gamma+\lambda-1)+\sum_A(3q_A+4s_A+2L_A).
\]
The summands at size one are $56/5$ when $\gamma=0$ and seven
otherwise. Every other summand is at least $7s+49/5$, since
$b\ge4$ here and $b+2L\ge6$. Thus for $\gamma+\lambda\ge1$
the group uses at least $28$. Otherwise the minimum is $21$,
only for a singleton and a triple with $b=4,L=1$. Indeed at
total size four the partitions $1+1+1+1$, $1+1+2$ and $2+2$
give strictly more, as does size at least five.

If there are cross edges, exactly two groups meet them and they
have equal cross counts. A multiple-component group would require
the other group to have at least eight cross ends. Hence both
would be multiple, achieving equality at $21$. The union of their
eight surviving vertices has boundary at most four, since all cross
edges are unchanged and there are just two internal visits. This is
impossible. For two single-component groups we can replace $189b/20$
by $21b/2$ in \eqref{eq:price}. Both need at least $21$, with
equality only at $(s,b,L)=(4,4,1),(5,2,2)$ and $\lambda=0$.
The former pair gives the same forbidden cut. The latter gives
two five-sets joined by two unchanged edges. The four internal
visits are at distinct contacts, by the cut observations at the
start of Section~\ref{sec:specified}. Treat these two groups with
their joining edges as one part with ten private vertices.

Otherwise there is at most one group. Its internal visits are
at distinct contacts. For $L=4$ a repetition would leave at most
two other visits and deleting their vertices would disconnect the
graph. For $L=5$ a repetition would similarly leave at most three
other visits. Three distinct ones would give a separating triple
with at least six private vertices on this side and at least three
on the other. In these arguments there are outside vertices left:
with $s\le7,L\le5$, the group including its visits uses at most
twelve vertices. Only vertices used twice internally could fail
to be contacts with another part.

Use the closed trails as the other parts. A closed trail of length
four or five is simple. At length six a repetition would split
it into two triangles, which we use instead. Thus we have parts
as in Theorem~\ref{thm:contact}. For clarity the complete list
is given below. The $t$ triangles are counted separately. The
number $s$ is now the number of private vertices in the one
part with private vertices, denoted by $A$, or zero if absent.
The entry $(d_1,\ldots,d_j)$ gives the contact counts of the
remaining parts including $A$ first when present. All other
entries of this tuple are lengths of cycles.
\begin{equation}\label{eq:families}
\begin{array}{r|r|l|r|r}
 t&s&(d_1,\ldots,d_j)&\text{diagrams}&\text{forests}\\ \hline
 4&10&(4)&1&23\\
 6&5&(4,4)&80&10\,655\\
 6&7&(4)&2&203\\
 7&5&(5)&6&1\,486\\
 8&4&(4)&9&3\,619\\
 8&0&(4,4,4)&14\,097&311\,247\\
 9&0&(4,5)&3\,676&81\,408\\
 10&0&(6)&156&3\,365\\
 12&0&()&18&2\,583
\end{array}
\end{equation}
Indeed all contributions are multiples of fourteen and
$3t+\sum d_i=2(18-s)$. With no private vertices,
$\sum(d_i-3)\le3$ and is divisible by three, giving the last
four rows. For $(s,L,\lambda)=(5,4,0)$ one square is needed by
the same congruence. The other rows follow directly.

\subsection{The finite forest test}

A diagram is a contact multigraph $N$ in \eqref{eq:families},
with $A$ distinguished when present. Two triangle nodes have at
most one link since otherwise the triangles share an edge. For
any node set $U$ let
\[
 k=|\delta_N(U)|,\qquad
 p_U=|E(N[U])|+\sum_{i\in U}s_i .
\]
Whenever $p_U,p_{\bar U}>0$ require $k\ge3$, and when both
are at least three require $k\ge4$. Indeed the crossing contacts
separate sets of the indicated sizes. In particular $N$ is
$3$-edge-connected, since $p_U=0$ means that the parts on this
side are cycles with all their contacts across the cut.

For even $\tau$ consider all $B$ as in Theorem~\ref{thm:contact},
allowing the tree to vary. When there is a part $A$, call the set of
links of $B$ incident with it a \emph{mask}. Links at parallel
positions are distinguished.

\begin{lemma}[Computer-assisted]\label{lem:foresttest}
For every such diagram and every even $\tau$ there is at least
one tree, forest and set $B$ as required in
Theorem~\ref{thm:contact}. At $\tau=0$ the empty mask is available.
The following additional conclusions hold.
\begin{enumerate}
\item For $s=10$, with exactly one odd triangle each singleton
mask is available. With two or more odd triangles there are at
least five masks.
\item For $s=5$ and $\tau\ne0$, there are at least three masks
if $t=6$ and at least five if $t=7$, with the following allowed
exceptions. In each exception exactly two parts have odd total
and share two contacts.
\begin{enumerate}
\item They are a triangle and the square, and the empty mask
is available.
\item They are $A$ and another part $X$, and the two singletons
of their shared contacts are available. Here $X$ is the square
at $t=6$ and a triangle at $t=7$.
\end{enumerate}
\end{enumerate}
\end{lemma}
\begin{proof}
Here is the enumeration and certificate format. Index triangle
nodes first. Their induced graph $R$ is simple of maximum degree
three. Write $l=|E(R)|$. With $t=4,6,7,8,9,10,12$ respectively
the necessary lists for $l$ are
\[
 4,\quad 5\text{--}7,\quad 8,\quad 6\text{--}10,\quad
 9\text{--}12,\quad 12,\quad 18.
\]
Indeed $3t-2l$ is the number of links to the other nodes. It
is $\sum d_i$ less twice the number of links among them, at
least three when both classes are present. For a single other
node it is just its degree.

Take one graph per isomorphism class for each $(t,l)$.
In \texttt{regions.txt} each row after the three fields
$\mathrm R,t,l$ lists at vertex $j$ the mask of its neighbours
of smaller index, starting at zero. The generator takes the
degree sequences in nonincreasing order, assigning neighbours
on subsequent rows. Among future vertices with equal degrees
and identical earlier neighbourhoods it suffices at each step
to take an initial segment for the current neighbours, by relabelling.
The reader checks simplicity, degrees, distinctness and completeness
by the labelled method of Section~\ref{sec:verification}. In the
degree recurrence use all histograms of order $t$ with degree sum
$2l$ and maximum degree at most three, multiplying the count for
fixed labelled degrees by the multinomial coefficient assigning
those degrees. This verifies $2\,071$ representatives.

For each $R$ fill the remaining degrees by links to and between
the other nodes, allowing multiplicities. Check the cut conditions
on all subsets. Where there are three square nodes order their
rows of multiplicities towards the triangle nodes lexicographically.
Permuting the squares achieves this order. These tests leave the
diagram counts of \eqref{eq:families}. Further isomorphisms are
harmless. The producer fills degrees one vertex at a time with
nondecreasing neighbours. The independent reader first assigns
all multiplicities among the extra nodes and distributes the
remaining spaces among triangle nodes subject to the deficits.

Each row of \texttt{forests.txt.gz} gives $t,s$, the multiplicities
below the diagonal in row order and a list of integers denoting
forests by edge masks. List edges in the same order as the
multiplicities, placing parallel copies consecutively. The producer
tries masks of the required size, testing acyclicity by merging
components. With $s=0$ it covers the even vectors by the component
parity rule. Otherwise it accumulates masks over subsets $B$.
The reader uses reachability to check each forest and its complementary
tree, then starts with zero and for each forest edge appends a copy
of the current list with the two end bits toggled. It also toggles
the corresponding mask bit on a link at $A$. Thus it explicitly
obtains every pair $(\tau,\text{mask})$ offered by the supplied
forests. It checks the conclusions for every even vector and checks
exact coverage of the diagrams. The three exception counts, for
the triangle with the square, $A$ with the square, and $A$ with a
triangle, respectively, are $23,12,3$. Only sufficiency of the
supplied forests is needed.
\end{proof}

\subsection{The cases with one part on five private vertices}

Here $A$ is a subdivision of $K_5$, by Lemma~\ref{lem:projected}.
It has four or five contacts on at least three distinct underlying
edges, by the boundary bound of six on the five-set. In
Theorem~\ref{thm:contact} only the switching class of the adjusted
weighting on $K_5$ matters. For fixed weights at most two masks
at four contacts or four masks at five contacts can give the
unit class. Indeed three contacts on different edges give three
linearly independent effects on cycle weights. No nonempty set
of at most three edges is a cut of $K_5$.

Thus we are done by Lemma~\ref{lem:foresttest} except at $\tau=0$
and the stated exceptions. In the exception with the square and a
triangle odd, split the two at their common contacts. Both have
two arcs of opposite weights. Joining arcs of equal weight gives
two balanced simple cycles, since these are the only common
vertices. The new cycles still have lengths three and four, since
the contacts on the square must be opposite by simplicity. Thus
we are in the situation with all exterior parts balanced.

Whenever all exterior parts are balanced, we may suppose the
weighting summed on $K_5$ is unit up to switching, since otherwise
$A$ itself decomposes by Lemma~\ref{lem:projected}. Take a shortest
cycle in $N$ through $A$ whose two links there are on distinct
underlying edges of $K_5$. This includes a possible digon.
Such a cycle exists: $N-A$ is connected since the degree of $A$
is at most five and each component needs at least three links.
There are no chords between nonconsecutive nodes. Even for a chord
at $A$, one of the shorter cycles would retain two distinct
underlying edges. Two nodes share at most two links, since three
would give a cut of size at most two (the only node of degree
five, when present, is accompanied by triangles).

Split each exterior cycle on the chosen circuit of $N$ into two
paths at the selected contacts. Use Lemma~\ref{lem:fivepaths}
at $A$. Make two cycles around the circuit, one path of each
part per cycle. There is only one possible kind of repetition:
two paths on the same new cycle use a common unselected contact
internally. When this occurs, require the two paths to go on
opposite cycles. More precisely, impose this requirement whenever
a contact is used internally by paths of both its parts.
These requirements form a forest on the parts of the circuit.
In fact they are confined to consecutive pairs, with at most
one per pair. For a circuit longer than a digon there is a
triangle node, which has only one unused contact. Thus there is
no cycle of requirements. Each requirement is a binary equation
on the choices of ordering the paths at the two nodes, so we
can satisfy all of them, starting at any node of each tree.
Choose the common weight at $A$ to give the required total zero
before assigning the path orders. Reordering does not change
this total. The new cycles are simple and balanced, and we retain
all the other balanced cycles.

It remains to consider the exception with $A$ and $X$ odd.
If either of the indicated singleton masks gives a weighting
outside the unit class, we are done. Otherwise their two
contacts $a,b$ must be on the same underlying edge $e$, since
the sum of two distinct edge bits does not vanish on all cycles
of $K_5$. The actual weighting of $A$ becomes unit up to switching
on changing a single bit on $e$.

Take the link $a$ from $A$ to $X$ and a return route ending
at a link on an edge different from $e$. Use a simple path from
$X$ in $N-A$, which is connected as above. Its final node
differs from $X$ since there are only two links from $X$ to $A$.
All intermediate parts other than $A,X$ are balanced triangles.
Split the exterior cycles as before. At $A$ use the second assertion
of Lemma~\ref{lem:fivepaths}. Place on the first new cycle the path
of $A$ carrying $b$. This is the path with a fixed label, since
$b$ lies on one of the two arms of $e$ from $a$. Give this cycle
the arc of $X$ avoiding $b$. Now choose the weight of the labelled
path of $A$ to make this cycle balanced, using that both choices
of arc at each intermediate triangle have equal weight.
Every other collision requirement involves at least one of these
triangles, each with at most one such requirement. We can therefore
satisfy all of them without changing the choices at $A,X$.
The second cycle is balanced by subtraction. This handles both
kinds of part $X$.

\subsection{The part on ten private vertices}

Here $A$ consists of two five-sets with two cross edges between
them. By Lemma~\ref{lem:projected} the two closures are $K_5$.
Each has two contacts on distinct edges, also distinct from
the added closing edge. The four exterior triangles meet in a
square pattern. Indeed their contact graph has four edges and
is triangle-free. Three pairwise adjacent triangles would have
three internal contacts and boundary three, contrary to the cut
test. Thus each triangle has one contact with $A$.

For a given mask, adjust the two subdivided edges in each closure
as required, and choose the bit of the closing edge separately
in each closure to make its total even. The two bits sum to the
weight of the two cross edges, since the adjusted total on $A$
is even. If both closure weightings pass the rank test, so does
the adjusted weighting on the projected graph of $A$. In fact its
cycle space modulo the full set is the direct sum of the two such
spaces of the closures, by taking the common cross bit on the
closing edges. Two representatives can always be complemented
individually to make their closing bits agree, and then are
unique up to simultaneous complementation. The weight functionals
correspond by the sum rule, and the local forms agree. Use the
union of the two independent sets.

On either closure at most one pattern of its two mask bits can
give the unit class. A change toggles at most three edges including
the closing edge. A forbidden pattern on one closure thus rules
out at most two masks on $A$, since their total parity is given.
If at least two exterior triangles are odd, there are at least five
masks, and the result follows by Theorem~\ref{thm:contact}.
When just one is odd, all four singleton masks work as far as
the forest condition is concerned. For both closures together to
rule these out, each must fail at its pattern $00$, since a nonzero
pattern on either rules out at most one singleton.

We are left with at most one odd triangle. Close the two sides
with their unadjusted weights, always choosing the closing bits to
give even totals separately. At least one closure can be assumed
to be in the unit class. Indeed this was just shown for one odd
triangle, and when all are balanced we may use the empty mask.
Choose two consecutive exterior triangles with contacts on
different sides, including the odd triangle if present. Such
a pair exists since each side accounts for two nodes of the square.
Use the two arcs of each chosen triangle between its contact
with $A$ and the contact with the other triangle.

In each closure subdivide the closing edge once, with either
distribution of its weight. Route between this new contact and
the selected exterior contact by Lemma~\ref{lem:weld}, using
Lemma~\ref{lem:fivepaths} on a unit-class side. The unsubdivided
edges connect the five vertices since only three edges have
subdivisions. Delete the new contacts and their arms and connect
the path ends across the two original cross edges as given.
This makes two paths through $A$ between the selected contacts.
A path may pass through an unselected contact, but its triangle
is outside the chosen pair. Each path is simple, since it uses
one path on each of the two disjoint sides. We can toggle the
weight of the path using a specified cross edge by the free choice
in Lemma~\ref{lem:fivepaths}, fixing which arm was used on that
side. Thus we can complete one balanced cycle using one arc of
each of the two triangles. Its companion is balanced by the total,
and the residue on each side consists of balanced cycles.

\begin{proof}[Proof of Theorem~\ref{thm:eighteen}]
For $s=0$ apply Lemma~\ref{lem:foresttest} and
Theorem~\ref{thm:contact} directly. For $s=4,7$ do the same
with Lemmas~\ref{lem:fourprojected} and~\ref{lem:projected},
respectively. The preceding two subsections cover $s=5,10$.
All possibilities give the required contradiction.
\end{proof}

\section{Routes and order lists for two further orders}\label{sec:lists}

We give some details that allow the estimates to be used past
order $28$. We continue to work with a proper optimum as in
Section~\ref{sec:account}. Use the following notation for single
groups with data $(s,b,L,\lambda)$.
\[
\begin{array}{c|c@{\qquad}c|c}
 T_j&(j,0,3,0)&J_j&(j,2,2,0)\\
 A&(5,0,4,0)&B&(7,0,4,0)\\
 C&(9,0,4,0)&H&(11,0,4,0)\\
 D&(5,0,5,0)&U&(7,0,5,0)\\
 E&(4,0,3,1)&F'&(6,0,3,1)\\
 G'&(8,0,3,1)&W'&(4,0,4,1)\\
 P&(5,2,3,0)&R&(6,4,1,0)
\end{array}
\]
In tables only, omit the primes. Let $Q$ be a closed square on
$F$, $S_5$ a closed pentagon. Write $Y$ for a group made up of
a singleton and a triple of type $(s,b,L)=(3,4,1)$, and $Z$ for a
group of two singletons and a pair of type $(2,4,1)$, both with
$\lambda=\gamma=0$. Write $x_j$ for $j$ visits on cross edges.
Juxtaposition lists groups and trails without specifying incidences.

\subsection{The order lists}

Here and later the calculations are small exhaustive substitutions
in \eqref{eq:order} and \eqref{eq:budget}. The first table uses the
following filters. We state them separately to allow their hypotheses
to be checked in each use. Put $\Delta=2$ at even orders and
$\Delta=1$ at odd orders for an upper bound on cost.
\begin{enumerate}
\item At $30$ or $24$ require triangle-free old interiors, except
that at $24$ with $t=0,1$ we allow one $T_5$.
\item At $25$ require triangle-free old interiors at $\lambda=0$.
Exclude single groups with $b=0,L=3$ at sizes seven through eleven.
\item At $23$ exclude single groups with $b=0,L=3$ at sizes five
through eleven. Require triangle-free old interiors at $\lambda=0$,
and at both values of $\lambda$ when $t=2$. At $t=0$ permit one
negative-cost group with $b>0$ as an exception to triangle-freeness.
\end{enumerate}
No other negative costs are allowed.
\begin{equation}\label{eq:higher}
\begin{array}{cc|l}
m&t&\text{possibilities}\\ \hline
30&0&A^4 Q,\ A^3B,\ A^2J_7^2,\ AQT_9^2,\ AT_{11}T_9,\ BT_9^2\\
25&0&A^3Q^2,\ A^2BQ,\ A^2C,\ A^2E^2,\ AB^2,\ AJ_7^2 Q,\ AJ_7J_9,\ BJ_7^2\\
23&0&A^3Q,\ A^2B,\ AJ_5J_7Q,\ AJ_5J_9,\ AJ_7^2,\ BJ_5J_7\\
23&1&A^2D,\ A^2EQ,\ ABE,\ AJ_7P,\ AT_{13},\ EJ_7^2\\
23&2&A^2Q^3,\ A^2W,\ ABQ^2,\ ACQ,\ AH,\ AP^2,\ AR^2,\\
  &&B^2Q,\ BC,\ J_{11}J_7,\ J_7^2Q^2,\ J_7J_9Q,\ J_9^2\\
24&0&AT_5T_9\\
24&1&A^2QT_5,\ ABT_5,\ J_7^2T_5\\
24&2&A^3,\ T_9^2\\
24&3&AQT_9,\ AT_{11},\ BT_9
\end{array}
\end{equation}

We specify the arithmetic including that for the two tables used
later. In all uses the budget after any allowed negative cost is at
most eight. Multiply costs by $20$. Use the following loops, also
implemented in \texttt{higher.py}.
\begin{enumerate}
\item For nonsingleton components take
$2\le s\le17$, even $0\le b\le 2s+2$, and
$0\le L\le\lfloor(29-s)/4\rfloor$. Require
$2s-b/2-L\le\min(2s-3,\binom{s}{2})$. These bounds follow
from $q\le15$, $q\ge s-2+23b/20$ before scaling, and the
nonnegative cycle rank $s-b/2+1$. For several components take
$b\ge4$ and include the possibility $(1,4,0)$.
\item Take multisets of components, including one-element multisets,
with total size at least four and $\gamma+\lambda\le1$. At sum
two or more the cost would be at least eleven since $q\ge s$
for $b\ge4$. For a single component require $\gamma=0$ and for
$b\le2$ require $s-\lambda$ odd. Require $\lambda$ at most the
sum of the cycle ranks. Stop adding components when the sum of
the scaled $q$ exceeds $300-140(\gamma+\lambda)$. This gives
$150$ group types before the separate filters.
\item Use $s^2/4$ as an additional upper bound on $2s-b/2-L$
for each required triangle-free interior. Take multisets of the
remaining groups in nondecreasing order of cost, subtracting
$\sum(2s+L)$ from $2m-3t$ and the scaled group cost from
$20(m+2t-7(\Delta+2))$ at each choice. At most the first choice
can be negative. Stop when either remainder is negative.
For each multiset require that the cross count of each group be
at most that of all the others together.
\item With no singleton component deduct another $7b$ per component
and charge $70$ per cross visit. Otherwise charge ten per cross
visit. Try multisets of lengths $j\ge4$ in increasing order with
repetitions, deducting $j$ from the remaining order and $80j-280$
from the remaining cost budget. At any point assign the entire
remaining order to cross visits, requiring a cross edge if this
number is positive. Keep only results within budget.
\end{enumerate}
All bounds here are necessary. In particular the tables can contain
entries that cannot occur as graphs.

\subsection{Available paths in the remaining groups}

In the following a part obtained by lifting a group includes its
internal visits to $F$. Call a part ordinary if it is triangle-free
and has unit weights up to switching. If $\lambda=0$ and
$S\subseteq\ker\xi$, the lifted internal edges of a group with
distinct visits are unit up to switching, since its cycles are
lifts of internal cycles. A triangle among them would thus be
unbalanced. Switches on an even-degree part preserve its total. For paths
between two fixed contacts switches change both weights by the same
bit. We may therefore use local switches for finding paths
and return to the actual weights for joining. In particular we
make no assumption of invariance of the total on a portion with
odd-degree cross ends.

Say that a part can be opened at a pair of its contacts if
it has a partition into two simple paths between them and
balanced cycles. The two weights are opposite at odd total and
equal at even total.

\begin{lemma}\label{lem:paths}
In the settings of the table, with the indicated local hypotheses,
the following rules hold.
\begin{enumerate}
\item A triangle or square opens at any pair. A three-contact side
of odd total with an available triangle opens at any pair as well.
For a part of type $T_j$ with connected old interior the same
opening conclusion holds for arbitrary weights.
\item For types $A,B,C,H$ with connected old interior, any
two contacts work for arbitrary weights on distinct underlying
edges. If the part itself has a balanced decomposition they also
work on the same edge.
\item For $A$ with triangle-free old interior, the part with unit
weights up to switching decomposes and opens at any pair with
both paths avoiding all remaining contacts.
\item An ordinary $D$ with distinct contacts opens at any pair.
So does an ordinary lift of the internal edges of $P$ or $J_7$
when used as follows. Join these two groups by the two unchanged
cross edges, with no shared visit. In the resulting part one can
open at any two contacts, irrespective of the cross-edge weights.
\end{enumerate}
\end{lemma}
\begin{proof}
The first two assertions use the arcs of a cycle, the definition
of $B_i$ for an available triangle, or Lemma~\ref{lem:weld}.
For $T_j$ the visits are separate and distinct by the cut bound.
On the same underlying edge cut open the cycle containing that
edge in the balanced decomposition.

For $A$ there are six old edges since five triangle-free vertices
have at most six. They give $K_{2,3}$. By Lemma~\ref{lem:projected}
the four contacts join the four missing pairs. This makes the lift
bipartite. To open two contacts attached to disjoint pairs join
the pairs by two disjoint edges of the old graph. If the pairs
share a vertex in the class of size three, use that vertex for
one passage and a path of length two through the smaller class
for the other. The remaining graph is Eulerian and bipartite.

For $D$ there are five or six old edges. The old graph is connected
since four triangle-free vertices span at most four edges.
If two contacts occur on one underlying edge, there are six old
edges and the remaining three contacts occur singly. Change one
weight on the edge carrying two contacts to make the total even.
On the projection this differs from the unit signing on a cycle:
after switching back to ordinary weights, use a singly subdivided
edge and an old path between its ends. Lemma~\ref{lem:projected}
gives a balanced decomposition after the change. Open the cycle
containing the two contacts and undo the change, which affects
only the paths. For different underlying edges use
Lemma~\ref{lem:weld}.

The old graphs of $P$ and $J_7$ are $K_{2,3}$ and $K_{3,4}$
minus an edge, respectively. Indeed $P$ has at least six old
edges and $J_7$ has eleven. Thus all internal visits occur singly,
on distinct trails, and are at distinct vertices by the cut bound.
Close the cross ends on each side by one edge as in
Lemma~\ref{lem:projected}, giving this edge the bit making the
total even. We can traverse each side from one cross end to
the other with balanced residue. To see this, a singly subdivided
edge and an old path again rule out the unit class on the
projection. Decompose and remove the closing edge.
For selected contacts in the same group use
Lemma~\ref{lem:weld} there, replacing the closing edge by this
traversal of the other group and the two cross edges.
If the edge occurs on a residual cycle its weight must be correct,
so in this case choose its weight on the selected side to equal
that of the replacement before applying Lemma~\ref{lem:weld}.
The lemma allows arbitrary weights. For contacts on opposite sides
subdivide the closing edges and use Lemma~\ref{lem:weld} between
each selected contact and the corresponding subdivision. Open
the closing edges and join across the two actual cross edges.
The residue is unchanged and simplicity follows from disjointness
of the two sides.
\end{proof}

\begin{lemma}\label{lem:jdouble}
Join two $J_7$ groups by two unchanged cross edges. Suppose their
lifted internal parts are ordinary and have no shared visit.
Split the four contacts into two pairs in any way. One can
select one contact of each pair and open the joined part at the
selected contacts, using at most one other contact on the paths.
\end{lemma}
\begin{proof}
On each seven-set label the two classes by $0,1,2$ and $3,4,5,6$
with missing edge $03$. Subdivide the closing edge by contact
$7$, and denote the two original contacts by $8,9$. The three
attachments pair the multiset $0,3,3,4,5,6$ without loops or
repeating any old edge by Lemma~\ref{lem:projected}. Thus $0$
is paired to $3$ and we can permute $4,5,6$. All choices of the
distinguished pair are covered by the following table. Each word
uses the convention of Lemma~\ref{lem:fourcontacts} at vertices
$0$ through $6$, ordering neighbours numerically.
\[
\begin{array}{ccc|rr}
7&8&9&78&79\\\hline
03&34&56&4&232\\
34&03&56&4&92\\
45&03&36&128&84\\
\end{array}
\]
Each column opens at the indicated pair, with one even and one odd path and
even residual cycles in unit weights. In column $78$ the two
paths avoid $9$. This can be checked by following the pairs,
joining the two edges at the remaining contact. Select contact
$8$ of the first group and a contact of the second belonging
to the other prescribed pair. Open at these and the subdivisions
of the closing edges, and join across the cross edges as in
Lemma~\ref{lem:paths}.
\end{proof}

\subsection{Two odd parts}

We use the contact multigraph $N$ of Section~\ref{sec:incidence}.
As before $N$ is $3$-edge-connected when all parts have at least
three contacts, by vertex connectivity. The following argument
will also be used in the square reduction.

\begin{lemma}\label{lem:ring}
In an atom partitioned as in Section~\ref{sec:incidence}, suppose
exactly two parts $X,Y$ have odd total, each opening
at every pair. The other parts have four contacts, admit balanced
decompositions and open at every pair. Suppose there are at least
three parts. Each of the following conditions suffices for a balanced
decomposition.
\begin{enumerate}
\item Both odd parts have three contacts. Every other part
can open at any pair using at most one further contact on the paths.
When there are at least four parts, allow one exception to this
last restriction.
\item $X,Y$ have three and five contacts respectively. There are
one or two other parts. In the two-part case one can open at
any pair avoiding both further contacts, and the other can
open using at most one further contact.
\end{enumerate}
In the first case with just one even part it suffices that,
of the contacts with $X$ and those with $Y$, one from each
can be selected to give such an opening.
\end{lemma}
\begin{proof}
Use a cycle of $N$ through $X,Y$. Two links between them give a
digon, which we always use if present. There cannot be three such
links by the cut condition. With just one include that link.
Open the selected parts and form two cycles, using one path of
each on each cycle. As at order eighteen, an unused contact
traversed on paths of two parts specifies a relative order on
their paths. We need the graph of these requirements to be a
forest with $X,Y$ in different components. Indeed, after satisfying
the requirements we can interchange all path orders on the
component of $X$ to prescribe the total weight on the first cycle.
The second will then be balanced as well.

In (1), in the absence of the exceptional part, this graph is a
matching without the edge $XY$. If there are just three parts,
the even part has two links to each of $X,Y$ and there is one
link $XY$, so the weaker selection rule suffices. In general
$N$ remains connected on deleting any node of degree at most five,
since every component would require at least three links.
Thus a cycle as specified exists by the two-path form of Menger's
theorem, or by using the direct link. If the exceptional part
$R$ meets both odd parts and we are not using the digon, take
$X,R,Y$ on the cycle and return in $N-R$, using the direct link
when present. There cannot be unused links to $R$ from both $X$
and $Y$, since two links each would leave a cut of at most two around
these three nodes. At most one node in the requirements graph
can have degree greater than one, and it cannot be linked to
both odd parts. This proves the claim.

In (2) a single other part forces two links $XY$. With two other
parts $A_1,A_2$, the number of links between them equals the number
between $X,Y$. If this number is one some $A_i$ meets both $X,Y$
by counting their remaining links. Use that intermediate part.
If it is zero, each $A_i$ meets both. Indeed three links to $X$
would give a cut of size one around that pair. Use the four-node
cycle. Apart from $X,Y$ at most one part can contribute an extra
contact to a requirement, and it contributes at most one. No
direct link $XY$ is unused.
\end{proof}

\begin{lemma}\label{lem:fortythree}
Consider the row $(23,1)$ of \eqref{eq:higher}, with the closed
unbalanced triangle denoted by $X$. The same argument applies
after removing a $T_7$ of odd total, denoted by $X$, at order
$30$, leaving this row for the remaining groups. Assume the
following.
\begin{enumerate}
\item $X$ opens at any pair, and at order $30$ admits a
triangle replacement. The parts of types $A,B,D,T_{13}$ and
the lifted internal edges of $P,J_7$ are ordinary whenever their
own internal visits are distinct. All these parts have triangle-free
old interiors. The squares are balanced. In $EJ_7^2$ the two
$J_7$ groups, including their cross edges, have even combined weight.
\item At order $30$ the original graph is triangle-free.
\end{enumerate}
Then the whole graph decomposes.
\end{lemma}
\begin{proof}
First consider $D$. Its old graph has five or six edges. In the
first case each of its five visits is on a separate trail. In the
second there is one trail with two consecutive visits.
If a vertex $f$ carries two visits, the remaining three visits
must be on distinct vertices by vertex connectivity. Together
they form a separating triple. The six-set formed by adjoining
$f$ is one interior. At order $23$ use
Corollary~\ref{cor:small}. At order $30$ the six-set is triangle-free
and tight, hence $K_{3,3}$. This would require pairing the six
vertices of $K_{3,3}$ within the classes, since each has one
outside edge and the attachments come in pairs. This is impossible.

Similarly if $P,J_7$ share a contact on their internal visits,
they share just one. Otherwise deleting the remaining contacts
would disconnect the graph. On taking the two groups with this
contact we have a side with thirteen private vertices and three
other contacts as terminals. The same sizes occur for $T_{13}$.
At order $30$ first replace $X$ by its available triangle.
The thirteen-set is still separated by the same triple. Its edges
and attachments are unchanged and no new edge can lie within
the triple since the new graph is an atom. We now have order
$23$ in either case and can use Corollary~\ref{cor:small} on
the opposite seven-set.

In $AJ_7P$ without a shared contact the second odd part consists
of $P$ joined to $J_7$. It has five contacts. It opens as in
Lemma~\ref{lem:paths}. In $A^2D$ the second odd part is $D$. Use
Lemma~\ref{lem:ring}(2) in both cases.
In all remaining entries it is $E$, since every other part
has even total by the hypotheses. The ordinary parts of types
$A,B$ decompose by Lemma~\ref{lem:whole}, as does a joined
pair of $J_7$ groups of even combined total. Only the vanishing
of the discrepancy on internal cycles of the groups in use is
needed in that lemma, which holds by ordinariness.
Here $B$ opens at any pair by Lemma~\ref{lem:paths}, since
its old graph is connected by Lemma~\ref{lem:whole}. The four-set $E$ supplies paths at any pair by
Lemma~\ref{lem:small}. In $A^2EQ$ or $ABE$ use
Lemma~\ref{lem:ring}(1), letting $Q$ or $B$ be the possible exception.
In $EJ_7^2$ the two $J_7$ groups with their cross edges form one
even part. Apply Lemma~\ref{lem:jdouble} and the last assertion
of Lemma~\ref{lem:ring}.
\end{proof}

\section{Specified vertices at orders twenty-two to twenty-five}\label{sec:twoapices}

\begin{lemma}\label{lem:twocentres}
Let $J$ be a simple quartic atom with an even weighting.
Suppose two adjacent vertices $r,s$ meet all triangles and all
nonunit edges. Each of the following conditions suffices for
a balanced decomposition.
\begin{enumerate}
\item $m=22$.
\item $m=23$, $\xi\ne0$, and there are at most two unbalanced
triangles, sharing an edge if there are two.
\item $m=24$ and all nonunit edges are incident to $s$.
\item $m=25$, $\xi\ne0$, and all triangles are balanced.
\end{enumerate}
\end{lemma}

\subsection{Orders twenty-two, twenty-three and twenty-five}

First consider a group $T_5$. It contains triangles since its old
interior has seven edges. Whenever it contains both specified vertices,
or all nonunit edges are incident to a specified vertex inside it,
its side has odd total. If just one specified vertex $u$ belongs to
the group, the other, $v$, must be one of its three contacts. This
uses adjacency and the three separate visits. In this case
the other four vertices of the group span at most four old edges.
Since $u$ has an edge to $v$, they span exactly four, forming
a square. Two of the three subdivided edges of the projection
$K_5$ are the diagonals of this square. Neither has $v$ as
its subdivision, since $v$ has a neighbour at $u$. Therefore
the weighting on the projection differs from the unit class, by closing a
diagonal with an old path. If the total is even,
Lemma~\ref{lem:projected} gives a balanced decomposition of the
side. A decomposition rules out failure of the available-triangle
test in Lemma~\ref{lem:small} at even total. Indeed the alternative
there supplies all even triples and both cap bits, so having
a balanced decomposition in addition suffices.

At $m=22$ we can now use the proof of
Lemma~\ref{lem:evenstar}(1) with this observation in place of
its treatment of $T_5$. In detail, a $T_5$ supplies a triangle
and reduces to a strong atom of order $17$. A $T_7$ is disposed
of by Corollary~\ref{cor:small}. The remaining required gain
of six can only come from three closed triangles exhausting
$r,s$. Equality forces $T_9$ among the remaining groups and
its ordinary side reduces to order $13$.

At either odd order, if $\Delta\ge3$ the gain must be at least
$35-m\ge10$. At most eight can be charged to $r,s$. An uncharged
negative-cost group has to be $T_7$, which we can replace by
Corollary~\ref{cor:small}, using Theorem~\ref{thm:eighteen}
for an opposite closure of order $18$. Hereafter in this proof
use the same extension of strength to $18$ whenever applicable.

With $\Delta=1$ suppose the signing is obstructed. Take the
optimum in $\ker\xi$. Every closed triangle and every triangle
in the old interior of a group with $\lambda=0$ is unbalanced.
At $m=25$ we have $t=0$. At $23$ we have $t\le1$. If $t=1$
no triangle within a lifted group with distinct internal visits and
$\lambda=0$ can occur, since it would be unbalanced and would
not share an edge with the closed triangle. The same argument
applies to any old interior with $\lambda=0$ in this case.
At $m=23,t=0$ at most one group with $\lambda=0$ can have a
triangle in its old interior. We can have a group with a triangle
but nonnegative cost, so we detail below the use of the table
in this case.

The $T_7,T_9,T_{11}$ groups admit replacement by
Lemma~\ref{lem:threegroup}. In all uses the side is unit after
switching and contains at most two triangles. At $m=23$ a $T_5$
is handled as at $22$, and a single group with $b=0,L=3,s=6$
by Corollary~\ref{cor:small}. For sizes eight and ten in the
exclusions of \eqref{eq:higher} the group cost would be at least
six. This exceeds the available budget of four, or two plus
a possible negative contribution of at most $17/10$.
At $m=25$ there is no negative-cost group left.

For clarity at $m=23,t=0$ with no negative group and budget
two, an old triangle in a group with $\lambda=0$ requires
some care only in cross groups. Among the closed groups the
numerical conditions already exclude a four- or five-set with
$b+2L=6$ except for $E$ of cost two. Two cross groups would
be needed. A multiple-component group costs at least one, and
at most one could attain this lower value, by the triangle
condition. In the absence of an internal triangle a multiple
group costs at least $11/5$. Meeting the eight or more cross
incidences of a multiple group with single groups of combined
cost at most one is impossible. The only affordable ones after such a multiple group
are $J_7$ at $3/10$ each, needing at least four. With no
multiple group we have the sharper estimate. For $b=4$ the
only new cost below two would be the four-set with $L=1$,
already a negative group before sharpening. At $b\ge6$
the sharper cost is at least four. For $b=2$ only $J_7$
costs at most one. Thus the $(23,0)$ list applies unchanged.
With a negative group all other old interiors with $\lambda=0$
are triangle-free, so the table applies directly.

At either order with $t=0$ the only entry of concern is $A^2E^2$.
Both four-sets would contain triangles, needing the two specified
vertices in different closed groups, impossible since $rs$ is
an edge. In every other entry apply Lemma~\ref{lem:whole}.
The squares are balanced. The two groups with cross edges,
if present, have even combined weight by subtraction.

For $m=23,t=1$ apply Lemma~\ref{lem:fortythree}.
The conditions on the internal parts follow from the restriction
to $\ker\xi$ and the shared-edge hypothesis. In $EJ_7^2$,
one of $r,s$ is inside $E$, which contains triangles. The other
is on the closed triangle and, by adjacency, is also a contact
of $E$. All its incidences are used. In particular both $J_7$
groups and their cross edges have unit weights, giving even
combined weight. This proves the three stated cases.

\subsection{Order twenty-four}

Here the strength conclusion is required only with nonunit
edges at $s$. Suppose $\Delta\ge2$, so a gain of four is needed.
All $T_7$ groups give a reduction to order $17$. A remaining
negative-cost group must contain $r$ or $s$. There are at most
three closed triangles since $r,s$ are adjacent. With two or
more closed triangles, both vertices are on $F$. In fact, if one
vertex is used twice, its edge to the other must be used. With
three both are exhausted. With zero or one, a $T_5$ is necessary
since the other negative costs give less than two each. This
$T_5$ accounts for both vertices, one inside and the other either
inside or at a contact. In particular both vertices are outside
the old interiors of all other groups. The rows for $24$ in
\eqref{eq:higher} apply.

At $t=0,1$ a $T_5$ is present. Its part opens at any pair by
Lemma~\ref{lem:weld}, since its seven old edges connect the five
vertices. If its weight is even it also decomposes, as proved
at the beginning of this section. Any $T_9$ in the $t=0$ row
has connected old interior by tightness. It opens at any pair.
If its weight is even, exactly one of its three contacts has
unequal incident weights, as all nonunit edges are at $s$
and this vertex is outside its interior. After suppression
the two other subdivided edges, of weight zero, each close
through an old path, so the projection differs from the unit
class. It decomposes by Lemma~\ref{lem:projected}.

Consider also any $A$ in the $t=0,1$ rows. Its old graph is
$K_{2,3}$ and it has the four prescribed missing pairs by
Lemma~\ref{lem:projected}. If the total is even the lift is
ordinary since a contact at $s$ has equal incident bits and can
be switched if necessary. At odd total the part still opens at
any pair by Lemma~\ref{lem:weld}. At $t=0$ we thus have three
parts with degrees $3,3,4$ in $N$. If the degree-four part is
odd, it shares two contacts with either of the others. Open
it and the other odd part at their two common contacts, and
join paths of like weight. There is no other common vertex.
If both degree-three parts are odd use
Lemma~\ref{lem:ring} with the even $A$. With all totals even
decompose the three parts separately.

At $t=1$ the specified vertex outside $T_5$ belongs to both
$T_5$ and the triangle. All edges outside these two parts are
unit, and all other parts are ordinary. In particular $B$
decomposes and opens at any pair by Lemmas~\ref{lem:whole}
and~\ref{lem:paths}, and the joined $J_7$ groups decompose by
Lemma~\ref{lem:whole}. The triangle and $T_5$ have the same
total. If it is odd use Lemma~\ref{lem:ring}(1), with $Q$ or
$B$ the possible exception or using Lemma~\ref{lem:jdouble}
for $J_7^2$. If it is even decompose separately.

For $t=3$, a $T_9$ or $T_{11}$ has ordinary weights, as it
misses both exhausted vertices. For $t=2$ in $T_9^2$ at least
one nine-set has all weights unit including attachments, since
$s$ has at most one visit left. The old interiors are
triangle-free. In each case Corollary~\ref{cor:one} and
strength on the opposite closure suffice.

Finally let $t=2$ with three $A$ groups. Their visits are
all on distinct trails within each group, since each old
interior is triangle-free and has six edges. Thus $rs$, an
edge on $F$, must belong to one of the two triangles, say $U$.
The other triangle $V$ uses one of $r,s$. If all three $A$
parts have even total they are ordinary as above. We may
decompose the triangles separately if balanced, or use
Lemma~\ref{lem:ring}(1) if both are unbalanced.
Otherwise the vertex $s$ must have a visit in an $A$ part
with unequal incident weights. Call this part $A_0$. Now $V$
uses $r$, so $V$ and $A_0$ are odd and $U$ is balanced.
Use the links $A_0,U,V$ at $s,r$ and return from $V$ to
$A_0$ in $N-U$. This is possible by the cut condition.
The paths through $A_0$ can avoid all further contacts, since
the only unequal pair is at the selected contact $s$ and
the paths for the ordinary weighting leave balanced residue.
The other two $A$ parts can likewise avoid all extra contacts
when used. The two triangles share only $r$, already selected.
Thus the two cycles around this circuit can be made simple
and balanced by the free assignment at $V$. This completes
the proof of Lemma~\ref{lem:twocentres}.

\section{Four-edge cuts and even order revisited}\label{sec:thirty}

\begin{proposition}\label{prop:even30}
Every triangle-free simple quartic atom on $30$ vertices has
an even-cycle decomposition.
\end{proposition}
\begin{proof}
Take unit weights and suppose $\Delta\ge2$. The only negative
groups are $T_7$. Any two groups of types $T_7,T_9,T_{11}$
suffice: replace both using Corollary~\ref{cor:one}, just
as in Proposition~\ref{prop:even28}. The resulting atom has
order between eight and sixteen. With no $T_7$, use the first
row of \eqref{eq:higher}. The entries not yet covered use only
$A,B,Q$ and possibly a pair of $J_7$ groups. Apply
Lemma~\ref{lem:whole} and use that both cross edges are unit.

With a single $T_7$ set it aside. We can also exclude the
single six-set with $b=0,L=3,\lambda=1$: first replace $T_7$
and then apply Corollary~\ref{cor:small}. The remaining
order and cost bound, in the units of \eqref{eq:order}
and \eqref{eq:budget}, are $43$ and four. These are exactly
the conditions of the $(23,1)$ row after the removal of
the closed triangle. A four-set $E$ cannot occur. Apply
Lemma~\ref{lem:fortythree}, using $T_7$ for $X$.
\end{proof}

\begin{lemma}\label{lem:apex23}
In the setting of Lemma~\ref{lem:expand}(1) at order $21$ or
$23$, use a coherent choice for the fragment at $r$. For the
zero choice require disjoint passages at some pairing $i$.
For a nonzero choice use its zero position for $i$. In either
case require one of the following conditions.
\begin{enumerate}
\item disjoint passages at a pairing different from $i$,
\item no two triangles at $r$ can induce $i$,
\item two odd passages at $i$, possibly meeting one another,
with even residue.
\end{enumerate}
Then the expansion admits an even-cycle decomposition.
\end{lemma}
\begin{proof}
The argument of Lemma~\ref{lem:expand} through the choice of
the optimum in $\ker d_{r,i}$ applies. Indeed $\Delta\ge3$
requires at least twelve units of gain, $r$ pays at most
four, and an uncharged $T_7$ can be replaced. The zero
choice needs disjoint passages at $i$ just for the rank repair.
In the proper optimum $r\in F$ with the pairing $i$, and
each closed triangle has weight one. At order $21$ the rest of
the proof of that lemma through the decomposition away from the
two possible triangles is unchanged.

At $23$ there are at most two closed triangles, all through $r$.
The old interiors are triangle-free. A group with $b=0,L=3$
has three distinct contacts. At $r$, if present, the two
weights of this visit agree since the pairing is $i$. We can
thus switch the side to unit weights. For sizes six through
eleven we can replace by Corollary~\ref{cor:one}, using strength
at orders twelve through seventeen. Smaller interiors are
impossible by the edge bound. The three rows of
\eqref{eq:higher} for $23$ apply. At $t=1$ apply
Lemma~\ref{lem:fortythree}. To check ordinariness, an internal
lift with distinct visits is a subdivision of a simple graph
by Lemma~\ref{lem:projected}. No subdivision vertex can lie
on a triangle within that part, and its weights at $r$ can
be switched to unit. The four-set $E$ cannot occur.

At $t=0,2$ we can use Lemma~\ref{lem:whole} on the groups
with $b=0,L=4,\lambda=0$ and on a pair of $J$ groups, which
have even combined weight by subtraction. Squares are balanced.
At $t=2$ the vertex $r$ is exhausted, so all remaining edges
are unit. The entry $AR^2$ is impossible since the two six-sets
together have boundary at most four, using just two internal
visits and no cross visits. For $A^2W$ the four-set $W'$
has four old edges forming a square. Its four visits join
opposite vertices in pairs by triangle-freeness, giving a
bipartite lift. In $AP^2$ the two ends in each $P$ of the cross
edges lie in the same class of its old $K_{2,3}$ by
Lemma~\ref{lem:projected}. Join them by a simple old path
of even length, leaving bipartite Eulerian residue with the
contacts. The two paths and cross edges make a simple even
cycle, even if a contact is shared, since neither path uses
a contact.

As before when $t=2$ the two closed triangles induce $i$.
Use disjoint passages at a different pairing to merge them,
or the odd passages at $i$ to close the two triangles separately.
In the latter operation each path is simple, and no cycle
needs both paths. This also gives the asserted extension at $21$.
\end{proof}

\begin{lemma}\label{lem:extendedpoles}
For a triangle-free shore of a split of order nine through twelve
with unit internal weights and distinct terminals there are disjoint
passages at some pairing. At orders nine and ten there are also
disjoint passages at a different pairing or two odd passages at
the original pairing. In the latter case the same routing may
witness both requirements.
\end{lemma}
\begin{proof}
Apply the deletion check of Lemma~\ref{lem:poles} to the closure
orders ten through thirteen. The respective counts are
$22,41,226,1035$, with one record per deletion in
\texttt{more-poles.jsonl}. The extended reader again reconstructs
each required deletion from the quartic stream. At the smaller
two sizes it checks both explicit partitions on the same input,
comparing the unordered pairings by their endpoints. For the
same pairing it checks odd lengths instead of disjointness in
the second partition.
\end{proof}

\begin{proposition}\label{prop:largesplit}
A simple triangle-free $4$-edge-connected quartic graph of
order $29$ or $30$ with a split has an even-cycle decomposition.
\end{proposition}
\begin{proof}
Use the splitting tree of Proposition~\ref{prop:split}.
If the largest order is at most $18$, use strength there and
the four-port rules on all other nodes. The case of two nodes
of order greater than $15$ must consist of just two of order
$16$, by the order sum. In either such node every triangle
meets the vertex being expanded. The rank deficit is zero since
a positive deficit would require twelve units of gain, but
the specified vertex and at most one other negative group
$T_7$ together supply at most six. Thus we have both strength
and the prescribed pairing assertion. Each shore offers a
coherent choice by the four-port argument. Their two even-sum
triples agree at some pairing and suffice.

Otherwise the largest node has order $m$ from $19$ through
$24$, with one expanded vertex $r$. The attached shore has
at most twelve vertices, so has a coherent choice. For
$m=20,22,24$ use the even-order specified-vertex results of
Proposition~\ref{prop:split} and Lemma~\ref{lem:twocentres}(3),
taking any neighbour for the second vertex. For $m=23$ the
shore of order seven or eight supplies the passages proved
in Proposition~\ref{prop:split}. Use Lemma~\ref{lem:apex23}.

At $m=19$ or $21$ the shore has order eleven or twelve, or
nine or ten respectively. At distinct terminals apply
Lemma~\ref{lem:extendedpoles}. At a repeated terminal use
the final paragraph of the proof of Lemma~\ref{lem:poles}.
In detail, if a disjoint cap is obtained, two triangles at
$r$ cannot induce the cap since the two ports at the common
terminal would then give a triangle in the original graph.
For a nonzero coherent choice whose zero is elsewhere we
already have a disjoint pairing different from it. If both
through bits are available at both through pairings, take
a nonzero coherent choice with zero at a through pairing
when the cap bit is one. If the cap bit is zero and both
through bits are available, take a nonzero choice vanishing at
the cap, where the same prohibition of two triangles applies.
Thus Lemma~\ref{lem:expand}(1) at $19$
or Lemma~\ref{lem:apex23} at $21$ gives the result.
\end{proof}

\section{Six-edge cuts at order twenty-nine}\label{sec:edge29}

\begin{proposition}\label{prop:edge29}
A triangle-free simple quartic atom $G$ of order $29$ having
a six-edge cut with both shores of order at least three admits
an even-cycle decomposition.
\end{proposition}

Use the reduction at the start of Section~\ref{sec:arms}.
Write $P$ for the smaller core and $W=G-P$. After applying
the result for two cores through order $15$ we have
\[
 s=|P|\in\{6,8,9,10,11,12,13\},\quad
 w=|W|=29-s,\quad k\le\min(3,13-s),
\]
where $k$ counts repeated contacts. Indeed no reduction of $W$
can reach order $15$. All the contact bounds of
Section~\ref{sec:arms} apply, including \eqref{eq:terminal}
and the consequences of $k=w-16$. For a two-centre substitution
producing an atom, we use the following hypotheses at the resulting
order.
\[
\begin{array}{c|l}
 \text{order}&\text{additional requirements}\\\hline
18,20,22&\text{none}\\
19,21,23&\xi\ne0,\text{ at most two unbalanced triangles,}\\
        &\text{sharing an edge if there are two}\\
24&\text{all nonunit edges incident to one centre}\\
25&\xi\ne0,\text{ all triangles balanced}
\end{array}
\]
Use Theorem~\ref{thm:eighteen}, \cite[Lemma~18.2]{AH},
Lemma~\ref{lem:oddstar} and Lemma~\ref{lem:twocentres}.
The two centres meet all triangles and all nonunit edges.
Without contraction, a nonzero even-sum triple of arm changes
suffices for $\xi\ne0$ since the weights on these arms are
nonconstant and $W$ is connected.

At $s=6$ repeat the six-vertex construction of
Section~\ref{sec:arms}. Without repetition it gives the balanced
triangles and nonzero discrepancy needed at order $25$.
With repetition, contracting the pair of zero-weight arms gives
only one centre with nonunit edges at order $24$.
At $s=8,k\le2$, Lemma~\ref{lem:links} gives the required choices
at orders $23$ and $22$.

\subsection{Three repeated contacts}

This argument applies also when the smaller shore is tight with
some repeated port ends in it. Three repeated contacts give a
separating triple. For $s=8,9,10$, Corollary~\ref{cor:one}
gives a replacement with exactly one unit edge on the triangle,
since there are at least two available odd triples.
At $s=9$ use the order-$20$ result with two vertices of this
triangle. At $s=10$ the remainder off the three contacts is a
core of order $16$, so the new triangle is the only triangle.
Use the order-$19$ result. Two changed edges cannot be a cut.

At $s=8$ all additional unbalanced triangles must use
the unit edge. Thus the order-$21$ result suffices unless its
ends have two common neighbours off the three contacts.
In that event transfer both ends to the smaller shore. They
are nonadjacent in the original graph, and the enlarged shore
is tight of order ten. Its exterior contacts are the two
common neighbours and the remaining initial contact, each with
two labels. The remaining sixteen vertices form a core. In the
original $W$ delete the three initial repeated contacts, then
both common neighbours, each time removing a vertex of degree
two. The common neighbours have degree two after the first
three deletions and are then nonadjacent by tightness. Any
further step would reach order $15$. The argument at $s=10$
now applies. Transfers are made in the original graph before
inserting a triangle.

\subsection{Two-centre choices at nine through eleven}

We may suppose $k\le2$. Use the following additional finite choices,
verified below.
\begin{enumerate}
\item At $s=9,11$ take a two-centre choice separating all
repeated pairs. If $k=0$ there are at least two unordered
partitions to choose from, so a split can be avoided. This
gives orders $22,20$ respectively. There are just three exceptions
to this rule, at $s=9,k=2$.
\item At $s=10$ we have the alternatives of
Lemma~\ref{lem:links}(1), giving order $21$ directly or
$20$ after contraction.
\end{enumerate}

In each exception at $s=9$, denote the two repeated contacts
by $u,v$ and the two singles by $a,b$. Write $U,V$ for
the two-element neighbourhoods of $u,v$ in $W$. Neither of
$a,b$ lies in both $U,V$ by \eqref{eq:terminal}.
Transfer $u,v$ into the smaller shore. The two-centre charts
for this enlarged eleven-set permit both assignments
\[
       (U+a,V+b)\qquad\text{and}\qquad(U+b,V+a),
\]
where $+$ means adjoining a label. The two labels with end
$u$ in the enlarged shore stay in one triple, and likewise at
$v$. A pairing of labels at the same end uses a path of length
zero. The disjointness test on the two paths internal to the
triples is unchanged, so the lifting proof still applies.

Unless $\{a,b\}=U$ or $\{a,b\}=V$, at least one assignment
has distinct contacts in each triple. Any shared contact then
prevents a split. With all six contacts distinct both assignments
work for simplicity, giving different unordered partitions,
so choose one avoiding a split. We have order $20$. If instead
$\{a,b\}=U$, transfer just $u$. The exterior contacts are now
$a,b,v$, each carrying two labels. This gives precisely the
order-ten case of the three-contact argument, since deleting
these three in $W-u$ leaves a core of order $16$. The case
$\{a,b\}=V$ is symmetric.

\subsection{Path choices at twelve and thirteen}

At $s=12,13$ we have $k\le1,0$ respectively, and the path
substitution of Section~\ref{sec:arms} suffices apart from three
cases. Here we allow the odd path to depend on the pairing of the
other four labels. Only the ends and weight of the added edge
have to be fixed. A balanced decomposition determines one pairing
at the new centre. The disjointness test within that row
guarantees a simple lift even if the odd path and another path
occur on the same cycle.

The odd path has labels at distinct contacts.
If the four arms have a repeated contact their equal weights
allow contraction. In this case $s=12,k=1=w-16$. The graph off
the centre before adding the new edge is then a tight graph
on sixteen vertices with distinct terminals. Without contraction
it is tight on sixteen or seventeen vertices, with any double
contact incident with the new edge. These are the degree and size
conditions of the earlier path argument. In particular a split must
have its shore away from the centre tight before adding the edge
and containing both ends of this edge. All vertices of the tight
exterior outside that shore have degree at least three there
before the edge addition. At least three such vertices are
necessary, since deleting just one or two would remove more
than twice their number of edges. The shore therefore has size
at most fourteen and the branch off the centre is handled by the
same four-port rules, including the case of a parallel edge.
For an atom use strength through $18$.

The three exceptions have $s=12,k=1$. Use a two-centre choice
separating the repeated pair. The double contact has no neighbour
among the four singles by $k=w-16$. The only possible triangles
are at the common contact with the two centres, or on the pair
of singles assigned to either centre. The chosen arms have a
nonzero vector of changes and allow at most one unbalanced
triangle among these three, so order $19$ applies.

\subsection{Verification of the choices}

The lists for $s=9,10,11$ are those of Lemma~\ref{lem:links}.
The same independent completion count on \texttt{extra.g6.gz}
for $s=12,13$ gives respectively $1\,616,15\,334$ representatives
before the tightness test. The labelled counts are
$4\,340\,270\,088\,000$ and $657\,100\,791\,547\,200$. The
tightness test leaves $1\,615,15\,326$ cores. The catalogue and
totals agree with \cite[Section~12]{AH}.

The program \texttt{extra-replay.py} reads the positive
charts in \texttt{links.jsonl}, \texttt{extra.jsonl.gz} and
\texttt{handles.txt.gz}. It checks every required label assignment
and exact edge partition. The new two-centre charts use the nine
rows of Section~\ref{sec:arms}. For the enlarged cores the label
list consists of the two remaining old labels in increasing order
followed by the two new vertices twice each. The reader adds the
two repeated contacts to the graph and tests both required
assignments, checking the endpoints with multiplicity. In the
path charts a three-digit field $ijp$ denotes the positions of
the odd path ends in the sorted list, starting at zero, followed
by the code for the other arm weights. In increasing order of
the four remaining labels these are zero followed by the bits
of $p$ from least significant to most significant. Each of three
fields then lists the odd path, the other two paths, and all
residual cycles, separated by commas, using letters starting
at \texttt{a} for vertex zero. The reader checks the three
different pairings, the required parities and disjointness,
as well as simplicity and exact coverage. In the three fallback
cases it checks the two-centre rows and the triangle bound.

At order ten, as at eight, use all contact graphs consistent
with \eqref{eq:terminal}, the degree bounds and triangle-freeness.
For efficiency use bit sets indexed by these graphs. For a
separated assignment each unbalanced triangle requires two
equal arm bits and the corresponding old edge, or a common
contact with equal arm bits. Exclude any graph with three
such triangles or two without a common edge. Check the
no-split alternatives and the contraction rules of
Section~\ref{sec:arms} on the surviving sets, taking the union
over choices. Only sufficiency of the supplied charts is needed.
The counts by $k$, including local graphs only at order ten, are
\[
\begin{array}{r|rrr|l}
s&0&1&2&\text{exceptional cases included}\\\hline
9 &5&55&121&3\text{ enlargements}\\
10&147\,776&98\,007&11\,424&\\
11&184&2\,148&5\,039&\\
12&1\,615&19\,262& &3\text{ two-centre choices}\\
13&15\,326& & &
\end{array}
\]
This completes the proof of Proposition~\ref{prop:edge29}.

\section{Order twenty-nine without a small cut}\label{sec:square29}

It remains to treat a simple triangle-free quartic atom $G$ of
order $29$ satisfying
\begin{equation}\label{eq:bound29}
           |\delta_G(U)|\ge8\qquad (3\le |U|\le26).
\end{equation}
Apply the square and twin rules of Section~\ref{sec:cutbound},
including the same preferences. The proofs through
Lemma~\ref{lem:changesquare} use only \eqref{eq:old}, simplicity
and the eight-edge bound on sets of the indicated sizes. They
apply unchanged with \eqref{eq:bound29}. Write $H$ for the result
of the suppression, with order $m=25,23,21$ according as we used
a square, twins, or the enlargement at twins. For each split the
two shores still contain two marks each, and their minimum sizes
at these three orders are six, four and two, respectively.
We use the group notation of Section~\ref{sec:lists}, distinguishing
a group $D$ from the vertex set removed in the suppression.

\subsection{A split of the marked graph}

\begin{lemma}\label{lem:split29}
If $H$ has a split then $G$ has an even-cycle decomposition.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:splitmarked} the splitting tree is a path.
No preferred twins can occur in $G$, since their selection would
give three marks on a triangle, impossible at a split.
The largest node has order at most $20$. Root there. All other
nodes have order at most $15$ by the order sum, so we may use
the same branch rules as in Lemma~\ref{lem:splitmarked}.
Through order $18$ at the root use strength and the earlier
order-five repair. At order $20$ there is only one branch.
Its contracted vertex $r$ and the other two marks give exactly
the hypotheses of Lemma~\ref{lem:evenstar}(3). The alternative
five-set in that lemma would give preferred twins by the test
in Section~\ref{sec:cutbound}, since all its edges and
attachments are unchanged in $G$.

At order $19$ with two branches we must have $m=21$ with both
branches of size two. Each consists of two parallel marks. Use
Lemma~\ref{lem:expand}(2), since a triangle using the cap at
one of the contracted vertices but missing the other would
already have been a triangle of old edges. This leaves order
$19$ with one branch. Its vertex $r$ accounts for all twists
except two marks off $r$. The functional $\xi$ is nonzero.
Indeed two changed edges do not form a cut, and with two extra
changes at $r$ the support is not a star since the graph is
simple and the two marks avoid $r$.

Suppose there is an obstruction. A deficit of at least three
needs gain sixteen, whereas $r$ and the two marks account for
at most twelve. Indeed, by \eqref{eq:bound29}, every negative
group not containing $r$ has an internal mark. Hence $\Delta=1$.
Use an optimum in $\ker\xi$. Each closed triangle off $r$ and
each triangle within an old interior with $\lambda=0$ off $r$
uses both marks, since it must be unbalanced. Thus $t\le3$.
A single group with $b=0,L=3$ at sizes four through seven or
nine through thirteen gives a separating triple with one side
of size three through seven off the triple. Use
Corollary~\ref{cor:small}. In particular a five-set on either
side has opposite closure of order $14$. For size three the
opposite closure has order $16$, and there is no exception in
Lemma~\ref{lem:small} at size three.

Any remaining negative group needs two triangles in its interior,
so must contain $r$. It gives at most $17/10$. This excludes
$t=0$, with budget $-2$. At $t=1$ the budget is zero.
If a negative group occurs, the closed triangle must use both
marks and all other groups with $\lambda=0$ have triangle-free
interior. The zero-budget calculation of Section~\ref{sec:account}
therefore gives only $A$ groups and possibly $J_5J_7$.
Without a negative group the zero-cost equation gives only $A$.
Neither can supply the required order $35/2$.

At $t=2,3$ the vertex $r$ is on $F$. The interiors with
$\lambda=0$ satisfy $b+2L\ge8$ for $s\ge4$. Indeed a nonempty
cut of at most two marks cannot raise the count to $2s-3$ by
the two-class estimate in Proposition~\ref{prop:square}.
With $t=2$ the budget is two. The possible triangle on two
marks occurs at most once, so two multiple-component groups of
cost one are impossible. The cross-cost bounds in that proposition
exclude cross edges. The order remaining is sixteen and the
possibilities are $A^2Q,AB$. With $t=3$ no marks remain and
the budget is four. There are no cross edges and only $AD$
fits the remaining order $29/2$ after the indicated triple
reductions. The single group of size eight with $b=0,L=3$
costs six and never fits these budgets.

To finish, in any of these $A$ groups give each projected edge
the sum of the discrepancies $\xi$ along its lifted trail. Thus
we compare the trail weight with the parity of its length.
This lifted discrepancy is a cut of the projected $K_5$, since
all internal cycles lift into $\ker\xi$. The two marks and,
possibly, the one remaining visit at $r$ affect at most three
projected edges. A nonzero cut would need four. Thus no internal
edge without a subdivision is a mark. The five vertices induce
the old $K_{2,3}$, and by Lemma~\ref{lem:projected} its four
contacts give exactly the four missing pairs. The lift is
ordinary and opens while avoiding both unused contacts.

At $t=3$ neither $r$ nor a mark can occur in $A$, which would
give preferred twins. At $t=2$ an $A$ avoiding $r$ must therefore
use two marks. If both triangles use $r$, these are all the
remaining marks and permit only one $A$. Otherwise both marks
are on the triangle off $r$, and each $A$ would have to use the
one remaining visit of $r$. So only $AB$ remains, and $B$ misses
$r$ and both marks. It has ten old internal edges, by
\eqref{eq:bound29}, and distinct contacts. Its minimum internal
degree is at least two since six vertices span at most eight
old edges. Thus it opens by Lemma~\ref{lem:fourcontacts} and
decomposes by Lemma~\ref{lem:whole}. Lemma~\ref{lem:ring}(1)
now suffices. Lifting through the branch and restoring the
removed vertices proves the assertion.
\end{proof}

\subsection{An unsplit square reduction}

\begin{proposition}\label{prop:square29}
Under \eqref{eq:bound29}, if $G$ contains a square, it has an
even-cycle decomposition.
\end{proposition}
\begin{proof}
After Lemma~\ref{lem:split29} take $H$ to be a simple atom.
Then $\xi\ne0$ since the four marks have maximum degree two
and a cut of size four in an atom is a star.

First $\Delta=1$. Otherwise the gain required is $35-m$,
equal to ten, twelve or fourteen. As in
Proposition~\ref{prop:square} every object uses an internal
mark. Let $p$ be the number of $T_5$ groups among the objects.
With $q$ objects there are at most $2q+2p$ units of gain and
$q\le4$. Thus $p\ge1$ and $p+q\ge5$. Some $T_5$ must use a
single internal mark and no boundary mark. Indeed the sets of
marks counted for distinct objects are disjoint even if we
count boundary marks as well for the $T_5$ groups, since their
boundary edges go to $F$. We obtain preferred twins. This
excludes $m=25,21$ by the choice rule. At $m=23$ the marks must
now be a triangle and a disjoint edge, and we need $p+q\ge6$.
At most two disjoint groups can use internal marks from this
configuration, so $p=2,q=4$. Then every object uses exactly one
mark and none remain for the boundary of either $T_5$. But one
of the two five-sets must contain an edge of the marked triangle,
and both remaining marks of that triangle are incident with this
five-set. This is impossible.

Suppose the signing is obstructed and take an optimum in $\ker\xi$.
Each closed triangle uses two marks, so $t\le2$ and $t\le1$
for $m=25$. Any such triangle excludes preferred twins, since
a triangle with exactly two marks cannot be formed from a
triangle of marks and a disjoint mark. We record three details
of the cost check.

First, for $\lambda=0$ and $s\ge4$ the proof of
Proposition~\ref{prop:square} gives $b+2L\ge8$, with a
possible four-set exception at $m=21,23,t=0$ requiring three
marks. If this exception occurs, at most one mark remains
for other components. The exceptional component requires cross
edges. In a multiple group its $q\ge33/5$ plus another summand
gives cost at least two for $\gamma+\lambda=0$, and at least
four otherwise. This leaves no room for a second cross group.
As a single group it could gain $2/5$ at $b=4,L=1$. Meeting
four cross ends with cost at most $12/5$ is impossible. A
single-component group with $b=4$ costs at least $18/5$,
two groups with $b=2$ cost at least $46/10$, and a
multiple-component group has at least eight cross ends and
would need yet another cross group. At $b\ge6$ the four-set
itself would cost at least $19/10$, leaving less than one.
Here the other cross groups cost at least $11/5$ each since no
other component can contain a two-mark triangle.

Second, at budgets $m+2t-21\le4$ no cross groups survive.
The lower bounds in Proposition~\ref{prop:square} give $11/5$
per such group except possibly for $Y$, of cost one, using
two marks. To see the exception directly, a triple spanning
a triangle can have $q=28/5$ at $b=4,L=1$. The next possibility
costs at least $79/10$ in $q$, and total $q<46/5$ with the
cheapest triple requires just one further singleton.
At budget two, two copies of $Y$ exhaust the budget, so the
eight vertices in their union have boundary at most four by
the order-eighteen argument. At budget four, there is room
for at most one $Y$. Either $m=25,t=0$ with the square preference
or at most two marks remain. A second group would have to have eight cross ends
and cost at most three. Apart from a second $Y$ the only
possibility is two components of type $(2,4,1)$, by the
component bounds. Each gives a triangle from an old edge
and a parallel trail with one visit. These triangles are
unbalanced since the group has $\lambda=0$, and would each
need two more marks.

Third, the table tests below impose $b+2L\ge8$ for $s\ge3$
in groups with $\lambda=0$, also imposing the upper bound
$s^2/4$ on $2s-b/2-L$. For $s\ge4$ the latter is automatic.
A triple at equality six would itself be a triangle, which
at the higher budgets is excluded by the square preference
or exhaustion of the marks. At lower budgets the cross groups
have already been excluded. Apply the enumeration of
Section~\ref{sec:lists}, without further exclusions.
\[
\begin{array}{cc|l}
 m&t&\text{possibilities}\\ \hline
25&0&A^3Q^2,\ A^2BQ,\ A^2C,\ A^2E^2,\ AB^2\\
25&1&A^3S_5,\ A^2DQ,\ A^2EQ^2,\ A^2FQ,\ A^2G,\ A^2U,\ A^2Z^2 x_1,\\
&& ABD,\ ABEQ,\ ABF,\ ACE,\ AE^3,\ B^2E\\
23&2&A^2Q^3,\ A^2W,\ ABQ^2,\ ACQ,\ ADE,\ AE^2Q,\ AEF,\ AH,\\
&& AP^2,\ B^2Q,\ BC,\ B E^2
\end{array}
\]

At $t=0$ for $m=25$ the entry $A^2E^2$ would use too many
marks. Indeed each $E$ uses at least one by the old edge bound,
and each $A$ uses an even number on the lift. With no marks
an $A$ would give preferred twins. The other entries give
balanced decompositions by Lemma~\ref{lem:whole}.
For $m=21,23,t=0$ we have the same no-cross list and proof
as at the corresponding orders in Proposition~\ref{prop:square}.
At $m=21,t=1,2$ or $m=23,t=1$ the same no-cross analysis there
applies as well. In particular a two-mark triangle has excluded
preferred twins, so that an unmarked $A$ is impossible.

At $m=25,t=1$ two marks remain. Each $A$ needs two, and
$E,F',G'$ each require at least one by the old edge bound.
Only $ABD$ and $B^2E$ survive. In $ABD$ the lifted discrepancy on
the projected $K_5$ of $A$ vanishes by the cut size there.
Thus both marks are on a single lifted edge, so the old
interior and the ordinary lift give the paths in
Lemma~\ref{lem:paths}(3). The unmarked $D$ has distinct
contacts. A repeated visit would give a separating triple
as in Lemma~\ref{lem:fortythree} and a six-set of nine old
edges, violating \eqref{eq:bound29}. Hence it opens at any
pair and has odd weight. In $B^2E$ both marks are used on
$E$ including its attachments, since each $B$ uses an even
number. This $E$ has odd weight by subtraction, so opens by
Lemma~\ref{lem:small}. In both cases the unmarked $B$ groups
decompose and meet the hypotheses of Lemma~\ref{lem:fourcontacts},
as in Lemma~\ref{lem:split29}. Use Lemma~\ref{lem:ring} with
the closed triangle and $D$ or $E$ as its odd parts.

At $m=23,t=2$ no marks remain. Thus $A$ and $E$ are impossible
and only $B^2Q$ and $BC$ survive. Again the $B$ groups can
use Lemma~\ref{lem:fourcontacts}. The $C$ part decomposes by
Lemma~\ref{lem:whole} and opens at any pair by
Lemma~\ref{lem:paths}. Use Lemma~\ref{lem:ring}(1), with $Q$
or $C$ as its possible exception. All these decompositions
lift, completing the proof.
\end{proof}

\subsection{Girth at least five}

\begin{proposition}\label{prop:hex29}
Under \eqref{eq:bound29}, if $G$ has girth at least five
it has an even-cycle decomposition.
\end{proposition}
\begin{proof}
Use the hexagon reduction of Proposition~\ref{prop:girthfive}.
Here $18\cdot29>\binom{29}{2}$, so the same length-three
path count applies. Now $H$ has order $23$. Again the marks
form paths of lengths one and two, and every triangle uses two
marks, with distinct triangles vertex-disjoint.

We give the extra cut check. With a nontrivial cut of size at
most four, each shore needs at least two marks. The earlier
lower bounds $13,12,9$ for shore sizes with two, three, four
marks respectively leave only the distribution two and four.
A nine-set with four marks would need at least twelve old edges.
Equality in $4+2\cdot 12^2/9=\binom92$ would require constant
old degree $8/3$. Thus the other shore has exactly thirteen
vertices and two marks.

On these thirteen vertices at least $22$ old edges are required.
Writing $d_v$ for the old degrees within the shore gives
\[
              \sum_v d_v\ge44,\qquad
              \sum_v d_v^2\le 2\left(\binom{13}{2}-2\right)=152.
\]
The second inequality counts old edges, old two-edge paths
and marks as in Proposition~\ref{prop:girthfive}. The integer
minimum at sum $44$ is $5\cdot16+8\cdot9=152$, attained only
at five fours and eight threes. No two fours can be adjacent,
since the sum of the degrees of the neighbours of each vertex
is at most twelve by girth. Thus the eight degree-three vertices
receive twenty edges from the five. Their neighbourhoods contain at
least $4\binom32+4\binom22=16$ pairs from the five, counted with
multiplicity, but only ten pairs exist and none can repeat.
This proves that $H$ is an atom.

The discrepancy is nonzero by the same cut argument as at
order $27$. No four- or five-set can span $2s-3$ edges since
two triangles on such a set cannot be vertex-disjoint.
A negative seven-set and a closed triangle each use at least
two marks by the old edge bound, and each gives gain two.
Thus a gain of twelve is impossible and $\Delta=1$. In the
restricted optimum a negative seven-set is excluded by the
mark-cut argument of Proposition~\ref{prop:girthfive}.

For the remaining arithmetic let $a(1)=0$, $a(2)=1$ and
\[
 a(s)=\min\{2s-4,\lfloor s\sqrt{s-1}/2\rfloor\}
                      \quad(s\ge3).
\]
These bound old edges for every component under consideration.
Use the enumeration of Section~\ref{sec:lists} with no negative
group and $h=6-2t$ marks still available. For each component
write $e=2s-b/2-L$. Exclude $e=2s-3$ at sizes four and five.
At $h=0$ exclude $(s,b,L)=(2,4,1)$ since that would form a
triangle with the visit. If $e>a(s)$ require at $\lambda=1$
that $e\le a(s)+h$, and at $\lambda=0$ require
\[
 e\le a(i)+a(s-i)+\min(h,2i,\lfloor 2s/3\rfloor)
 \quad\text{for some }1\le i\le s/2.
\]
Indeed the marks in the component form a cut in this last case,
and their number is bounded by the remaining marks, the degree
bound on the smaller class and the path structure of all marks.
The order and budget calculation gives
\[
\begin{array}{c|l}
 t&\text{possibilities}\\\hline
 0&A^3Q,\ A^2B,\ A^2Y^2\\
 1&A^2D,\ A^2F,\ AY^3 x_2\\
 2&QY^4,\ Y^4 x_4\\
 3&\text{none}
\end{array}
\]
Each $Y$ needs two marks for its triangle. Each $A$ needs
at least four marks on its lifted edges. Indeed at least six edges
of $H$ occur on its five private vertices, of which at most five
are old. An internal mark is still an unsubdivided edge in the
projection. Summing $\xi$ along each lifted trail therefore gives
a nonzero cut on the projected $K_5$, of size at least four. The marks
required by different groups are disjoint, and none is on a
closed triangle. All the entries are impossible.
\end{proof}

\begin{theorem}\label{thm:thirty}
Every simple triangle-free $4$-edge-connected quartic graph
of order at most $30$ admits an even-cycle decomposition.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:bound} treats the orders through $28$.
At the two remaining orders apply Proposition~\ref{prop:largesplit}
if there is a split. For an atom of order $30$ use
Proposition~\ref{prop:even30}. An atom of order $29$ satisfies
the hypotheses of Proposition~\ref{prop:edge29} or of
\eqref{eq:bound29}. In the latter case use
Proposition~\ref{prop:square29} or~\ref{prop:hex29}.
\end{proof}

\section{A chromatic condition without an order bound}\label{sec:colours}

We give an independent sufficient condition. Write
$\chi_G$ for the chromatic polynomial. In this section we allow
parallel edges but no loops. A \emph{layer} is a bipartite
subgraph of even degrees, possibly empty. Each layer decomposes
into simple even cycles. At a vertex a layer may have degree
greater than two.

\begin{theorem}\label{thm:chromatic}
Let $G$ have even degrees and a positive even number of edges.
If
\[
                      \chi'_G(1)\not\equiv0\pmod3 ,
\]
its edges can be partitioned into three layers. For a nonbipartite
$G$ the hypothesis is equivalent to $72\nmid\chi_G(4)$.
\end{theorem}

For a more precise test, write $c(S)$ for the number of components
of the graph on all the vertices and edge set $S$. Define
\begin{equation}\label{eq:poly}
         P_G(q)=\sum_{S\subseteq E(G)}(-1)^{|S|}
                           q^{c(S)+c(E(G)\setminus S)} .
\end{equation}
Put $U=\F^2$ with its ordinary dot product. A flow $f:E(G)\to U$
sums to zero at each vertex. A potential $t:V(G)\to U$ has
difference $\partial t(uv)=t(u)+t(v)$.
The consistency argument below is related to the flow
lifting method for cycle double covers \cite[Proposition~14]{Oum}.
Here the edge constraints prescribe a dot product with the
difference of a potential.

\begin{proposition}\label{prop:colour}
For a graph with $n$ vertices and $m$ edges the number of pairs
$(t,f)$ of a potential and a flow satisfying
\begin{equation}\label{eq:flow}
                    f(e)\cdot\partial t(e)=1\quad(e\in E(G))
\end{equation}
is $2^{m-2n}P_G(4)$. In particular $P_G(4)\ge0$.
If all degrees are even, positivity suffices for a partition
into three layers. It is also necessary if the maximum degree
is at most four.
\end{proposition}
\begin{proof}
For fixed $t$ with nonzero differences, consider the sets
\[
 \mathcal L_t=\{S\subseteq E(G):\ {\bf1}_S\partial t=\partial p
                              \text{ for some }p:V(G)\to U\}.
\]
This is a binary vector space with symmetric difference as
addition. The flow equations and \eqref{eq:flow} have a
solution precisely when every $S\in\mathcal L_t$ has even size.
Indeed a dependence of the equations uses a vector $p(v)$
on each vertex equation and a bit $\mathbf{1}_S(e)$ on each edge
equation. The coefficient of $f(uv)$ is zero exactly when
$p(u)+p(v)=\mathbf{1}_S(uv)\partial t(uv)$. The sum on the
right-hand side of this dependence is $|S|$ modulo two.
This proves the assertion by the column-space criterion.

Let $d$ be the dimension of the space of such dependences
$(p,\mathbf{1}_S)$. If consistent, the number of flows is
$2^{2m-(2n+m-d)}$, by rank and nullity. On the other hand
the signed sum of $(-1)^{|S|}$ over these dependences is
$2^d$ if consistent and zero otherwise, by translation by
an odd dependence.

To sum these quantities, expand
\[
 \sum_{p,r:V(G)\to U}
 \ \prod_{uv\in E(G)}
 \left(\mathbf{1}_{p(u)=p(v)}-\mathbf{1}_{r(u)=r(v)}\right).
\]
Choosing the second term on $S$ gives exactly the summand
of \eqref{eq:poly} at $q=4$. Alternatively group terms by
$t=p+r$. Any zero difference of $t$ makes the product zero.
Otherwise a nonzero term has precisely one of $p,r$ changing
on each edge. The set $S$ where $p$ changes is then in
$\mathcal L_t$ with the displayed witness $p$, and its
contribution is $(-1)^{|S|}$. Conversely each dependence
supplies exactly one such term. Multiplication by $2^{m-2n}$
therefore gives the number asserted.

For \eqref{eq:flow} the edge values of $f$ are nonzero. At each
vertex the three multiplicities of nonzero values have equal
parity by the flow condition. If degrees are even they are all
even. Each value $a$ gives a layer since $a\cdot t$ takes
different bits at the ends of every edge of value $a$. Conversely
label three layers by the nonzero vectors of $U$. At degree
at most four at most two layers are present. Prescribe the
corresponding values $a\cdot t(v)$ by the bipartitions of
these layers. Any two distinct nonzero vectors are independent,
so this determines a possible potential at every vertex. The
layer labels give the required flow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chromatic}]
Inclusion-exclusion on monochromatic edges gives
$\chi_G(q)=\sum_S(-1)^{|S|}q^{c(S)}$.
Since $m$ is positive and even we have $P_G(1)=0$ and
$P'_G(1)=2\chi'_G(1)$, interchanging complementary edge sets.
Thus
\[
                   P_G(4)\equiv6\chi'_G(1)\pmod9 .
\]
Apply Proposition~\ref{prop:colour}. For the last assertion
let $N_j$ count partitions of the vertices into $j$ nonempty
independent sets. In the expansion in falling factorials
$\chi_G(q)=\sum_j N_j q(q-1)\cdots(q-j+1)$ only $j\ge3$
occur in the nonbipartite case. The derivative at one of the
$j$th falling factorial is $(-1)^{j-2}(j-2)!$. Hence
$\chi'_G(1)\equiv-N_3-N_4\pmod3$ and
$\chi_G(4)=24(N_3+N_4)$.
\end{proof}

\begin{corollary}\label{cor:signs}
Let $G$ be loopless with even degrees and at least one edge.
If $\chi'_G(1)\not\equiv0\pmod3$, every binary edge weighting
of even total admits an edge partition into balanced simple cycles.
In fact there is a partition into three even-degree subgraphs in
each of which every cycle is balanced.
\end{corollary}
\begin{proof}
Subdivide each edge of weight zero once to obtain $H$. The
number of edges of $H$ is even. For one subdivision of $e=uv$
in a graph $J$, the resulting graph $J'$ satisfies
\[
 \chi_{J'}(q)=(q-2)\chi_J(q)+(q-1)\chi_{J/e}(q).
\]
These terms count colourings with $u,v$ different and equal,
respectively, with a loop giving polynomial zero. Throughout,
$J$ has at least two edges since its positive degrees are even.
Both $\chi_J(1)$ and $\chi_{J/e}(1)$ vanish, so
$\chi'_{J'}(1)=-\chi'_J(1)$. Theorem~\ref{thm:chromatic}
applies to $H$. Both halves of a subdivided edge belong to
the same layer by evenness. Suppressing the new vertices in
each layer gives the assertion, since any cycle in the
suppressed subgraph expands to a cycle whose length modulo
two is its weight.
\end{proof}

Any counterexample to the question must
have $P_G(4)=0$. A further restriction can be obtained by
treating proper colourings in smaller classes.

\begin{corollary}\label{cor:orbits}
Suppose $G$ is connected and nonbipartite with even degrees and
an even number of edges. Consider proper $U$-colourings up to
permutation of the four colours. For a colouring $t$ and
$S\in\mathcal L_t$, cyclically permute the three nonzero
values of $\partial t$ on $S$, keeping the differences off
$S$ fixed. Use these moves to form equivalence classes of
colourings. If a class has size not divisible by three, the
graph has a partition into three layers.
\end{corollary}
\begin{proof}
Every permutation of $U$ is affine, since there are $4\cdot6$
affine permutations. Thus working up to permutation corresponds
to working with differences up to an invertible linear map, using
connectivity. The moves are well-defined as a relation, since any
three-cycle on the nonzero values comes from a linear map $R$.
If $\mathbf{1}_S\partial t=\partial p$, take $t+p+Rp$.

For any nonempty proper $S$, the colourings admitting it in
a fixed class fall into threes. Indeed at least one of the two
restrictions of the differences to $S$ and its complement must
span $U$. Otherwise there are at most two edge values, and a
binary linear form taking value one on both gives a bipartition.
Hold a spanning restriction fixed and rotate the other one.
The three choices are inequivalent since a linear map fixing
the spanning restriction pointwise is the identity. The triples
so obtained partition the eligible colourings. Changing
representative can only reverse the order of the two nontrivial
rotations. Rotating the complement is equivalent to an inverse
rotation on $S$.

Sum $\sum_{S\in\mathcal L_t}(-1)^{|S|}$ over one representative
of each colouring in a class. Modulo three only the empty and full
sets contribute, giving twice the size of the class. If this is
nonzero, some $\mathcal L_t$ contains no odd set by the same
translation argument. Now use \eqref{eq:flow}.
\end{proof}

\subsection*{A test for a given three-colouring}

There is a simple interpretation of \eqref{eq:flow} if one of
the four vertex colours is absent.

\begin{proposition}\label{prop:tricolour}
Suppose all degrees are even. Fix a proper vertex colouring
$t$ using at most three of the four values in $U$. Then a flow
satisfying \eqref{eq:flow} exists for this $t$ if and only if,
for every pair of colours in the palette of three, each connected
component induced by the pair has an even number of edges.
\end{proposition}
\begin{proof}
Translate the missing value to zero. Interchange the two
coordinates of the flow so that its dot product with an edge
difference becomes the determinant of the two vectors.
On an edge with nonzero end colours $i,j$ the two permissible
new flow values are $i,j$, since $i+j$ is the third nonzero
vector. Direct each edge towards the end giving its value.
The flow condition and even degrees require every value to
occur evenly at each vertex. At a vertex of colour $i$, the
count for value $j\ne i$ is exactly the outgoing degree towards
colour $j$. If all these degrees are even, the count for $i$
is even too. Thus we need an orientation of even outdegrees in
each two-colour graph. This is possible precisely under the
stated condition. In each connected component orient arbitrarily
and then reverse paths pairing the vertices of odd outdegree,
using symmetric difference of the paths.
\end{proof}

The sufficient direction extends to any number of vertex colours.
Use the same orientations and group edges by the colour of their
heads. Each group has even degrees and is bipartite, since every
edge in it has exactly one end of the given colour.

\begin{example}\label{ex:petersen}
For the incidence order specified below, the $85$-vertex atom of
\cite[Section~10]{AH} needs three
layers, and admits three of maximum degree two. Thus its
even-cycle decomposition index in the terminology of \cite{DM}
is exactly three.
\end{example}
\begin{proof}
The lower bound for layers follows from \cite[Theorem~10.1 and
the example following it]{AH}. Here is a directly checkable
certificate for the upper bound. Label the ten groups by $i=0$
through $9$ with local vertices $0,\ldots,6$ in each. Use the
internal edges in order
\[
                04,\ 05,\ 06,\ 13,\ 14,\ 15,\ 16,\ 23,\ 24,\ 25,\ 26.
\]
Use fifteen additional vertices $z_0,\ldots,z_{14}$. In group $i$
let $j$ be the preceding index in its five-element block, taking
steps of size one in the first block and two in the second,
cyclically. Attach the successive pairs $03,34,56$ to
$z_i,z_j,z_{10+(i\bmod5)}$, respectively. Order the six new
edges by these pairs and within them as written. This is the
construction of the cited example on the Petersen graph.

Identify $0,1,2,3$ with $00,10,01,11$ in $U$. Give the
additional vertices, in order, the potential
$\mathtt{201010220020000}$. Read the following rows as
the seven local potentials and the seventeen edge values,
internal edges first.
\makeatletter
\newcommand{\colourrows}{0 & 1123030 & 12121211313212313 \\
1 & 3331022 & 21131133131211233 \\
2 & 0003111 & 11313131331322131 \\
3 & 1312022 & 32211331122322333 \\
4 & 0003111 & 11311331331322311 \\
5 & 2332110 & 11312211221333113 \\
6 & 0003222 & 22322332332311322 \\
7 & 0003232 & 32223231212312213 \\
8 & 1331022 & 32222112211311322 \\
9 & 1331022 & 32222112211311322 \\
 }
\makeatother
\begin{center}
\small
\begin{tabular}{rcc}
\hline
$i$ & $t$ & $f$\\ \hline
0 & 1123030 & 12121211313212313 \\
1 & 3331022 & 21131133131211233 \\
2 & 0003111 & 11313131331322131 \\
3 & 1312022 & 32211331122322333 \\
4 & 0003111 & 11311331331322311 \\
5 & 2332110 & 11312211221333113 \\
6 & 0003222 & 22322332332311322 \\
7 & 0003232 & 32223231212312213 \\
8 & 1331022 & 32222112211311322 \\
9 & 1331022 & 32222112211311322 \\
 
\hline
\end{tabular}
\end{center}
The four incident edge values at every vertex are two equal
pairs of distinct colours, and substitution gives
\eqref{eq:flow} on each edge. Thus the three layers have degrees
zero and two. Their cycle lengths, with multiplicity, are
\[
\begin{array}{c|l}
 1&4,4,4,4,4,6,8,28\\
 2&4,4,4,4,4,4,8,8,14\\
 3&4,6,44 .
\end{array}
\]
\end{proof}

\section{An integer test for every signing}\label{sec:cumulant}

The following condition also works without an order bound. We first
give a recurrence using only integers and edge sets. It strengthens
the test modulo three in Corollary~\ref{cor:signs} when only a
partition into balanced simple cycles is sought.

Call a set of edges \emph{even} if it has even degree at every vertex.
Let $E$ be a nonempty even set in a loopless graph, allowing parallel
edges. Choose $e\in E$. For every even $M\subseteq E$ containing
$e$, define $c_e(M)$ recursively by
\begin{equation}\label{eq:recurrence}
       \sum_{\substack{e\in A\subseteq M\\ A\text{ even}}}c_e(A)=1.
\end{equation}
The summand at $A=M$ has coefficient one. The subscript $e$ can
in fact be dropped, as we shall see below.

\begin{theorem}\label{thm:moment}
If $c_e(E)\ne0$, every binary weighting of $E$ of total zero
admits a partition of $E$ into balanced simple cycles.
\end{theorem}
\begin{proof}
Fix a weighting, denoting its sum on $S$ by $h(S)$. We prove
by induction on $|M|$ that if $M$ is even, contains $e$, has
$h(M)=0$ and has no such partition, then $c_e(M)=0$.

Under these hypotheses $M$ contains an even subset of weight one.
Otherwise split $M$ into simple cycles by successively removing
a cycle from the edges remaining. By taking the complement in $M$
if necessary, choose such a subset avoiding $e$. Toggling it by
symmetric difference proves the first equality in
\begin{align*}
0&=\sum_{\substack{e\in S\subseteq M\\ S\text{ even}}}(-1)^{h(S)}\\
 &=\sum_{\substack{e\in A\subseteq M\\ A\text{ even}}}
          c_e(A)\sum_{\substack{A\subseteq S\subseteq M\\ S\text{ even}}}
                          (-1)^{h(S)} .
\end{align*}
The second equality inserts \eqref{eq:recurrence} for $S$.

Consider a proper $A$ in the last sum. If $M\setminus A$ contains
an even subset of weight one, toggling it cancels the inner sum.
Otherwise $M\setminus A$ has weight zero and partitions into
balanced simple cycles. Hence $h(A)=0$ and $A$ itself cannot have
such a partition. By induction $c_e(A)=0$. This leaves just
$c_e(M)(-1)^{h(M)}=c_e(M)$, proving the assertion, including the
base case when there are no proper terms.
\end{proof}

\subsection{Counting colourings of the edges}

For a nonempty even set $M$ let $A_M(q)$ count colourings of $M$
with $q$ labelled colours in which every colour class is even.
Colours may go unused. Use $(q)_j=q(q-1)\cdots(q-j+1)$.

\begin{proposition}\label{prop:coeff}
For every choice of $e\in M$,
\[
 c_e(M)=A'_M(0)=\sum_{\pi}(-1)^{|\pi|-1}(|\pi|-1)! ,
\]
where $\pi$ ranges over partitions into nonempty even sets.
If $G$ has edge set $M$, then
\[
                    c_e(M)\equiv(-1)^{|M|}\chi'_G(1)\pmod3 .
\]
\end{proposition}
\begin{proof}
We have $A_M(q)=\sum_{\pi}(q)_{|\pi|}$, giving the factorial
expression for the derivative. Set $A_\varnothing(q)=1$.
For $q$ a positive integer, distinguish one of $q+1$ colours,
and distinguish the set of edges using the other $q$ colours.
The number of colourings of $M$ with $e$ using one of these $q$
colours is
\[
   \frac{q}{q+1} A_M(q+1)
        =\sum_{\substack{e\in S\subseteq M\\ S\text{ even}}} A_S(q).
\]
Indeed a single colour suffices on $M\setminus S$.
Multiply by $q+1$ and differentiate the polynomial identity at
zero. Since $A_M(1)=1$ and all terms on the right vanish at zero
before differentiation, the derivatives satisfy \eqref{eq:recurrence}.

Label three colours by the nonzero elements of $\F^2$. As every
degree is even, the three multiplicities at a vertex are all even
if and only if the incident labels sum to zero. Thus $A_M(3)$
counts nowhere-zero $\F^2$-flows. Write $m=|M|$ and $n=|V(G)|$.
Allowing zero values, the number of flows supported on $S$ is
$4^{|S|-n+c(S)}$, by choosing flows on the edges off a spanning
forest freely. Inclusion-exclusion gives
\[
        A_M(3)=\sum_{S\subseteq M}(-1)^{m-|S|}4^{|S|-n+c(S)}.
\]
Modulo nine the power is $1+3(|S|-n+c(S))$. The constant term
and the $|S|$ term cancel since $m\ge2$. By the expansion for
$\chi_G$ this leaves $3(-1)^m\chi'_G(1)$ modulo nine.
The left side is $3A'_M(0)$ modulo nine by integrality of the
coefficients and $A_M(0)=0$.
\end{proof}

Write $\kappa(G)$ for this common value $c_e(E(G))$.
It is also a joint cumulant. Assign mutually independent signs
of mean zero to the vertices and take the product of the two
endpoint signs on each edge. The joint moment on a set of edges
is one for an even set and zero otherwise. The moment expression
for the joint cumulant \cite[Eq.~(2.9)]{McCullagh} therefore gives the partition sum of
Proposition~\ref{prop:coeff}. Equivalently, with $x_e^2=0$ in
a commutative algebra over $\mathbb Q$, it is the coefficient of
$\prod_{e\in E(G)} x_e$ in
\[
               \log\left(\sum_{S\text{ even}}\prod_{e\in S}x_e\right).
\]
Indeed a partition into $j$ parts occurs in $j!$ orders in the
$j$th power of the nonconstant terms, with multiplier
$(-1)^{j-1}/j$.

\subsection{An evaluation on wreath graphs}

Let $W_k$ be obtained from a cycle of length $k\ge4$ by replacing
each vertex by two nonadjacent vertices and each edge by all four
edges between its two pairs. This is a simple triangle-free quartic
graph. Deleting at most two vertices leaves either all pairs
represented or a path of full pairs, so the graph is
$3$-vertex-connected. Its natural squares already partition the
edges. Here we consider arbitrary weightings.

\begin{theorem}\label{thm:wreath}
Define $v_0=2,\ v_1=3$ and $v_k=3v_{k-1}-4v_{k-2}$ for $k\ge2$.
Then
\[
      \kappa(W_k)=2^{k-1}\big(2-k-v_k-2^{k-1}-(-1)^k\big)\ne0 .
\]
Consequently every $W_k$ is strong.
\end{theorem}
\begin{proof}
We compute the polynomial of Proposition~\ref{prop:coeff} by
first taking an integer $q\ge5$. Write the colours on one square
as a $2$ by $2$ array. Its input is the ordered pair of sets of
colours of odd multiplicity in the two rows. Its output is the
corresponding pair for the columns. At a pair of vertices the
output of one square must equal the input of the next.

The symmetric difference $D$ of the two sets is preserved and
has size zero, two or four. For fixed $D$ use the first set as
state, since the second is then determined. Let $T_D$ have entry
$(i,j)$ equal to the number of arrays from state $i$ to state $j$.
We require the trace of $T_D^k$, summed over $D$. The initial
pair of vertices and the order within each pair are fixed, so
no division by a symmetry factor occurs.

For $D=\varnothing$ the states are $\varnothing$ and the
$\binom q2$ pairs. The empty-to-empty entry is $q$, corresponding
to a constant array. Between the empty state and any pair the
entry is two, and a pair can only go to itself or to the empty
state, with two choices each. The space of vectors supported
on the pairs and summing to zero has eigenvalue two. On vectors
constant on the pairs the matrix is
\[
                 L=\begin{pmatrix}q&q(q-1)\\2&2\end{pmatrix}.
\]

If $D=\{x,y\}$ the states are $\varnothing,D$ and the pairs
$\{x,z\},\{y,z\}$ for each $z$ outside $D$. Between any two
states of the first class the entry is two. Between classes
it is one. Within the second class the entry is one exactly
for equal $z$, and zero otherwise. Indeed the two rows for an
input of the second class both contain $z$. Putting these
occurrences in the same column gives the first class, and
separating them gives the second. All differences within
two-state blocks give eigenvalue zero. Differences among the
$q-2$ block indicators indexed by $z$ give eigenvalue two.
The remaining matrix is
\[
                 R=\begin{pmatrix}4&2(q-2)\\2&2\end{pmatrix}.
\]

For $|D|=4$ the six states are the pairs in $D$. There is
one array for each output meeting the input in exactly one
colour, and none otherwise. This is the adjacency matrix of
$K_{2,2,2}$, with nonzero eigenvalues $4,-2,-2$.
Writing $A=A_{E(W_k)}$ we obtain the polynomial identity
\begin{align*}
 A(q)={}&\operatorname{tr}(L^k)+\left(\binom q2-1\right)2^k\\
  &+\binom q2\left(\operatorname{tr}(R^k)+(q-3)2^k\right)
       +\binom q4\left(4^k+2(-2)^k\right).
\end{align*}

At zero, $L$ has eigenvalues $0,2$, and the derivative of the
second is $-1$, by differentiating its characteristic equation
$\lambda^2-(q+2)\lambda+2q(2-q)=0$. Thus the derivative of
$\operatorname{tr}(L^k)$ is $-k2^{k-1}$. The matrix $R(0)/2$
has trace three and determinant four, giving
$\operatorname{tr}(R(0)^k)=2^k v_k$. Since the derivatives at
zero of $\binom q2$ and $\binom q4$ are $-1/2$ and $-1/4$,
respectively, this proves the formula.

Every $v_k$ with $k\ge1$ is odd, so for odd $k$ the factor in
parentheses in the theorem is odd. For even $k$ let $d$ be the
exponent of two in $k$. We have
\[
                  v_k\equiv 1\pmod {2^{d+1}} .
\]
Indeed $v_{2j}=v_j^2-2\cdot4^j$ by the trace and determinant.
For $d=1$ square an odd integer, and for $d>1$ square a number
congruent to one modulo $2^d$. The subtracted term is divisible
by $2^{d+1}$. Since $k-1\ge d+1$ for even $k\ge4$, the factor in
parentheses is $-k$ modulo $2^{d+1}$ and is again nonzero.
Apply Theorem~\ref{thm:moment}.
\end{proof}

For instance $\kappa(W_5)=624$ is nonzero but divisible by three.
More generally $v_k\equiv 0\pmod3$ for odd $k$, by the recurrence.
Thus $\kappa(W_k)\equiv 2-k\pmod3$ for odd $k$. All $k\equiv5\pmod6$
give cases where the integer test works and the test modulo three
is silent. Conversely, vanishing of the integer can occur even
in a strong graph under all the hypotheses of the question,
as we show next.

\section{Four incident edges and arbitrary signings}\label{sec:responses}

We first calculate what happens to the integer at a four-edge
cut. We then give a criterion for gluing even when the integer
vanishes. We use the pole construction of \cite{AH} with arbitrary
binary weights, including poles of odd total. These weights require
some changes in the series calculation.

\subsection{The four integers at a vertex}

Let $P$ be a simple quartic graph with a specified vertex $r$.
Index the pairings of its four incident edges by $i=1,2,3$.
In a \emph{smoothing} $P_i$ delete $r$ and join its four
neighbours according to $i$, retaining all old edges. Write
$k=\kappa(P)$, $k_i=\kappa(P_i)$, and
\begin{equation}\label{eq:coeffs}
         a=\tfrac12(k_1+k_2+k_3-k),\qquad b_i=a-k_i .
\end{equation}
For two such graphs $P,\widetilde P$ delete their specified
vertices and connect the former neighbours across by a fixed
bijection, indexing pairings correspondingly. Call the result $J$.

\begin{proposition}\label{prop:splice}
The numbers in \eqref{eq:coeffs} are integers, and
\begin{equation}\label{eq:splice}
       \kappa(J)=a\widetilde a-\sum_{i=1}^3 b_i\widetilde b_i.
\end{equation}
If $b_i\ne0$, for every weighting of $P$ there is a partition
into simple cycles inducing $i$ at $r$ with all cycles missing
$r$ balanced.
\end{proposition}
\begin{proof}
In the count $A_{E(P)}(q)$ use one fixed colour on all four edges at
$r$, or two fixed distinct colours on the two pairs of $i$, in a
fixed order. Denote the respective counts by $L(q),M_i(q)$.
They are integer polynomials. Indeed the still unused colours on
the other blocks of an even-set partition can be selected by
falling factorials at $q-1$ and $q-2$, respectively.
The only patterns are a constant and two equal pairs, so
\begin{align*}
 A_{E(P)}(q)&=qL(q)+q(q-1)\sum_i M_i(q),\\
 A_{E(P_i)}(q)&=qL(q)+q(q-1) M_i(q),\\
 A_{E(J)}(q)&=q L(q)\widetilde L(q)
       +q(q-1)\sum_i M_i(q)\widetilde M_i(q).
\end{align*}
For the second equality use the colour of each new edge on its
corresponding pair. For the last one match colours on the four
joining edges. Comparing linear coefficients gives $a=L(0)$,
$b_i=M_i(0)$ and \eqref{eq:splice}.

In fact
\[
            b_i=\sum_{S}\kappa(P[S])\,\kappa(P[\overline S]),
\]
where here $P[S]$ means the subgraph on an \emph{edge} set $S$.
Take all even $S$ containing the first pair at $r$ and missing
the second. To see the formula, expand the two partition sums.
For a partition realizing the two blocks at $r$ and $j$ further
blocks, putting $t$ further blocks on the first side gives in total
\[
       (-1)^j\sum_{t=0}^j\binom jt t!(j-t)!
                    =(-1)^j(j+1)!=(-2)_j,
\]
which is precisely its weight in $M_i(0)$.
For nonzero $b_i$ take a term with both factors nonzero. In each
part, if necessary, flip a weight at $r$ to make its total even.
Apply Theorem~\ref{thm:moment} in each part. The two cycles at $r$
give the prescribed pairing, and restoring weights there changes
no other cycle.
\end{proof}

\subsection{Coherent choices with a signed interior}

A pole has four ports. Each port is one dangling edge of the
pole, counted in the degree of its end in the pole. These degrees
are four. Let $\tau$ be the total weight in the pole, including
the ports. For each pairing $i$ of its ports let $A_i$ be the
possible weights of the path of the pair containing port $0$,
in partitions into two simple paths for $i$ and balanced simple
cycles. Count both ports of a path in its weight. Paths may meet
each other and may have no internal edge. The second path has
weight $\tau$ plus that of the first. Write $D$ for the set of
pairings which allow such a partition with vertex-disjoint paths.

We use three conditions.
\begin{enumerate}
\item[(S)] There are bits at the four ports such that at each
pairing each of the two paths can simultaneously have weight
equal to the sum of the bits at its own ports.
\item[(U)] For every $i$, either $A_i=\F$ or there is a
$j\in D$ with $j\ne i$.
\item[(F)] Either $D\ne\varnothing$ or some $A_i=\F$.
\end{enumerate}
In particular (U) implies (F). All three properties are invariant
under arbitrary changes in port weights. For (S) make the same
changes in the four bits, whose sum is necessarily $\tau$.
We may normalize to $\tau=0$. Then (S) asks for one choice from
each $A_i$ of combined sum zero. Indeed take the bit at port $0$
to be zero and give each other port the choice for its pairing
with $0$. When all three $A_i$ are nonempty, the condition is
equivalent to hitting every triple of sum zero in some coordinate.
If a set has both bits the choice of combined sum zero is possible.
For three singletons only the complementary triple avoids them all.

Replacing a vertex by a pole satisfying (S) adds its four
chosen bits to the corresponding edge weights for the calculation
before expansion. Put the actual joining-edge weights on the
underlying edges and take zero weights on the pole ports to avoid
double counting. In a cycle partition each visit lifts to one
of the two paths supplied at its pairing. The two visits belong
to different cycles, and hence simplicity is preserved. No total
parity changes. A single vertex with its four ports, called bare,
has (S).

\begin{lemma}\label{lem:signedseries}
Join two poles with (S) by two edges to leave four ports.
If at least one pole has (U), the result has (S) and (F).
If both have (U), the result has (U) as well.
\end{lemma}
\begin{proof}
Put the weights of the joining edges on their incidences, distributing
each weight with the given sum. On either pole change a surviving
port weight if necessary to normalize its total to zero. It suffices
to prove the claims in this normalization.
Let $C$ be the possible bits for the cap, which pairs the joining
ports together. The other two sets $X,Y$ concern the two ways of
passing through. Use subscripts $1,2$ for the two poles and
no subscript for their union. As in \cite[Lemma~2.3]{AH},
concatenating paths gives
\[
 X\supseteq(X_1+X_2)\cup(Y_1+Y_2),\qquad
 Y\supseteq(X_1+Y_2)\cup(Y_1+X_2).
\]
Here sums of sets denote all pairwise sums, with consistent orders
at the two ends of each pair of joining edges.
A common cap bit gives that bit in $C$ with disjoint paths,
closing the two inside paths into a balanced cycle. If one pole
has disjoint through paths, all cap bits of the other pole occur
in $C$. Extend its inside path through both joining edges and
the two disjoint paths. This gives a simple path of the same
weight. Finally disjoint through paths on both sides give disjoint
through paths in the union.

If the caps have a common bit $c$, take coherent choices on
the sides with that bit whenever possible. More explicitly,
if any through set on the sides is full then both $X,Y$ are
full. Otherwise all four through sets are singletons. Their
two sums on the respective sides are forced cap bits $c_1,c_2$.
If these differ, both $X,Y$ are again full. If they agree,
use that common bit for $c$. The displayed sums give choices
in $X,Y$ differing by $c$. Thus (S) holds, and the disjoint
cap gives (F). For disjoint cap sets, they are opposite
singletons. The same calculation makes $X,Y$ full and a pole
with (U) has disjoint through paths. This supplies a cap and
proves (S) and (F) again.

Suppose both poles have (U). The through pairings are covered by
the disjoint cap in the common-bit case and by the full sets
otherwise. If both cap sets are singletons, each pole has
disjoint through paths and so does the union. If one cap set
is full and the other a singleton, the latter side supplies
disjoint through paths, making $C$ full. If both are full use
common bits. This proves (U).
\end{proof}

\subsection{A signed assembly theorem}

Use the splitting at four-edge cuts of Section~\ref{sec:bound}.
When a node splits, replace it in a tree by its two closures,
marking the new edge of the tree by the two contracted vertices
and the bijection of their incidences. Each old link follows
its marked vertex. Thus at a node different links use different
vertices. A complete splitting has simple quartic atoms and
possibly doubled triangles as its nodes.

\begin{theorem}\label{thm:signedassembly}
Let $G$ be simple, triangle-free, $3$-vertex-connected and
quartic. Suppose it has a complete splitting in which every
simple atom has order at most $15$, except possibly one which
is strong. Then $G$ is strong. In particular the exceptional
node can be any simple atom of order $16$, $17$ or $18$.

The same conclusion holds if any number of the small simple
atoms are replaced in the hypothesis by simple atoms of
arbitrary order satisfying, at every marked vertex,
\begin{equation}\label{eq:localintegers}
   \kappa(P)\ne0,\qquad b_i\ne0,\qquad\kappa(P_i)\ne0
                          \quad(i=1,2,3).
\end{equation}
Here $\kappa(P)\ne0$ is required also if there are no marks.
\end{theorem}

The difference from the four-edge result in \cite{AH} is that
the signs here are arbitrary, with just the one total parity
constraint. The connectivity hypothesis controls the doubled
triangles. We spell out the inputs from the earlier certificate.

\begin{lemma}\label{lem:signednode}
Let $P$ be a simple atom of order at most $15$ with root $r$.
For a signing call $v$ repairable if there are partitions in which
exactly the two cycles at $v$ are unbalanced, realizing each of
the three pairings, and for at least two pairings these cycles
can be chosen to meet only at $v$.
\begin{enumerate}
\item For any weighting and any pairing at $r$ there is a cycle
partition realizing it in which all cycles off $r$ are balanced.
\item For every even weighting of $P$, either there is a balanced
partition or some triangle off $r$ consists of repairable vertices.
\item For every even weighting of $P_i$, either there is a balanced
partition or some triangle using neither new edge consists of
repairable vertices in $P_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1) change one bit at $r$ if needed to make the weighting
even, and apply test (a) of \cite[Definition~3.1]{AH}.
For (2) test (b) even gives a clique of order four off $r$ in
the second case. For (3) we use an additional check made in the
same certificate replay. In \texttt{checks/replay.cpp} of \cite{AH}
each signing not already covered at a smoothing is tested by
\texttt{d.clique(R,3,true)}. Here $R$ is obtained from the
prescribed partitions, counting a pairing for the second
condition on repairs only when the two unbalanced cycles intersect
in exactly the given vertex. The last argument omits the two
new edges from the adjacency test. Thus the check requires a
triangle of the stated kind, regardless of the sign sums on
its edges. The column \texttt{shortcut-repairs} of
\texttt{checks/data/coverage.txt} gives six such tests from
order six, eight from order ten and $71$ from order fourteen.
All other orders have none. The mask coverage argument and
the verification of all partitions are the ones in \cite{AH}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:signedassembly}]
There is at least one simple node, since a leaf which is a
doubled triangle would have two bare vertices with parallel
edges between them. For a tree consisting of just one doubled
triangle this is also impossible. Use the possible exceptional
node as centre, and otherwise any simple node. Work towards it.
Each noncentral simple node has root $r$ at the link to its
parent. Delete $r$ to form the pole for that link, after making
the substitutions from its children. We will show that this
pole has (S) and (U). The poles received by a simple node from
its non-bare children will only be required to have (S) and (F).

Here is the step for a simple node. Use the chosen port bits of
the child poles as above to calculate the weights on the small
graph. An edge with two bare ends persists in the original graph.
Consequently a triangle of old edges off $r$ has at least one
vertex expanded by a non-bare pole. The two alternatives involving
repairs in Lemma~\ref{lem:signednode} therefore also give balanced
partitions after expansion. Indeed at an expanded repairable
vertex, if some set $A_i$ is full, realize that pairing in the
repair and reverse the choice of both path weights. This balances
both cycles. Otherwise (F) supplies a disjoint pairing. Choose
a different pairing with the two unbalanced cycles meeting only
there. Join them by the disjoint pairing, giving a single simple
cycle of total weight zero. The sum of the four port bits equals
the sum of the two path weights, so the merge preserves the
combined weight. All other visits lift as before. For an atom
satisfying \eqref{eq:localintegers}, the same three conclusions
of Lemma~\ref{lem:signednode} hold without repairs by
Proposition~\ref{prop:splice} and Theorem~\ref{thm:moment}.

In the pole being formed, normalize the total to zero.
Statement (1) of the lemma supplies both passages at every
pairing with balanced residue. Thus no $A_i$ is empty.
To hit a given triple of sum zero, add four bits with those
pair sums to the edges at $r$. The resulting weighting is even.
Use (2) and the repair argument, then delete $r$ and undo
the added bits. The two paths give the required hit at the
pairing realized. This proves (S).

For (U) take a smoothing at $i$. Give each new edge the sum of
the two effective edge weights it replaces, plus a bit $p$
common to both new edges. Apply (3) and the same repair argument.
Restore the two pairs of ports in place of the new edges.
If the edges were on different cycles, both paths have weight
$p$. If they were on the same cycle, the paths are disjoint
and their pairing differs from $i$. Here any repair is made
before the edges are removed. Equivalently one can first join
the actual ports by edges carrying the extra bit $p$, since
each effective weight includes the appropriate port bits.
Taking both choices of $p$ proves (U).

At a doubled triangle deletion of its root gives exactly the
series join of two poles. Their particular joining ports are
dictated by the bijections on the tree edges. We do not need
any compatibility between these bijections.

To perform this step, call a pairing deficient if neither
alternative in (U) holds for that pairing. We maintain for each
pole supplied in the induction that it has (S), that it has (F)
unless bare, and that at every deficient pairing some vertex
separates its two pairs of ports. That is, every path between
a port of the first pair and one of the second contains that
vertex, including as a possible end in the pole. This holds
for a bare pole, and for a pole from a simple node there is no
deficiency.

The two poles in a series join cannot both be deficient at
their respective caps. Otherwise delete their two separating
vertices. Any surviving end of a joining edge has no path
out to the rest of the graph. Indeed follow a path from such an end to its first exit from
the two poles. After its last joining edge, or from the initial
end if it uses none, it contradicts separation in the pole used
for the exit. Some end survives since otherwise
the joining edges would be parallel. There is at least one
vertex outside the two poles on the side of the parent link.
This contradicts $3$-vertex-connectivity.

The proof of Lemma~\ref{lem:signedseries} for (S) and (F)
only needed (U) at one of the two caps. Furthermore neither
through pairing can be deficient in the result, since either
a disjoint cap is present or both through sets are full.
Deficiency at the new cap requires deficiency at one of
the old caps by the last paragraph of that proof, which also
only uses (U) at the two caps. The same separating vertex still
works, since a path across the join must first reach a joining
port on one side and last leave one on the other. This proves
the induction, including consecutive doubled triangles.

At the centre use strength if available. For a small simple
node we may also mark any vertex temporarily to use
Lemma~\ref{lem:signednode}(2), without deleting that vertex.
Every triangle has an expansion, and the same repair works.
The remaining case uses Theorem~\ref{thm:moment}. Thus every
weighting of even total lifts to a balanced cycle decomposition.
\end{proof}

\subsection{Zero with the required graph hypotheses}

\begin{example}\label{ex:splicezero}
A simple triangle-free $3$-vertex-connected quartic graph can
be strong and have $\kappa=0$.
\end{example}
\begin{proof}
Use $P=K_{5,5}$ minus a perfect matching and $\widetilde P=W_5$.
Choose any vertex in each and form $J$ as in Proposition~\ref{prop:splice}
with any bijection. Both input graphs are simple, triangle-free
and quartic. They are $3$-vertex-connected. For $P$, even after
two deletions one class has at least four remaining vertices,
so any two vertices in the other class have a common neighbour,
and no vertex is isolated.

The resulting graph on $18$ vertices is simple, triangle-free
and quartic since the four joining edges form a matching.
If up to two deleted vertices are on one side, the other side
is connected. Every component on the damaged side has an edge
to it, by restoring the original specified vertex and using
connectivity there. With one deletion on each side both remaining
sides are connected and at least two joining edges survive.

Here are the counts of partitions into $j$ nonempty even sets.
For $W_5$ the first smoothing pairs the two neighbours in each
of the two neighbouring classes together. Permuting the vertices
within a class exchanges the other two smoothings. On $P$
all smoothings are equivalent by permuting matched pairs.
\[
\begin{array}{c|rrrrr|r}
 &1&2&3&4&5&\kappa\\ \hline
 P&1&1023&2250&585&12&256\\
 P_i&1&511&912&203&4&192\\
 W_5&1&1023&2251&600&31&624\\
 (W_5)_1&1&511&941&270&21&256\\
 (W_5)_2,\ (W_5)_3&1&511&897&186&5&288\\
\end{array}
\]
To reproduce the small table put $B(\varnothing)=1$, and for
a nonempty even set $M$ take its first edge $e$ in any fixed
ordering. Use
\[
      B(M)=z\sum_{\substack{e\in S\subseteq M\\ S\text{ even}}}
                                  B(M\setminus S).
\]
Each partition occurs once according to its block at $e$.
The coefficient of $z^j$ gives column $j$. All higher coefficients
vanish. For a short enumeration split the edges into two lists
of equal length. Take every subset of each list, joining two
subsets precisely when their sets of odd-degree vertices agree.
This gives exactly the even sets once each, with parallel edges
distinguished. The calculation is given in \texttt{splice.py}.

For $P$ this gives $(a,b_1,b_2,b_3)=(160,-32,-32,-32)$.
For $W_5$ the corresponding vector is $(104,-152,-184,-184)$. By \eqref{eq:splice} the result
is $160\cdot104-32(152+184+184)=0$.
Nevertheless $P$ supplies (S) for arbitrary weights on the pole
by Proposition~\ref{prop:splice} and the argument for (S) in
Theorem~\ref{thm:signedassembly}. There is no need for a repair,
since $\kappa(P)\ne0$. Expand the specified vertex of $W_5$
by this pole and use strength of $W_5$ at the centre.
\end{proof}

\section{Every even signing through order twenty-eight}\label{sec:all28}

\begin{theorem}\label{thm:all28}
Every simple triangle-free $3$-vertex-connected quartic graph of
order at most $28$ is strong.
\end{theorem}

We use the ordinary theorem at odd orders when the signing is
switching equivalent to the unit weighting. There is no restriction
on the weights in the conclusion, including at four-edge cuts.

\subsection{Four contacts on a five-set}

In a triangle-free input a part $A$ from Section~\ref{sec:lists}
is a subdivision of $K_5$ on the four edges complementary to
a $K_{2,3}$. Each subdivision uses one contact. Indeed the old
interior has at least six edges, so is precisely $K_{2,3}$,
and the projection is simple by Lemma~\ref{lem:projected}.
The four contacts are distinct by Lemma~\ref{lem:whole}
and its proof. In what follows we also use the letter $A$
for such a part without reference to a particular optimum.

\begin{lemma}\label{lem:extra}
A part $A$ with arbitrary weights can be opened at any two
contacts using at most one further contact on the paths.
At odd total there is a specified contact such that, when that
contact is selected, the paths can avoid both unselected contacts.
\end{lemma}
\begin{proof}
Here is a small exhaustive verification. Use edges in the order
\[
 02,\ 03,\ 04,\ 12,\ 13,\ 14,\ 05,\ 15,\ 26,\ 36,\ 27,\ 47,\ 38,\ 48 .
\]
With numbering starting at zero, leave the six bits at indices
$4,5,7,9,11,13$ free, setting the rest to zero on a spanning
tree. Switching preserves every condition, since the parity
of an individual path is not prescribed.

For each selection $56,57,58,67,68,78$ enumerate partitions into
two simple paths between the selected contacts and simple cycles,
ignoring weights. The respective counts are $28,28,28,23,23,23$.
For each of the $64$ assignments retain the entries having zero
weight on each cycle. Among those entries minimize the number
of further contacts on the paths. Every minimum is at most one.
The counts of assignments by the number of selections having
minimum zero are
\[
\begin{array}{c|rrrr}
 &2&3&5&6\\ \hline
\text{even total}&6&0&6&20\\
\text{odd total}&0&8&6&18
\end{array}
\]
For each odd assignment the successful selections include all
three pairs containing some one contact, as checked by trying
the four choices.

For completeness, \texttt{marks.py} builds the lists both by
extending the two paths through unused vertices of the current
path, then covering the first remaining edge by every simple
return path recursively, and by trying all $3^5$ pairing words
on the private vertices. In the latter enumeration pair at the
other two contacts, leaving the selected ones open. Take the
equivalence classes of edges generated by the pairs. Require
two classes with the selected ends and all other classes closed,
with degree at most two in each class. Every partition supplies
such a word by pairing consecutive edges. The two lists agree
as sets of partitions of the indexed edges.
\end{proof}

\begin{proposition}\label{prop:hamcontacts}
Suppose a quartic graph has an edge partition into parts $A$,
meeting only at contacts, and every contact is shared by two
different parts. If every edge of the contact multigraph $N$
belongs to a Hamiltonian cycle, the graph is strong.
\end{proposition}
\begin{proof}
Fix a weighting of even total. If some part is odd, choose a
Hamiltonian cycle using the edge specified by Lemma~\ref{lem:extra}
at one such part. Open all the parts at the two contacts of the
cycle, with the guarantees in that lemma. We form two cycles
through all parts, using one path of each part on each cycle.
Any shared unselected contact used on paths at both ends
requires those paths to go on different cycles. These requirements
form a matching, since each part uses at most one unselected
contact. Satisfy them by assigning the two paths in an appropriate
order at each part. The distinguished odd part is unconstrained,
so choose its order to balance the first cycle. The second is
balanced by subtraction. No cycle repeats a vertex since we
have respected all shared contacts.

Now suppose all parts have even total. If they each decompose
separately we are done. Otherwise one of their projections
is in the unit class by Lemma~\ref{lem:projected}, or directly
by strength outside the unit class on $K_5$ in \cite{AH}.
Use any Hamiltonian cycle and open that exceptional part by
Lemma~\ref{lem:fivepaths}, choosing its common path weight
to balance the first cycle after fixing the openings elsewhere.
All other parts use Lemma~\ref{lem:extra}. The graph of requirements
is a forest since only one vertex can have degree greater than one.
Satisfy it by propagation along each tree. Reordering the two
paths of any part leaves the two totals unchanged.
\end{proof}

\subsection{The sizes used in the signed argument}

Here are additional rows from the loops of Section~\ref{sec:lists}.
In every row require triangle-free old interiors. At the two even
orders allow at most one $T_7$. At the odd orders exclude
$T_7,T_9,T_{11}$. As before $J_j$ has data $(j,2,2,0)$ and
$W$ in the table means $W'$.
\begin{equation}\label{eq:signed}
\begin{array}{cc|l}
m&t&\text{possibilities}\\ \hline
19&0,1&\text{none}\\
19&2&A^2Q,\ AB,\ J_7^2\\
21&0&A^3\\
21&1&\text{none}\\
21&2&A^2Q^2,\ ABQ,\ AC,\ B^2,\ J_7^2Q,\ J_7J_9\\
23&0&A^3Q,\ A^2B,\ AJ_7^2\\
25&0&A^3Q^2,\ A^2BQ,\ A^2C,\ AB^2,\ AJ_7^2Q,\ AJ_7J_9,\ BJ_7^2\\
26&0&AT_7T_9\\
27&0&A^3 Q^3,\ A^3 W,\ A^2 BQ^2,\ A^2 CQ,\ A^2 H,\ A^2 P^2,\ A^2 R^2,\\
 &&AB^2Q,\ ABC,\ AJ_{11}J_7,\ AJ_7^2Q^2,\ AJ_7J_9Q,\ AJ_9^2,\\
 && B^3,\ BJ_7^2Q,\ BJ_7J_9,\ CJ_7^2\\
28&0&A^4,\ AQT_7T_9,\ AT_{11}T_7,\ AT_9^2,\ BT_7T_9
\end{array}
\end{equation}
The budgets after any negative group are at most six, so
the same component limits apply. The rows are reproduced
by \texttt{higher.py} with the filter \texttt{sign}.

\begin{lemma}\label{lem:signrows}
Consider an odd-order row of \eqref{eq:signed} with an optimum
in $\ker\xi$. Suppose every closed triangle is unbalanced.
All edges outside those triangles have a balanced decomposition.
\end{lemma}
\begin{proof}
The number of triangles is even in every nonempty row.
Every square on $F$ is balanced. Apply Lemma~\ref{lem:whole} to
$A,B,C,H$ and to any pair of $J$ groups. In the latter case the
combined total, including the two cross edges, is even by subtraction.

It remains to treat three possibilities at $27$. In $A^3 W$
the old interior of $W'$ has exactly four edges, so all four
visits are on distinct trails. Its boundary has size eight,
and adding a vertex visited twice would reduce this to four.
Thus the part is a subdivision and has even total by subtraction.
Use Lemma~\ref{lem:fourprojected}. The two $R$ groups in
$A^2R^2$ are impossible. All their cross edges join them
directly, leaving boundary at most four on their union.
In $A^2P^2$ the old graph of each $P$ is $K_{2,3}$, and the
two cross ends are in one class, by the simple $K_5$ projection.
Each five-set has boundary eight. If two of its three internal
visits used the same contact, adjoining that contact would
lower the boundary to four, below the minimum of six. Join the two cross ends within each old
interior by a simple path. All remaining cycles within the
lifted internal edges have zero weight. Indeed the internal
graph is bipartite since each visit joins two vertices of
one class, and the restriction to $\ker\xi$ makes these cycles
unit up to switching. The two paths and the cross edges form
a simple cycle even if the two groups share a contact. Its
weight is zero by subtraction.
\end{proof}

\subsection{Proof for atoms}

\begin{lemma}\label{lem:triangle20}
A simple quartic atom of order $20$ in which every triangle
contains an edge of a fixed triangle is strong.
\end{lemma}
\begin{proof}
Otherwise $\Delta\ge2$, so eight units of gain are needed.
Replace any group $T_5$ or $T_7$ by Corollary~\ref{cor:small}.
Any remaining negative group contains at least two of the
three specified vertices, and a closed triangle does too.
If there is a negative group it is the only object contributing
gain. Otherwise there are at most three edge-disjoint triangles,
worth at most six units.
\end{proof}

\begin{proposition}\label{prop:signatom}
Every simple triangle-free quartic atom of order at most $28$
is strong.
\end{proposition}
\begin{proof}
It remains to treat orders $19$ through $28$ by
Theorem~\ref{thm:eighteen} and \cite{AH}.
Assume an obstruction for an even weighting.
Here the only possible negative group is $T_7$ and $t=0$.

At orders through $25$, a $T_7$ gives a replacement by
Lemma~\ref{lem:small} and strength at order $m-7$.
At order $27$ do the same using Lemma~\ref{lem:triangle20},
since any new triangle must contain an added edge.
This disposes of the even orders through $24$, since positive
gain is needed at these orders.

Consider the remaining odd orders. We may take $\xi\ne0$
by Theorem~\ref{thm:thirty}. A deficit of at least three
would need positive gain, so $\Delta=1$. Take the optimum
inside $\ker\xi$. Here $T_9,T_{11}$ have unit weights up to
switching by Lemma~\ref{lem:threegroup}. They therefore admit
replacement by that lemma, with opposite closure of order
at most $18$ and at least eight. Apply the $t=0$ rows
of \eqref{eq:signed} and Lemma~\ref{lem:signrows}.

At orders $26,28$ we may assume there is at most one $T_7$.
Indeed two can be replaced successively by Lemma~\ref{lem:small},
exactly as in Proposition~\ref{prop:even28}, since the second
group retains its six attachments and its three neighbours
still separate it. These replacements preserve total weight,
also for a signed side of even total. The result has order
$12$ or $14$. Apply \eqref{eq:signed}. Any $T_9$ can itself
be replaced by Lemma~\ref{lem:small}. Its three visits are on
three different trails, at three distinct contacts. By
Lemma~\ref{lem:projected} the three pairs are distinct nonedges
of the old interior, as required for the lemma. Thus the rows
with two groups from $T_7,T_9$ reduce to strength at orders
$10$ through $12$. In $AT_{11}T_7$ replace $T_7$. The
eleven-set still has a separating triple and the opposite
side now has seven nonterminals. Use Corollary~\ref{cor:small}.

Only $A^4$ remains. Its contact multigraph is loopless,
quartic and $3$-edge-connected by vertex connectivity of
the atom. Multiplicities agree on opposite pairs, and no
multiplicity is three or more by the cut bound. Thus they
are $2,2,0$ or $2,1,1$ in some order. In both cases every
edge is on a Hamiltonian cycle. Apply
Proposition~\ref{prop:hamcontacts}.
\end{proof}

\subsection{One expanded vertex}

We finish the proof of Theorem~\ref{thm:all28}. Consider a graph
with a split, rooted at a largest atom $J$, of order $m$.
In the tree of four-edge cuts the order of the original graph
is two plus the sum of the node orders less two at each node.
Thus at most one node can have order greater than $15$.
By Theorem~\ref{thm:signedassembly} we need only consider $m\ge19$.
Each expansion of a vertex of $J$ adds at least six vertices
by the minimum shore size of seven in \cite{AH}. Thus $m\le22$
and there is just one expansion, at $r$ say. Every triangle
of $J$ contains $r$. The pole at $r$ has at most ten vertices
and satisfies (S) and (F) by the proof of
Theorem~\ref{thm:signedassembly}. There is at most one deficient
pairing, since at a series join the through pairings cannot
be deficient.

Fix an even weighting of the original graph. Calculate the
effective weighting $h$ of $J$ using (S). When discussing path
weights relative to the chosen bits, put these same bits on
the four ports and keep $h$ on the outside edges. They cancel
on expansion. In this convention both paths can have weight
zero at each pairing, the pole total is even, and a full
$A_i$ allows two paths of weight one at $i$.

\begin{lemma}\label{lem:weakport}
If two edge-disjoint triangles through $r$ induce pairing $i$,
then $i$ is not deficient.
\end{lemma}
\begin{proof}
Otherwise some vertex $w$ of the pole separates the two
port pairs as in the assembly proof. If there are vertices
of the pole other than $w$, every component of the pole
minus $w$ must have a surviving port, by connectivity of the
original graph minus $w$. If both pairs have surviving ports,
there are at least two such components. The sum of their
boundaries in the original graph is at most eight, so there
must be just two, with boundary four each. A singleton cannot
occur, since it can use at most two ports and only one edge
to $w$. Hence each component has at least seven vertices by
the bound for split shores, impossible. Thus one pair has
both ends at $w$. Its other two ends outside the pole are
adjacent by the triangle, a contradiction.
\end{proof}

A central decomposition lifts directly. So does one with
just two unbalanced cycles meeting only at $r$, with pairing
$i$ there, provided $i$ is not deficient. Either use two
weight-one paths at $i$, or merge the cycles with disjoint
paths of another pairing. In particular this applies when
the cycles are the two triangles of Lemma~\ref{lem:weakport}.

Suppose now that the desired partition does not exist.
A $T_7$ in the rank calculation for $J$ can be replaced by
Corollary~\ref{cor:small}, and so can a group $T_5$ at
orders through $20$. At $21,22$ the only difficulty for
$T_5$ is the even-total exception of Lemma~\ref{lem:small}.
The group contains $r$ since its old graph contains a triangle.
Its projection is $K_5$ and the three visits are separate
single subdivisions. If the side decomposes we have an
available triangle since the exception already supplies every
even triple and both cap bits for each pair. Otherwise expand
$r$ on this side. On the projected $K_5$ the weighting must
be unit up to switching. At any prescribed pairing at $r$,
two triangles meeting only there and the complementary
square exhibit the repair. Restore the subdivisions, then
use (F) at $r$ as in the assembly proof. This supplies the
needed decomposition of the expanded side. All the paths
for the other uses of the triangle still lift by (S).
Consequently the replacement again suffices, using strength
at order $m-5$. We can therefore exclude all $T_5,T_7$.

The remaining negative groups and closed triangles can give
at most four units of gain since all must use $r$.
This excludes a positive deficit at even $m$ and a deficit
of three or more at odd $m$. Thus $m=19$ or $21$ and
$\Delta=1$. If $\xi\ne0$, take an optimum in $\ker\xi$.
If $\xi=0$, choose $i$ to be the deficient pairing if one
exists and any pairing otherwise. If $d_{r,i}(w_I)=1$ for
some maximum $I$, the repair in Section~\ref{sec:account}
would use a pairing different from $i$ and would lift.
Thus $d_{r,i}$ vanishes on all $w_I$. Take a proper optimum
inside its kernel by the quotient argument. This too is an
optimum inside $\ker\xi$.

Here $t\le2$ and each closed triangle is unbalanced. If $t>0$,
the old interiors are triangle-free since $r\in F$. Every
$T_9,T_{11}$ can be replaced by Lemma~\ref{lem:threegroup},
since at most one triangle of the side can use $r$ as a
terminal. The opposite orders are between eight and twelve.
Apply \eqref{eq:signed}. The only possible case is $t=2$.
Use Lemma~\ref{lem:signrows} off the two triangles and
Lemma~\ref{lem:weakport} to complete the expansion.

It remains to check $t=0$, since now the old interior containing
$r$ need not be triangle-free. The budget is $-2$ or zero
and the only possible gain is at most $17/10$. This leaves
$m=21$. Every group of type $T_9$ avoiding $r$ in its old
interior admits replacement as above. A $T_9$ containing $r$
precludes a negative group, so the remaining cost is zero.
Then the remaining order $21/2$ would require another $T_9$.
Indeed the only zero-cost types are $A,T_9$ by the zero-cost
calculation in Section~\ref{sec:account}. The other three-visit
groups with $b=0$ have cost at least two, after the exclusions
of $T_5,T_7$.

The zero-budget variation of Section~\ref{sec:account} now
leaves only $A$ groups and at most one pair $J_5,J_7$.
To check its triangle hypothesis in this use, the argument
only needs that there is at most one negative group and
that in its presence every other old interior is triangle-free.
Both follow since any triangle contains $r$. Without a negative
group the zero-cost check there already allows a triangle
in an old interior. Apply Lemma~\ref{lem:whole}, using even
combined total on the possible pair by subtraction. This
completes the proof of Theorem~\ref{thm:all28}.\hfill$\square$

\section{Three colours on a family of quartic atoms}\label{sec:cubic}

The preceding example extends to every choice of the incidence
order and every simple $3$-edge-connected cubic graph in place of
the Petersen graph. The argument uses only seven local routings.
We prove a more general statement about the information they
provide. Here a \emph{three-colour decomposition} means that the
cycles in the edge partition can be coloured with three colours
so that cycles of the same colour have no common vertex. The
even-cycle decomposition index of \cite{DM} is the least number
of colours that suffice.

Let $M$ be a simple $3$-edge-connected cubic graph. Replace each
vertex $v$ by a graph with three terminals of degree two, one per
incident edge of $M$. Identify the two copies of the terminal for
each $e\in E(M)$ to a single vertex $z_e$. Make no other
identifications. Assume no edge joins terminals in a piece.
Give the edges binary weights. At each $v$ distinguish one of
its three incidences. We require the following local routings,
each a partition of the edges of its piece. In a routing,
paths and cycles are simple, cycles are balanced and members
of the same colour are vertex-disjoint.
\begin{enumerate}
\item Use three paths in distinct colours, one between each pair
of terminals, each avoiding the third terminal. The path opposite
the distinguished incidence has weight zero. The other two have
weights zero and one in either order, at our choice. Allow extra
cycles in any of the three colours.
\item For any choice of one inactive terminal, use two paths in
distinct colours between the other two terminals. Specify weights
zero and one for them in either order. Allow extra cycles in any
of the three colours. The inactive terminal is internal to one
path or is on a cycle. If distinguished it is to be on the path
of weight one. Otherwise we can require either path colour at
that terminal.
\end{enumerate}
All choices apply up to permutation of the three colours.

\begin{theorem}\label{thm:cubic}
Under these local hypotheses the resulting graph has a three-colour
decomposition into balanced simple cycles.
\end{theorem}

\begin{corollary}\label{cor:cubic}
Use the seven-vertex groups of Example~\ref{ex:petersen} with unit
weights, assigning their three attachment pairs in any order to
the three incidences at each vertex of $M$. The resulting simple
triangle-free quartic atom has even-cycle decomposition index at
most three. If $M$ has no proper three-edge-colouring the index
equals three.
\end{corollary}
\begin{proof}[Proof of the corollary]
Write $7,8,9$ for the terminals attached to $03,34,56$,
respectively, in the labelling of Example~\ref{ex:petersen}.
Distinguish $7$. The following words, one digit per vertex, give
the routings. The first two rows give weights $0,0,1$ and
$0,1,0$ opposite $7,8,9$ respectively. In the other rows the
first colour uses an even path and the second an odd one.
A repeated initial digit at the end denotes a cycle.
\[
\begin{array}{cc|lll}
\text{inactive}&\text{its colour}&1&2&3\\ \hline
 -&-&84269&7314059&70615238\\
 -&-&832405169&706259&73148\\
 7&2&832405169&9526073148&\\
 8&1&738405169&706259&13241\\
 8&2&731504269&7061483259&\\
 9&1&731695248&706238&04150\\
 9&2&732615048&7069524138&
\end{array}
\]
In each row consecutive digits give the eleven internal edges
and the six attachments exactly once, and each column contains
only one path or cycle. Thus Theorem~\ref{thm:cubic} applies.

The atom and triangle assertions follow by the same cut check
as in \cite[Section~10]{AH}, which uses only $3$-edge-connectivity
of $M$. To recall the lower bound, in a two-colour decomposition
select an edge $e$ of $M$ when both colours occur at one incidence.
They then occur at both, by even degrees at $z_e$. At every
vertex of $M$ the selected degree is even. It cannot be zero,
since both colours restricted to this piece would consist of
whole cycles and its size is odd. The selected edges form a
$2$-factor. Take the pieces on one of its cycles. Each colour
restricted to their union has even degrees also at the connectors,
so the union has even size. Each piece has odd size, and hence
the cycle is even. Alternating on these cycles and using a third
colour on the remaining matching gives the asserted implication.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:cubic}}
We choose at each active $z_e$ two colours and one bit for each
colour. Both ends of $e$ will use these data. A path of a given
colour between two active terminals must have weight equal to
the sum of their bits for this colour. At an inactive $z_e$ we
only need the two pieces to use different colours there.
These conditions suffice. In each colour the degrees will be
zero or two. The weights of the paths in a resulting cycle
sum to zero since the endpoint bits occur in pairs, and local
cycles are already balanced.

\subsubsection*{Choosing the active edges}
Take a perfect matching $J$ of $M$ meeting every three-edge cut
exactly once. Indeed the constant vector $1/3$ has incident sum
one at each vertex and sum at least one on each odd cut.
By Edmonds' matching polytope theorem \cite{Edmonds} it is a
convex combination of perfect matchings. Each matching with
positive coefficient must meet every three-edge cut once, since
its shores have odd size and the average intersection is one.

Write $F=M-J$. Contract its cycles to obtain a multigraph $H$
with edge set $J$, keeping loops. Every nontrivial partition
of $V(H)$ has at least four edges across it, since no three-edge
cut of $M$ is contained in $J$. There are two edge-disjoint
spanning trees of $H$ by the tree-packing theorem
\cite{NW,Tutte}. Indeed a partition into $k\ge2$ classes has
at least $2k$ crossing edges. If there is just one vertex take
two empty trees.

In each tree take the unique subset with odd degrees at exactly
the odd-degree vertices of $H$. This is possible by eliminating
leaves, since there are an even number of prescribed odd vertices.
Call the two resulting disjoint forests $A,B$.
Activate all edges of $F$ and those of $A\cup B$. Call an edge
\emph{plain} when neither end distinguishes it. We make one
additional set of activations. For any cycle of $F$ consisting
entirely of plain edges, activate all edges of $J$ with both
ends on that cycle. These extra edges are loops of $H$. Denote
the set of active matching edges by $Y$.

\subsubsection*{Prescribing colours and bit sums}
Use colours $a,b,c$. Each edge in $Y$ uses $a,b$. Each edge of
$F$ uses $c$ and one of $a,b$. Change this other colour around
each cycle of $F$ just at the vertices incident with $Y$. There
is an even number of changes since $Y$ has even degrees in $H$.
We retain the freedom to exchange $a,b$ everywhere on any one
cycle of $F$. At a vertex with three active incidences the
three colour pairs are distinct and any two have a unique common
colour. At a vertex with two active incidences both have the
same colour pair.

Prescribe a bit $p_e$ on each active edge, the sum of its two
colour bits. On $Y$ use the indicator of $A$. Choose the bits
on $F$ so that
\begin{equation}\label{eq:psums}
           \sum_{e\text{ active at }v}p_e=1\qquad(v\in V(M)).
\end{equation}
On each cycle of $F$ the required sums of the two incident
cycle bits add to zero, since the number of incidences with $A$
has the parity of the length of the cycle by the definition of
$A$. Thus the equations are consistent by propagation around
each cycle.

Let $x_e$ be the bit for $c$ on $F$ and the bit for $a$ on
$Y$. The other bit is $x_e+p_e$. The sum of the requested path
weights at a vertex is one by \eqref{eq:psums}. We now give the
remaining conditions on these bits.
\subsubsection*{The local equations}
At a vertex with three active edges let $e,f$ be the two
nondistinguished incidences. Equate their bits for their common
colour. This makes the requested path opposite the distinguished
incidence have weight zero, as required in routing (1). Write
the equation as
\[
                  x_e+x_f=r_v .
\]
If $e,f$ are both in $F$, then $r_v=0$. If $e\in F$, $f\in Y$,
then $r_v$ is $p_e$ or $p_e+p_f$ according as the other colour
of $e$ is $a$ or $b$. Exchanging $a,b$ on its cycle of $F$
therefore changes $r_v$ by $p_f$.

At a vertex with two active edges $e,f\in F$ the path in colour
$c$ is to have weight $d_v=x_e+x_f$. The other path has the
opposite weight. Routing (2) suffices. If at least one end
of the inactive edge does not distinguish it, that end can use
a colour different from the other end's at this terminal.
For each inactive edge $vw$ distinguished by both ends we impose
\begin{equation}\label{eq:inactive}
                           d_v+d_w=1 .
\end{equation}
This makes just one end use $c$ at the inactive terminal. We may
also prescribe $d_v=d_w=0$ in place of \eqref{eq:inactive} if the
two ends have different other colours.

\subsubsection*{Dependencies among the equations}
First impose \eqref{eq:inactive} at all edges where it is called
for. Each equation on the $x_e$ uses the two nondistinguished
incidences at one vertex, or at both ends of an inactive edge.
Call these vertices involved. The rows have disjoint vertex
sets. A sum of rows has zero left side precisely when the
incidences used in the sum occur in pairs at the ends of edges.
Thus they form a union of cycles of active plain edges, with
both ends of each involved inactive edge included together.
Plain cycles are vertex-disjoint since the plain degree is
at most two.

More explicitly, start with all cycles of active plain edges.
Retain only cycles all of whose vertices are involved and
repeatedly discard a cycle if one of the two-vertex rows
meets it but its other end lies off the retained cycles.
Form a graph $D$ on the surviving cycles by joining the cycles
containing the two ends of each such retained two-vertex row,
allowing loops. The dependencies are the unions of components of
$D$. By binary linear algebra it is therefore enough to make the
right sides sum to zero on each component. The variables occurring
on each of its cycles occur only in the rows of that component.

\subsubsection*{Cycles using matching edges}
For any surviving cycle $C$ with $J_C=E(C)\cap J$ nonempty,
$J_C$ is an even subgraph of $H$ by contraction. It contains no
extra activation. In fact an endpoint of an extra activation
already lies on a plain cycle of $F$, which is the only possible
plain cycle through that vertex. Thus $J_C\subseteq A\cup B$
and $J_C\cap A\ne\varnothing$ since $B$ is a forest.

The changes in the sum of right sides contributed by the
three-active-edge vertices on $C$, as we exchange colours on
cycles of $F$, have coefficient vector
\[
                       \partial_H(J_C\cap A)
\]
where $\partial_H$ records degrees modulo two. Indeed the
changes occur at the ends of matching edges on $C$ with $p_f=1$.
The two-vertex rows keep their right sides. These vectors are
independent for the different $C$. They are the boundaries of
nonempty pairwise disjoint edge sets of the forest $A$, in
which no nonempty edge set has zero boundary. Hence one may
prescribe the change separately for each such cycle. In each
component of $D$ containing one or more of these cycles use
one of them to cancel the total right side. These choices need
no exchanges on plain cycles of $F$.

\subsubsection*{Components consisting of cycles of the factor}
It remains to consider a component of $D$ consisting of plain
cycles of $F$ only. All its single-vertex right sides are zero.
It has no loop, since every matching edge internal to one of
these cycles was activated. If the number of its edges is even,
the equations are consistent. If it is odd, delete one edge
$vw$ of this component so that every remaining component has
an even number of edges. Take a nonbridge if possible, and a
leaf edge if the component is a tree. Its ends correspond to
two different cycles of $F$. Exchange $a,b$ on one of them if
needed so that the other colours at $v,w$ differ. Replace
\eqref{eq:inactive} for $vw$ by $d_v=d_w=0$. The dependencies
are now given by the new components, since the two ends have
individual equations. No discarded cycle returns. Indeed, adding
all old survivors to any new collection closed under the links
gives a collection closed under the old links, since both ends of
every removed link were old survivors. The new components have
right sides summing to zero. These
changes are independent across the remaining components.

We have made the equations consistent. Using a solution to
choose the local routings and joining paths of the same colour
as above proves the theorem.
\hfill$\square$

\section{Deleting a cycle to leave a bipartite graph}\label{sec:outside}

Here is another sufficient condition with no bound on the order.
It uses neither the catalogue nor the rank estimate.

\begin{theorem}\label{thm:outside}
Let $G$ be a finite simple triangle-free $3$-vertex-connected quartic graph.
If deleting the vertices of some induced cycle $C$ leaves a connected
bipartite graph, then $G$ has an edge partition into two bipartite
even-degree subgraphs.
\end{theorem}

We prove this along with a signed variant. Write $U=G-V(C)$.
It is nonempty since $C$ is induced. At each vertex of $C$ call
its two edges to $U$ its spokes. A leaf of $U$ has exactly three
neighbours on $C$.

\begin{theorem}\label{thm:signedoutside}
Let $G$ be a finite simple triangle-free $3$-vertex-connected
quartic graph with a binary edge weighting of even total. Suppose
that deleting an induced cycle $C$ leaves a connected balanced
graph $U$. If the edges cannot be partitioned into two balanced
even-degree subgraphs, then $U$ contains a cycle and has at least
two disjoint pairs of leaves, the two leaves in each pair having
the same three neighbours on $C$.
\end{theorem}

In particular the signed conclusion of decomposability holds if
$G$ has no two vertex-disjoint copies of $K_{2,3}$. And if $U$ is
a tree, \emph{every} weighting of even total admits such a partition.

\begin{lemma}\label{lem:parts}
If two disjoint nonempty vertex sets partition a quartic graph
and induce connected balanced graphs for a binary weighting of
even total, there is an edge partition into two even-degree
subgraphs in each of which every cycle is balanced.
\end{lemma}
\begin{proof}
Switch so the two interiors have weight zero, which is possible
by using spanning trees. The set of cross edges of weight one
has even size. Add internal edges on each side to this set to
make every degree even, using paths in a spanning tree to pair
the odd vertices. The other edges also have even degrees.
Cycles in the first part cross the cut evenly, and in the
second part all weights are zero.
\end{proof}

Work under the hypotheses of Theorem~\ref{thm:signedoutside}.
The unit weighting in Theorem~\ref{thm:outside} satisfies these
hypotheses as well. Assume throughout that the desired partition
does not exist. If $C$ is balanced, Lemma~\ref{lem:parts} applies
directly to $C,U$. Thus $C$ has weight one. Switch to make all
edges of $U$ have weight zero. If the two spokes at a position of
$C$ have equal weight, move that vertex to $U$. This leaves a path
and a connected balanced graph, again giving the partition by
Lemma~\ref{lem:parts}. Thus the two weights at each position are
opposite. Since the total is even, $C$ has odd length. Switch on
$C$ to give every cycle edge weight one. This is possible along a
spanning path, with the last edge correct by parity.

Number the positions of $C$ cyclically. At position $i$ denote
the ends of its spokes in $U$ by $a_i,b_i$ in the order of
weights zero and one. In the unit-weight case these two vertices
are in opposite bipartition classes of $U$, since the switching
on $U$ amounts to switching on one whole class.

We use layers $0,1$. To certify balance, give each vertex two
bits, one for each layer. For each edge the bits at its ends
in its own layer must sum to its weight. A layer may have
degree four at a vertex. On a connected part of $U$ we may
use a constant pair of bits. If the edges leaving this part
have an even number in each layer, its interior can always be
filled. Use the same spanning-tree argument as in the lemma
and assign the remaining edges to the other layer.

\begin{lemma}\label{lem:singlebond}
Partition $U$ into two nonempty connected parts $A,B$. Call
a position $i$ split if $a_i,b_i$ are in different parts.
Suppose there is at least one split position. Under the assumed
failure, the following hold.
\begin{enumerate}
\item Every gap between successive split positions has odd
length, measured in edges of $C$. In particular, the number of
edges of $U$ between $A$ and $B$ is odd.
\item If no position has both spokes going to $A$, the spokes
going to $A$ all have the same weight. More generally, the
weights of the spokes into $A$ at consecutive split positions
sum modulo two to the number of intervening positions with
both spokes going to $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use bits $(0,1)$ on $A$ and $(0,0)$ on $B$. All edges between
the parts go to layer zero. We seek a layer and bits for each
cycle edge and its ends, and consistent layers for the spokes,
with both layer degrees even at each position.

At a nonsplit position require the two incident cycle edges to
have different layers and the two spokes to have different
layers. If $p_0,p_1$ are the bits there, the condition is
\[
             p_0+p_1=1+\mathbf1_{\{a_i,b_i\}\subseteq A}.
\]
Either value of $p_0$ works, by choosing the appropriate spoke
for layer zero. At a split position $i$ the layer-one bit is
fixed to $t_i=\mathbf1_{a_i\in A}$, and the layer-zero bit $z_i$
is free. If the adjacent cycle layers are different, put the
spoke of weight $z_i$ in layer zero and the other in layer one.
If the adjacent layers agree, put both spokes in layer one.
Thus there is no constraint between the two adjacent layer
choices at a split position.

On a gap from $i$ to $j$ of length $d$, layers alternate. The
two end layers agree for odd $d$ and differ for even $d$. Their
endpoint bits must sum to
\[
                1+\sum_{k}\mathbf1_{\{a_k,b_k\}\subseteq A},
\]
where $k$ ranges over the $d-1$ interior positions of the gap.
Indeed each edge contributes one and each interior position
contributes the preceding bit sum. This equation also suffices
by propagating from the first bit.

If any gap is even, use end layers one then zero on each even
gap and zero then zero on each odd gap. Each even gap fixes
the free bit at its end. Each run of odd gaps then propagates
those bits up to the next even gap. If all gaps are odd and (2) fails, some gap from $i$ to $j$
has $t_i+t_j$ equal to one plus the parity of its interior
positions with both spokes going to $A$. Use layer one at both
ends of that gap, and layer zero at the ends of every other gap.
The layer-one equation holds and the remaining equations form
a path.

In either construction the total weight of the graph is zero.
Summing the bit equations over the edges outside the interiors
of $A,B$ shows that the number of layer-one edges leaving $A$
is even. The contributions at cycle positions cancel by the
degree conditions. The layer-one count leaving $B$ is then even
too, and each cut has even size. Fill the interiors to conclude.
Consequently in case of failure all gaps are odd, so there are
oddly many split positions. Counting the boundary of $A$ in
$G$ gives the asserted odd cut in $U$. The second assertion
follows as well.
\end{proof}

\begin{lemma}\label{lem:branches}
Under the same failure assumption, no vertex $v$ in $U$ is
adjacent to one or more leaves of $U$ and to just one further
neighbour in $U$.
\end{lemma}
\begin{proof}
Take $A$ to be $v$ and its $k$ leaf neighbours and $B$ to be
the rest. The latter is connected. By Lemma~\ref{lem:singlebond}
applied to a singleton leaf, all three spokes at any one leaf
have the same weight and occur at odd successive distances on
$C$. There are $2k+3$ spokes into $A$, so some position is split.
Should both spokes of a position enter $A$, they must end at
two distinct leaves. A leaf and $v$ would give a triangle.
Call such a position double. Its two leaves have opposite
spoke weights. Since $k\le3$, all double positions, if any,
share one leaf. There are thus at most three of them, and by
summing Lemma~\ref{lem:singlebond}(2) around the split positions
there are evenly many.

Suppose there are two double positions $h,j$. If they involve
the same two leaves, each leaf has one remaining position.
Both remaining positions must be on the even arc from $h$ to
$j$, since each triple has odd successive gaps. Hence the
spokes to the two leaves at those remaining positions have
the same weight by Lemma~\ref{lem:singlebond}(2), impossible.

Otherwise there are three leaves. The common leaf of $h,j$
has one split position $s$ and has weight opposite to both
other leaves. There are four more split positions, two for
each of these other leaves. The positions $h,j$ must be in the
two gaps immediately before and after $s$ in the split list,
since only at these gaps does the split weight change.
Read the list cyclically, with $h,j$ named in the order
\[
                      s,h,x_1,x_2,x_3,x_4,j .
\]
The distances from $s$ to $h$ and from $j$ to $s$ are odd by
the common leaf. Hence the distances from $h$ to $x_1$ and
from $x_4$ to $j$ are even by the split gaps, and consecutive
$x$'s are at odd distances. The other leaf at $h$ must take
$x_2,x_3$, the only pair in order giving odd successive distances
with $h$. By reversal the other leaf at $j$ requires the same
two positions, a contradiction.

There are consequently $m=2k+3$ split positions and no doubles.
All spokes into $A$ have the same weight by
Lemma~\ref{lem:singlebond}(2). Switch on all of $U$ if needed
to make it zero. Choose one leaf $w$. In the circular list of
$m$ split positions the three belonging to $w$ are at odd
successive distances, by oddness of all the underlying gaps.
Up to rotation and reversal the index sets are $012$ for $m=5$,
$012,014$ for $m=7$, and $012,014,036$ for $m=9$, with indexing
from zero. These lists correspond to partitions of $m$ into
three positive odd parts.

Use constant bit pairs $(0,0)$ on $B$, $(0,1)$ on $A-\{w\}$
and $(1,1)$ at $w$. Put the edge between $v$ and $B$ in layer
zero, and $vw$ in layer one. Each gap acts as a single unit
edge between its ends by the propagation calculation, since
every interior position has both its spokes in $B$.

Read the first $m$ digits of each of the following strings
from left to right, closing up cyclically after digit $m$. The first column after the index set gives the incoming
gap layer at each position. The outgoing layer is the next digit
cyclically. The next two columns give the layers of the spokes
of weights zero and one, and the last two give the vertex bits.
\[
\begin{array}{c|ccccc}
 &\text{in}&a&b&p_0&p_1\\ \hline
012&001100000&100011111&110111111&011010101&110111111\\
014&000011000&101100111&101001111&010110101&101101111\\
036&000110110&110001001&111010011&010101101&111011011
\end{array}
\]
For each permitted length the four incident layers sum to zero at every
position, each spoke satisfies its bit equation and the bits
for each gap in its layer differ at its ends. The layer-one
count on the three spokes to $w$ is odd as needed for $vw$.
The boundary counts at $A-\{w\}$ and $B$ are even in each
layer, either by direct count on the reduced list or by the
same bit sum as in Lemma~\ref{lem:singlebond}. Restoring the
gaps adds one layer-one spoke at each of an even number of
interior positions in $B$'s boundary per gap. Filling the
three parts proves the lemma.
\end{proof}
\begin{proof}[Proof of Theorems~\ref{thm:outside} and \ref{thm:signedoutside}]
Assume failure. There cannot be a tree with at least two
vertices attached to the rest of $U$ by a single edge. Root the
tree at the attachment and take a deepest vertex with children.
It is excluded by Lemma~\ref{lem:branches}. Also $U$ itself
cannot be a tree. If it has diameter at least three, take the
neighbour of an end of a longest path. Every neighbour except
the next vertex on the path is a leaf. A singleton is impossible by simplicity. In a star
with a centre and at least one leaf no spoke can reach the
centre, since the other spoke would reach a neighbour of the
centre. Thus there are four leaves and twelve spokes, giving
an even cycle of length six, impossible.

Take a $2$-connected block $W$ of $U$ containing a cycle so that
at most one of its vertices, say $z$, leads to other cyclic
blocks. This is possible by taking a leaf block in the minimal
subtree of the block-cut tree containing all cyclic blocks.
If there is just one cyclic block, do not designate a $z$.
Every component outside $W$ attaches to just one vertex of
$W$, since otherwise the block could be enlarged. Away from
$z$ all attachments are single leaves by the preceding paragraph.
Project each vertex of $U$ to $W$, using the vertex of attachment
outside $W$ and the identity inside.

Call a vertex of $W$ exposed if a spoke end projects to it.
There are at least two exposed vertices outside $\{z\}$.
Otherwise deleting $z$ if present and at most one further
vertex would separate the remaining block vertices from $C$,
since $W$ has order at least four. If a position has distinct projections $p,q$, order the vertices
of $W$ from $p$ to $q$ so that every nonempty prefix and suffix
is connected. Start with a path from $p$ to $q$. Each component
outside the current list has at least two distinct neighbours
in the list by $2$-connectivity. Join two such neighbours by
a path with interior in the component and insert the interior
in order just after the earlier neighbour. This preserves the
required property until the list is complete.

For every proper nonempty prefix take the union of its fibres.
Both parts of the resulting cut of $U$ are connected, and
the position above is split. The cut is odd by
Lemma~\ref{lem:singlebond}. Its edges are exactly the edges of
$W$ crossing the prefix. Thus $p,q$ are precisely the odd-degree
vertices of $W$, by comparing consecutive cut sizes modulo two.
In particular the same unordered pair occurs for every position
with distinct projections.

Consider now an exposed vertex $v\ne z$ for which some position
has both projections equal to $v$. The two spokes must go to
distinct leaves at $v$, by simplicity and the triangle condition.
Hence $v$ has degree two in $W$. It cannot occur at a position
with distinct projections by the previous paragraph. Its two
leaves therefore have the same three neighbours on $C$, as
required for a pair in Theorem~\ref{thm:signedoutside}.

If no such $v$ exists, the two or more exposed vertices away from
$z$ must be precisely $p,q$. Both have degree three in $W$. Each
gets either a single spoke or three spokes via a single leaf,
and their counts agree since their positions are paired.
Without $z$ this gives at most three positions on $C$. With $z$,
the single-spoke case is impossible, since deleting $z$ and
that one position of $C$ disconnects the graph. Thus we again
obtain a pair of leaves with three common neighbours on $C$.

Each end block chosen in the block-cut tree therefore supplies
at least one pair. If there are two or more cyclic blocks, two
different end blocks give disjoint pairs since they arise away
from the attachments to other cyclic blocks. With a single cyclic
block there is no $z$. All positions then break up into triples
from pairs at individual vertices of degree two, and possibly
one further set from $p,q$ of size one or three. In the latter
size-three case these also give a pair of leaves. As $|C|\ge5$,
there are at least two pairs. The pairs also have disjoint sets
of positions, since there are only two spokes per position.
This proves Theorem~\ref{thm:signedoutside}.

In the unit-weight case two leaves at the same vertex cannot
form a pair, since they have the same bipartition colour. So we
are in the case of $p,q$ and a distinct $z$. The latter has
even degree in $W$ and an edge leaving $W$ in $U$, so its degree
in $W$ is two. Every other vertex besides $p,q,z$ has degree
four in $W$, since a deficiency would expose it directly or via
a leaf. In a bipartite graph the degree sums on the two sides
are equal. Reducing modulo four shows that $p$ and $q$ are in
the same class, since the three deficits from degree four are
$1,1,2$. Thus their two leaves have the same colour, contrary
to the opposite colours of the two spoke ends at any position.
This proves Theorem~\ref{thm:outside}.

\end{proof}

\section{A cycle with trees attached}\label{sec:unicycle}

There is also a useful test when the set deleted to leave a
balanced graph induces more than a cycle. A \emph{bond} of a connected
graph is the edge cut of a partition into two nonempty connected
parts. For a bond of $U$ we count only edges of $U$.

\begin{theorem}\label{thm:unicycle}
Let $G$ be a finite simple quartic graph with a binary edge
weighting of even total. Partition the vertices into two nonempty
sets inducing connected subgraphs $U,T$. Suppose $U$ is balanced
and $T$ has just one cycle $C$. Let $P_i$ be the component of
$T-E(C)$ containing $i\in V(C)$. Either of the following conditions
suffices for an edge partition into two balanced even-degree subgraphs.
\begin{enumerate}
\item $C$ has even length.
\item Some bond of $U$ has even size and one of its shores
receives an odd number of edges from some $P_i$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:block}
Under the hypotheses before the two conditions in
Theorem~\ref{thm:unicycle}, suppose $U$ is $2$-vertex-connected.
If the conclusion fails, every vertex of $U$ with two neighbours
in $T$ has them in the same $P_i$. All vertices of $U$ with one
neighbour in $T$ send these edges to a single common $P_j$.
In particular, minimum degree at least three in $U$ suffices, as
does having two distinct vertices of $C$ with no tree attached in $T$.
\end{corollary}

For the unit weighting, a further consequence in the corollary
is that at most one $P_i$ can have odd order in case of failure.
We will see this in the proof. There is no girth hypothesis here.

\subsection{Propagation up a tree}

We begin the proof of Theorem~\ref{thm:unicycle}.
Switch to zero throughout $U$. As in Section~\ref{sec:outside},
use two layers, and two vertex bits giving a potential in each.
Initially prescribe the same pair of bits $(0,0)$ at all vertices
of $U$. Later the second bit may change on one side of a bond.

Root each $P_i$ at $i$. An edge pointing towards the root
carries two bits. For each possible layer, the corresponding
bit is a value that can be supplied at its upper end in that
layer, with all equations and even degrees satisfied in the
branch below it. The two realizations can be different. For a
boundary edge into the tree from $U$, take the prescribed bits
in $U$ plus the weight of that edge in both coordinates.

At an off-cycle vertex there are three inputs from below.
If two pairs of input bits coincide, use the third pair as the
output before adding the weight of the parent edge. Indeed, for
either choice of the parent layer use that same layer for the
third input and put the equal pair of inputs in the other layer.
If all three pairs are distinct, take the majority bit in each
coordinate. For either choice of the parent layer there are two
inputs agreeing in the other coordinate. Use that other layer
for them. The two inputs differ in the parent coordinate, so
the remaining input has the majority bit there, as required.
Add the parent edge weight to both coordinates.

In both rules the sum of the output bits is the sum of all six
input bits. In the distinct case each majority bit differs
from the sum of its column by one. Thus at position $i$ we get
two input pairs, with the sum of the four bits equal to the sum
of the prescribed bit differences in $U$ on all edges from $U$
to $P_i$. Each of these trees has $2|V(P_i)|$ such edges by the
degree sum. Whenever the two bits of every initial pair are equal,
they remain equal, and the output in each coordinate is the sum
of the three input values plus the parent edge weight.

\subsection{The cycle equations}

If $C$ is balanced use Lemma~\ref{lem:parts}. Otherwise $C$
has weight one. Keep the initial prescription zero for now.
At each position the two pairs have the form $(x,x),(y,y)$.
The sum of $x+y$ over all positions equals the total weight off
$C$, hence is one. In particular an odd number of positions have
$x\ne y$. At such a position change the layer on the cycle
and use a spoke in each layer, meaning here the two input edges
at the root. The sum of the vertex bits must be one and either
choice is possible. At a position with $x=y$ we can keep the
same cycle layer and use the other layer on both input edges,
leaving the bit in the cycle layer free.

If some position has $x=y$, change the layer there also, putting
one input edge in each layer. This fixes both bits to $x$.
Keep the same layer at every other equality. The number of
changes is even. Propagation from the fixed position returns
the required bit since the sum of the edge weights on $C$ is
one and the changes at unequal inputs contribute one in total.
This gives the desired partition after filling $U$ as before.
Consequently we need only treat the case of an odd cycle. This
proves part (1). In particular, failure requires $x+y=1$ at
\emph{every} position.

Now use the bond in (2), putting bits $(0,1)$ on its chosen shore
and $(0,0)$ elsewhere in $U$. All edges of the bond use layer
zero. Switch on $C$ so that all its edges have weight one.
Propagate up the trees again. Write $a,b$ for the two input
pairs at a position. There are three types of position.
\begin{itemize}
\item If $a,b$ differ in both coordinates, require a change of
cycle layer. The incident cycle bits must sum to $1+a_0+a_1$,
and either value in the incoming layer is possible.
\item If $a=b$, keep the cycle layer, with its bit free, by
putting both inputs in the other layer.
\item If $a,b$ differ in one coordinate, call the position split.
The bit in the layer of agreement is fixed at the common value.
The other bit is free. All choices of the two cycle layers are
possible. If they agree, put both inputs in the layer of
agreement of the pairs. If they differ, assign one input to
each, using the free bit to decide the assignment.
\end{itemize}
By tree propagation split positions are precisely the $i$ with
odd incidence to the chosen shore. There is at least one.
There are evenly many by quarticity and the even size of the bond.

Consider the gaps between consecutive split positions. Using
the keep option at equal pairs, each gap gives a bijection
between the two end layers and a fixed difference of the end bits,
independent of the starting layer. Indeed each first-type position
changes the layer and adds its prescribed bit sum, and each edge
adds one to the transmitted bit.

If some gap matches the fixed layer at its start to the free layer
at its end, do this on all such gaps. On the others match free
to free. The former gaps assign the free bit at their ends and
the latter propagate it. If every gap matches fixed to fixed,
a single gap on which the prescribed fixed bits are consistent
also suffices. Use these bits there and free to free on the
remaining path.

Finally suppose all fixed layers are matched and the prescribed
fixed bits are inconsistent on every gap. Write $t_i$ for these
bits in cyclic order of the split positions. The bit difference
on gap $i$ must be $1+t_i+t_{i+1}$. Summing gives zero, since
the number of split positions is even. Use free to free on all
gaps. Any initial free bit returns to itself.

In each construction the branch choices extend independently
to the initial edges at $U$. The layer-one boundary of $U$ has
even size by summing the degrees in $T$. In the bond construction
the number on the chosen shore is even by summing the bit equations
on the edges outside $U$. Indeed the contributions in $T$ cancel,
the total weight is even and the edges of $U$ have weight zero.
The other shore therefore also has even boundary in layer one.
Since the full cuts are even, both interiors can be filled by
spanning trees. This proves Theorem~\ref{thm:unicycle}.\hfill$\square$

\newpage
\subsection{The restriction in a block}

\begin{proof}[Proof of Corollary~\ref{cor:block}]
Write $D$ for the odd-degree vertices of $U$ and $D_i$ for the
vertices of $U$ with an odd number of edges to $P_i$. All these
sets have even size. On the shore of any bond, odd intersection
with $D_i$ implies odd intersection with $D$ if the conclusion
fails. We show that each $D_i$ must be empty or equal to $D$.

Fix a spanning tree of $U$ and assign to each tree edge the
two intersection parities with $D,D_i$ on a shore of its
fundamental cut. The two shores give the same pair. Each such
cut is a bond, so the pair $(0,1)$ is forbidden. Join two tree
edges in an auxiliary graph when some nontree edge has both on
its tree path. This graph is connected. Indeed any two tree
edges meeting at $v$ lie in a chain of such adjacencies, since
the branches of the tree at $v$ are linked by edges avoiding $v$
by $2$-connectivity of $U$.

If both $(1,0)$ and $(1,1)$ occur, take a shortest path between
these types. All interior terms have pair $(0,0)$. The symmetric
difference of the fundamental cuts along this path is itself a
bond. To see this, any nonempty cut contained in the difference
has a nonempty subset of the path as its tree edges. Each two
successive edges on the path share a witnessing nontree edge
in their cuts. This witness sees no other path edge by shortestness
and cancels from the difference. Thus a contained cut must choose
either both or neither of each successive pair. It must be the full
difference, since its tree edges determine the cut. This proves
minimality, which is equivalent to being a bond in a connected
graph. Its parity pair is $(0,1)$ by addition, impossible.
Hence either the second parity is always zero or the two agree
on all fundamental cuts. Taking the sums for the tree edges at
each vertex gives $D_i=\varnothing$ or $D_i=D$ as claimed.

In $U$ the degrees are two, three or four. A degree-two vertex
therefore has both outside edges going to the same $P_i$. At
a degree-three vertex exactly one of the sets $D_i$ contains it.
Thus if $D$ is nonempty there is just one nonempty $D_j$. This
proves the first assertions. Each tree requires outside edges.
If all degrees in $U$ are at least three, at most one tree can
receive any, impossible. If $P_i$ is a single vertex, it requires
two distinct neighbours by simplicity, so it must have nonempty
$D_i$. This excludes two such trees.

Finally suppose the original weights are one. At every $P_i$
with $D_i$ empty, switching in $U$ changes its total incident
weight by zero. In the first propagation the sum $x+y$ is
$|V(P_i)|-1$ modulo two, from the tree edges, since the boundary
has even size. As $x+y=1$ under failure, $|V(P_i)|$ is even.
\end{proof}

\section{A second count and formal verification}\label{sec:formal}

Here is a version of the chromatic test which needs neither
polynomial arithmetic nor a rank computation. It is the version
formalized for quartic graphs.

\begin{theorem}\label{thm:nine}
Let $G$ be a loopless graph of even degrees with a positive even
number of edges. If $9\nmid\chi_G(4)$, then $G$ has an even-cycle
decomposition.
\end{theorem}

Since $\chi_G(1)=0$, the congruence $\chi_G(4)\equiv
3\chi'_G(1)\pmod 9$ shows that the hypothesis is precisely that
of Theorem~\ref{thm:chromatic}.

\begin{proof}
Call a pair of binary cuts a label, writing it as one vector
$z$ of edge differences in $U$. A label is proper if it never
takes the zero value. Write $L$ for the number of proper labels
and $N(S)$ for the number of labels vanishing on $S\subseteq E(G)$.
Every nonzero label vanishing on $S$ lies in an orbit of size three
under simultaneous cyclic rotation of the three nonzero values.
Thus $N(S)\equiv 1\pmod 3$.

Suppose that there is no even-cycle decomposition. For every label
$z$ there exists a set $S$ of odd cardinality for which
$\mathbf{1}_S z$ is a label. For proper $z$ this is the consistency
test in Proposition~\ref{prop:colour}, and for any other $z$ we
can take a singleton at a zero entry. Adding this $S$ by symmetric
difference cancels the signs for that $z$ in
\[
  \sum_z\ \sum_{R:\ \mathbf{1}_R z\ \text{a label}}(-1)^{|R|}
   =\sum_{R\subseteq E(G)}(-1)^{|R|} N(R)N(\overline R).
\]
For the equality, the two restrictions of $z$ to complementary
sets are labels precisely when either one is, and their sum
recovers $z$. The product on the right is congruent to
$N(R)+N(\overline R)-1$ modulo nine. The constant cancels since
the edge set is nonempty. The two remaining terms have the same
signed sum by evenness, and that sum is $L$ by inclusion-exclusion
on the zero entries. Thus $9\mid 2L$. Vertex colourings mapping
to a given label differ by a translation on each component.
Consequently $\chi_G(4)=4^{c(E(G))}L$, a contradiction.
\end{proof}

\subsection*{Scope of the checks}
The ancillary Lean~4 sources prove Theorem~\ref{thm:nine}
for a quartic incidence system with two distinct ends per edge,
using actual proper four-colourings and partitions into connected
degree-two subgraphs. The formalization includes the cut and
flow argument, the finite sums and their cancellations, and the
passage from vertex colourings to pairs of cuts. It also proves
Theorem~\ref{thm:moment} on the full edge set of the same
quartic incidence systems, including the recursion, cancellation,
enumeration of edge sets and conclusion for arbitrary binary
weightings of even total. The separate
development on separating triples proves the joining implication
on paths and cycles, as well as the profile calculations for the
$K_5$ step and an abstract assembly result assuming realization
of the profiles. For the four-port rule we verify the change
of port bits and the algebra of the signed series join under
its stated inclusions, including the case when only one input
cap is known to satisfy condition (U).

The Lean sources also verify the propagation on arbitrary rooted
branches in Section~\ref{sec:unicycle} and the cycle calculation
with a positive even number of split positions on an odd cycle
of unit weights. The proof uses four states at a position,
recording a layer and a bit, and a table of forty relations.
The kernel checks every local inclusion between relations, and
induction gives a closed walk for every applicable list of input
pairs. The interpretation of that list in the graph and the
exterior construction are in the text, as are the structural
splitting, realization under substitution, order bound, polynomial
identities and general cubic construction. The finite
catalogues are checked separately by the accompanying programs.

\section*{Acknowledgements}
Nazeeh Abdul-Hadi selected the problem and directed the investigation.
OpenAI Codex developed the arguments, the programs and the manuscript.
Further Codex reviews checked the proofs in fresh contexts,
supplied additional verification programs and suggested
simplifications, including the parity argument at the end of the
cycle calculation in Section~\ref{sec:unicycle} and the infinite
comparison with the congruence test in Section~\ref{sec:cumulant}.
The ancillary files describe the computations and formal coverage.

\end{document}